\documentclass[11pt,a4paper]{article}
\pdfoutput=1
\usepackage[margin=1in]{geometry}
\usepackage[ascii]{inputenc}
\usepackage{mathtools}
\usepackage[dvipsnames,svgnames]{xcolor}
\usepackage[bookmarksnumbered,linktocpage,hypertexnames=false,colorlinks=true,linkcolor=NavyBlue,urlcolor=NavyBlue,citecolor=ForestGreen,anchorcolor=green,breaklinks=true,pagebackref=true,pdfusetitle]{hyperref}
\usepackage{bbm,amsmath,amssymb,amsthm,amsfonts,graphicx,tikz,caption,mleftright,setspace,tocloft,enumitem,array,longfbox,authblk}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{textcomp}
\usepackage[capitalize,nameinlink]{cleveref}
\newcommand{\N}{\mathbb{N}}

\NewDocumentCommand\xDeclarePairedDelimiter{mmm}{\NewDocumentCommand#1{som}{\IfNoValueTF{##2}{\IfBooleanTF{##1}{\mleft#2##3\mright#3}{#2##3#3}}{\mathopen{##2#2}##3\mathclose{##2#3}}}}
\xDeclarePairedDelimiter{\paren}{\lparen}{\rparen}
\xDeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\xDeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\xDeclarePairedDelimiter{\bkt}{\lbrack}{\rbrack}
\xDeclarePairedDelimiter{\set}{\lbrace}{\rbrace}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}\AddToHook{env/lemma/begin}{\crefalias{proposition}{lemma}}
\newtheorem{remark}[proposition]{Remark}\AddToHook{env/remark/begin}{\crefalias{proposition}{remark}}
\newtheorem{corollary}[proposition]{Corollary}\AddToHook{env/corollary/begin}{\crefalias{proposition}{corollary}}
\newtheorem{theorem}[proposition]{Theorem}\AddToHook{env/theorem/begin}{\crefalias{proposition}{theorem}}
\theoremstyle{definition}
\AddToHook{env/definition/begin}{\crefalias{proposition}{definition}}
\numberwithin{equation}{section}
\usepackage{physics,quantikz}

\DeclareMathOperator{\Soc}{Soc}
\DeclareMathOperator{\Sol}{Sol}
\DeclareMathOperator{\Pker}{Pker}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\ord}{ord}

\newcommand{\gen}[1]{\langle #1\rangle}

\title{Group order and the hidden normal subgroup problem in quantum polynomial time}

\author{Jonas Haferkamp\thanks{\url{jonas.haferkamp@rub.de}} }
\author{Simon Schmidt\thanks{\url{s.schmidt@rub.de}}}

\affil{Ruhr University Bochum}

\begin{document}

\maketitle

\begin{abstract}
We give a quantum polynomial time algorithm for computing the generators of the solvable radical of a finite group in the black-box setting. This implies that there is a quantum polynomial time algorithm for finding the group order, for deciding the Group Membership problem and for solving the hidden normal subgroup problem.
As a consequence we show the impossiblity of quantum secure group-homomorphic pulic-key encryption in this setting. 
\end{abstract}

\noindent\textbf{What is this manuscript?} The argument presented here was found with ChatGPT Astra 6.2 on December 10 and subsequently underwent multiple rounds of audits and simplifications with both Astra 6.2/6.3 and Fable 5.2.
This manuscript is a human/AI hybrid with the exposition (Section 1 and 2) written by us and the later sections being mostly AI generated. \\
\\
\noindent \textbf{What we understand:} Group order was proven to be in QCMA$\cap$coQCMA in Ref.~\cite{LNT}, which can be viewed as evidence for exploitable structure.
This evidence motivated us to search for an efficient algorithm. We understand the quantum routine of this algorithm, which is largely based on existing algorithms of Babai-Beals \cite{BB} and a quantum algorithm due to Ivanyos, Magniez, and Santha~\cite{ivanyos2001efficient}, which generalizes a result by Watrous~\cite{Watsolv} for solvable groups.
The latter, in turn, is a generalization of Shor's algorithm \cite{Shor}.
The genuinely new step is a group theoretic result that was missing for Suzuki and even-characteristic triality group: an involution can be constructed in randomized polynomial time given oracles for element orders, integer factorization and finite-field discrete logarithms. 
These involutions can then be used to recursively shrink the non-solvable part.
While we understand the reduction, we do not claim to understand fully the analysis of the involution finding algorithm. 
We intend to digest these details in the future. \\
\\

\section{Introduction}
Group-theoretic algorithms in the black-box setting go back to Babai and Szemer\'{e}di~\cite{babai1984complexity}. 
This black-box model was introduced to describe general group-theoretic algorithms stripped of dependencies on how the group operations are implemented. 
Every black-box group operation is implemented by an oracle that acts on the group elements represented by bitstrings. In particular, an efficient algorithm in this setting gives rise to an efficient end-to-end algorithm if the group operations can be implemented efficiently (as is the case e.g. for modular arithmetics or matrix multiplication).

Watrous~\cite{watrous2000succinct} introduced a quantum variant of this setting, where the group elements are basis elements of a vector space and the group operation is a unitary acting on said vector space, effectively acting as a permutation of the basis elements. 
In particular, the quantum setting allows for application of the oracles in superposition, which inspired multiple follow-up works~\cite{aharonov2002quantum,ivanyos2001efficient, gall2010efficient,gall2018interactive}.
In Ref.~\cite{watrous2000succinct}, Watrous already considers the following group membership problem:

\begin{center}
\underline{\emph{Group membership}}

Given group elements \(g_1,\ldots,g_k\) and $h$ in some finite group \(G\), is \(h \in\gen{g_1,\ldots,g_k}\)?
\end{center}
We can similarly define the converse problem group non-membership. Classically, it was proven in Ref.~\cite{babai1984complexity} that group membership is in NP.
The best classical bound on group non-membership on the other hand is AM, established by Babai in~\cite{babai1992bounded}.
Watrous~\cite{watrous2000succinct} proved that group non-membership is in QMA.

Resolving group membership alone does not automatically resolve group non-membership. 
The missing link is the following problem:
\begin{center}
\underline{\emph{Group order verification}}

Given group elements \(g_1,\ldots,g_k\) in some finite group \(G\)
and \(m\in\N\), is \(\lvert\gen{g_1,\ldots,g_k}\rvert=m\)?
\end{center}

Watrous' proof~\cite{watrous2000succinct} that group non-membership is in QMA often served as a demonstration for the power of quantum proofs (see e.g.~\cite{aaronson2016complexity}). 
However, it was shown in \cite{LNT} that Group order verification in the black-box setting is in $\mathrm{QCMA}\cap \mathrm{coQCMA}$. In particular, the quantum nature of the proof was never necessary for the efficient verification. Our main theorem removes the proof entirely and yields a quantum polynomial-time algorithm for this problem. 

Our main quantum algorithm is concerned with the solvable radical of the group $G$, which is the largest solvable normal subgroup of $G$. While membership in the solvable radical of a group $G$ can be decided efficiently, it remained open to efficiently compute a generating set. 
This work's main result is a resolution of this problem in the quantum setting:
\begin{theorem}[Radical generation]\label{thm:radical}
Given \(g_1,\ldots,g_k\) and coherent oracle access to group multiplication and inversion, a uniform quantum algorithm computes a generating set for the solvable radical \(\operatorname{Sol}(G)\) and its index \([G:\operatorname{Sol}(G)]\) in polynomial time and with high probability.
\end{theorem}
See \Cref{algosolvrad} for an outline of the quantum algorithm in~\cref{thm:radical}. All other results in this work are based on this quantum algorithm.
\begin{corollary}[Group order]\label{cor:grouporder}
    There is a quantum algorithm that, given generators $g_1,\ldots,g_k$  with unique $n$-bit encoding in a finite black-box group in a finite black-box group $G$, outputs the group order $|G|$ in time $\mathrm{poly}(n,k)$.
\end{corollary}

The algorithm is described in \Cref{algogrouporder}. We obtain the following immediate corollary:
\begin{corollary}[Group order verification]\label{cor:grouporderverification}
Group order verification is in BQP.
\end{corollary}

Furthermore, we get an immediate corollary for group membership:
\begin{corollary}[Group membership]\label{cor:groupmembership}
Group membership is in BQP.
\end{corollary}
Since BQP is closed under complementation, this immediately implies that group non-membership is also in BQP.

It turns out that the radical generation algorithm can also be used to solve instances of the hidden subgroup problem. The hidden subgroup problem is a central problem in quantum computing. Shor's algorithms for integer factorization and discrete logarithm \cite{Shor} both rely on solving instances of the abelian hidden subgroup problem. We consider a general groups with the assumption that the hidden subgroup is normal. This is for example studied in \cite{AK07}, where Aaronson and Kuperberg give evidence that the hidden normal subgroup problem is in BQP.

\begin{center}
\underline{\emph{Hidden normal subgroup problem}}

Given generators $g_1,\ldots,g_k$ with unique $n$-bit encoding of a group $G$ and quantum oracle access to a function $f:G\to \{0,1\}^m$ satisfying $f(x)=f(y)\iff x^{-1}y\in N$ for a normal subgroup $N\trianglelefteq G$, output a generating set for $N$. 
\end{center}
It turns out that the radical generation algorithm and additional results of Ref.~\cite{ivanyos2001efficient} can  be used to solve the hidden normal subgroup problem in quantum polynomial time. 

\begin{corollary}[Hidden subgroup problem]\label{cor:hidden}
The hidden normal subgroup problem can be solved in quantum polynomial time.
\end{corollary}

The outline of the quantum algorithm is explained in \Cref{algohiddensub}.

Our results also have implications for post-quantum cryptography. In group-homomorphic public-key encryption, the ciphertexts form a group and decryption is a group homomorphism. Armknecht et al.~\cite{armknecht2014general} showed that the security of such schemes requires the hardness of a subgroup membership problem.
In particular, quantum-secure group-homomorphic encryption with perfect correctness was still possible for non-solvable groups.
We refer to Ref.~\cite{gentry2023homomorphic} for a survey on these efforts.~\cref{cor:groupmembership} removes this possibility.
Here, we consider the standard security notion of indistinguishability under chosen-plaintext attack (IND-CPA).
This requires that no efficient adversary can distinguish encryptions of two equal-length messages of its choice with non-negligible advantage.
\begin{corollary}[No group-homomorphic encryption]
No public-key group-homomorphic encryption scheme with a finite, uniquely encoded ciphertext group and efficiently computable public group operations is IND-CPA secure against quantum polynomial-time adversaries, even allowing negligible correctness error.
\end{corollary}
In the result above, we require decryption to be an exact group homomorphism. See Section 2 for the precise assumptions. Ref.~\cite{armknecht2014general} proves the above result for perfect correctness and abelian plaintext and ciphertext groups. A modification of the argument can be used to relax this to negligible error. We included the argument in~\cref{sec:ghe-correctness}.

\section{Outline of the quantum algorithms}
In this section, we describe the outline for the polynomial time quantum algorithms for generating the solvable radical, group order and solving the normal hidden subgroup problem.

\paragraph{Babai-Beals filtration.}
As in the QCMA protocol for group order verification \cite{LNT}, we use the Babai-Beals filtration \cite{BB} as starting point for all three algorithms. Babai and Beals showed that any finite group $G$ has a decomposition
\begin{align}
  1 &\trianglelefteq \Sol{G}\trianglelefteq \Soc^*(G)\trianglelefteq \Pker(G)\trianglelefteq G,
  \quad \Soc^*(G)/\Sol(G)=T_1\times\cdots\times T_s,\label{BBfiltration}
\end{align}
where
\begin{itemize}
\item \(\Sol(G)\) is the solvable radical (largest solvable normal subgroup of \(G\)),
  \item \(\Soc(G)\) is the subgroup generated by all minimal normal subgroups,
  \item \(\Soc^*(G)\) is the preimage of \(\Soc(G/\Sol(G))\) in natural
    projection\ \(G\longrightarrow G/\Sol(G)\)
  \item \(\Pker(G)\) is the permutation kernel of \(G\), i.e. the kernel of \(\phi\),
    where \(\phi:G\to\Sym(s)\) is the permutation representation of \(G\) when the group \(G\) acts via conjugation on the set \(\{T_1,\ldots, T_s\}\).
\end{itemize}

\subsection{Finding generators of the solvable radical}\label{algosolvrad}
The main technical contribution of the manuscript is a quantum polynomial-time algorithm for finding generators of the solvable radical $\Sol(G)$ of a black-box group $G$ from generators $g_1, \dots, g_k$ of $G$. The recursive algorithm constructs a chain of subgroups
\begin{align*}
    G=G_0>G_1>\dots>G_m
\end{align*}
and then computes their solvable radicals in reverse order. 

\paragraph{Computing the socle preimage without generators of the radical.} Assume we have obtained generators of $G_i$ for $0\leq i\leq m$. Using algorithms of Babai-Beals \cite{BB}, membership in $\Sol(G_i)$ is decidable in randomized polynomial time given generators $g_{i,1}$, \dots $g_{i,k_i}$ of $G_i$, without knowing the solvable radical itself. In particular, we can test equality modulo $\Sol(G_i)$, which allows us to do black-box operations in $G_i/\Sol(G_i)$. Using algorithms of Babai-Beals \cite{BB} and Shor's algorithm \cite{Shor}, we compute the decomposition
\begin{align*}
    \Soc^*(G_i)/\Sol(G_i)=T_{i,1}\times\dots \times T_{i,s_i}
\end{align*}
and, for each $T_{i,j}$, a set of elements in $\Soc^*(G_i)$ whose images modulo $\Sol(G_i)$ generate $T_{i,j}$. We can additionally apply the NameSimple algorithm of \cite{HLG} to identify $T_{ij}$ up to isomorphism. We use this information to decide when to stop the recursion.

To obtain generators of $\Soc^*(G_i)$ itself, we construct a permutation action of $G_i$ with kernel $\Soc^*(G_i)$. The permutation action of $G_i$ on the simple groups $T_{i,1}, \dots, T_{i,s_i}$ only allows us to compute $|G_i/\Pker(G_i)|$, because the elements that fix every $T_{i,j}$ can still act nontrivially on the individual simple groups by outer automorphisms. By adapting outer automorphism results of \cite{BBS} and using the gcd test of Leedham-Green in \cite{BS}, we can construct a permutation representation of $G_i/\Soc^*(G_i)$ of degree $O(n)$. Using Schreier's lemma, we then compute generators of $\Soc^*(G_i)$ and its index in $G_i$.
Importantly, this can be done without knowing the generators of $\Sol(G_i)$.

We then show that one can construct, with high probability, in quantum polynomial time a circuit that coherently evaluates a function $F_i:\Soc^*(G_i)\to \{0,1\}^{\mathrm{poly}(n)}$ that satisfies
\begin{align}
    F_i(x)=F_i(y) \text{ if and only if }xy^{-1}\in \Sol(G_i) \label{hidingf}
\end{align}
In particular, restricting $F_i$ to any subgroup $H\leq \Soc^*(G_i)$ gives oracle access to a function hiding the subgroup $H\cap \Sol(G_i)$. This allows us to use the quantum algorithm of Ivanyos, Magniez and Santha \cite{IMS} in time polynomial in the input length and the parameter $\nu(\Soc^*(G_i)/\Sol(G_i))$. Here, for a finite group $Q$, the parameter $\nu(Q)$ is defined as the smallest positive integer $d$ such that every nonabelian simple group that occurs as a quotient of a subgroup of $Q$ embeds into $\Sym(d)$. Whenever this parameter is polynomially bounded, the quantum algorithm lets us compute the generators of $\Sol(G_i)$ in polynomial time. We stop the recursion if every simple group $T_{ij}$ appearing in the decomposition is alternating, sporadic, the Tits group or has order at most $p(n)$ for a fixed polynomial $p$ specified in Section 5.2. This guarantees that $\nu(\Soc^*(G_i)/\Sol(G_i))$ is polynomially bounded.


\paragraph{Constructing smaller subgroups.} 
Our goal is to construct a proper subgroup~$G_{i+1}\leq \Soc^*(G_i)$ by restricting its image in one of the simple groups $T_{i,j}$, while making sure that one can recover $\Sol(G_i)$ from the solvable radical of $G_{i+1}$. 

To this end, choose one of the $T_{i,j}$ that fails the stopping criterion from above and consider the projection
\begin{align*}
    \pi_i:\Soc^*(G_i)\to T_{i,j}
\end{align*}

To construct $G_{i+1}$, except in the case where $T_{ij}$ is a large Ree group, the first step is to find an element $t_i \in \Soc^*(G_i)$ whose image modulo $\Sol(G_i)$ yields an involution in $T_{i,j}$. As the procedure of finding such an element in quantum polynomial time depends on the chosen finite simple group, this is by far the step that needs new technical results in the paper. While one can work with results from the literature for most families, we find new algorithms for the Suzuki groups and the triality groups in Sections 9--11. In fact, the results of these sections are only used in this step of the algorithm. 

Once we obtained such an involution, an adaptation of Bray's \cite{Bray} construction is used to sample elements $z\in \Soc^*(G_i)$ such that $\pi_i(z)$ is in the centralizer of the involution in $T_{i,j}$. 
For large Ree groups, we instead use a separate procedure to directly obtain  elements $z\in \ker({\pi_i})$. 

In either case, we generate the subgroup $G_{i+1}\leq \Soc^*(G_i)$ by taking polynomially many such samples $z_1, \dots, z_b$. 
We show that with high probability it has the following properties
\begin{align}
    |G_{i+1}|&\leq \frac{1}{2}|G_i|,\label{half}\\
    \langle G_{i+1}\cap\Sol(G_i)\rangle^{\Soc^*(G_i)}&=\Sol(G_i),\label{recover}
\end{align}
\Cref{half} holds because by construction the images of all sampled elements $z$ under $\pi_i$ are in a fixed proper subgroup of $T_{ij}$. We get \Cref{recover} from using that if \Cref{recover} does not hold for a group generated by some samples $z_1,\dots, z_b$, then the next sample $z_{b+1}$ is not in $\langle z_1,\dots, z_b\rangle$ with constant probability. Since each such sample at least doubles the order of the group and $|G|\leq 2^n$ for a group with $n$-bit encoding, this can happen at most $n$ times. Therefore, after polynomially many samples, \Cref{recover} holds with high probability.

\paragraph{Recovering the solvable radical.} We now obtained a chain of subgroups
\begin{align*}
    G=G_0>G_1>\dots>G_m,
\end{align*}
where \Cref{half} implies that the recursion stops after at most $m\leq n$ steps for a black-box group with an $n$-bit encoding. For the group $G_m$, we can directly compute generators of $\Sol(G_m)$ using the quantum algorithm from \cite{IMS}. Now consider $0\leq i\leq m-1$.

Starting with generators of $\Sol(G_{i+1})$, we compute the generators of $\Sol(G_{i})$ in the following way. Since $G_{i+1}\cap \Sol(G_i)$ is a solvable normal subgroup of $G_{i+1}$, we have $G_{i+1}\cap \Sol(G_i) \leq \Sol(G_{i+1})$. Therefore
\begin{align*}
  G_{i+1}\cap \Sol(G_i)=\Sol(G_{i+1})\cap \Sol(G_i)
\end{align*}
Restricting the function $F_i$ in \Cref{hidingf} to $\Sol(G_{i+1})$ gives a function hiding $G_{i+1}\cap \Sol(G_i)$. Since $\Sol(G_{i+1})$ is solvable, the generators of $G_{i+1}\cap \Sol(G_i)$ can be computed by the quantum algorithm from \cite{IMS} in polynomial time. Finally, we can compute the normal closure with the algorithm in \cite{BB} and since we have
\begin{align*}
    \Sol(G_{i})= \langle G_{i+1}\cap \Sol(G_{i})\rangle^{\Soc^*(G_i)}
\end{align*}
by \Cref{recover}, we obtain generators of the solvable radical $\Sol(G_{i})$. 

Repeating this procedure until we reach $G=G_0$ then gives us generators of $\Sol(G)$ as desired.

\subsection{Group order}\label{algogrouporder}
In the following we describe a quantum polynomial time algorithm that computes the order of a finite group $G$ given generators $g_1,\dots, g_k$. It uses the solvable radical generation algorithm from the previous subsection. This immediately gives quantum polynomial time algorithms for group order verification and group membership.

It follows from \Cref{BBfiltration} that
\begin{align}
|G|=|\Sol(G)|\left(\prod_{j=1}^s |T_j|\right)|G/\Soc^*(G)|\label{grouporder}
 \end{align}
holds for the order of the group $G$. As explained in \Cref{algosolvrad}, we can compute the decomposition of $\Soc^*(G)/\Sol(G)$ into simple nonabelian groups $T_i$ from generators $g_1, \dots g_k$ of $G$. We identify them up to isomorphism with the NameSimple algorithm of \cite{HLG} to determine their orders. 
Again as in \Cref{algosolvrad}, we construct a permutation representation of $G/\Soc^*(G)$ of degree $O(n)$ which allows us to compute the order $|G/\Soc^*(G)|$. 
Finally, we obtain generators of $\Sol(G)$ by the quantum algorithm in \Cref{algosolvrad} and use Watrous' quantum algorithm \cite{Watsolv} for solvable groups to compute the order of it. Putting everything together, we obtain the order of $G$.

\subsection{The hidden normal subgroup problem}\label{algohiddensub}

Let $N\trianglelefteq G$ be a normal subgroup hidden by the function $f$. We want to use the quantum algorithm of Ivanyos, Magniez and Santha \cite{IMS}, but recall that it runs in time polynomial in the input size and $\nu(G/N)$ for potentially exponentially large $\nu(G/N)$. Our strategy is to use the generators of $\Sol(G)$ to construct a subgroup $K\leq G$ that contains $N$ and fulfills $\nu(K/N)\leq O(n)$. Then the aforementioned quantum algorithm returns generators of $N$ in polynomial time. Since $G/\Soc^*(G)$ admits a permutation representation of degree $O(n)$, it is enough to look at the simple groups $T_j$ appearing in the decomposition of $\Soc^*(G)/\Sol(G)$.

\paragraph{Testing which simple groups belong to the hidden subgroup.}
As in the radical generation algorithm, we first compute the decomposition of $\Soc^*(G)/\Sol(G)$ into simple nonabelian groups $T_j$ and for each $T_{j}$, a set of elements in $\Soc^*(G)$ whose images modulo $\Sol(G)$ generate $T_{j}$. Now, we choose $x_j\in \Soc^*(G)$ with $1\neq x_j\Sol(G)\in T_j$ for each $j$. Since $N\Sol(G)/\Sol(G)$ is normal in $G/\Sol(G)$, its intersection with the simple group $T_j$ is normal in $T_j$ and therefore we have 
\begin{align*}
T_j\leq N\Sol(G)/\Sol(G) \text{ if and only if }x_j\Sol(G) \cap N\neq \emptyset.
\end{align*}
Now, we use the radical generation algorithm to obtain generators $r_1, \dots, r_l$ for $\Sol(G)$ and construct the solvable subgroup $H_j=\langle r_1, \dots, r_l, x_j\rangle$. The quantum algorithm of Ivanyos, Magniez and Santha \cite{IMS} applied to $f|_{H_j}$ yields generators of $H_j \cap N$. By definition, we have $\Sol(G)\leq H_j$, so the images of these generators modulo $\Sol(G)$ generate $(H_j/\Sol(G))\cap (N\Sol(G)/\Sol(G))$. Since $T_j$ is simple and $x_j\Sol(G)\neq 1$, we have $T_j \leq N\Sol(G)/\Sol(G)$ if and only if at least one of the generators is not in $\Sol(G)$. The latter is decidable in randomized polynomial time by \cite{BB} as already mentioned before. 

\paragraph{Constructing the subgroup $K$ and recovering the hidden subgroup.}
Using the previous paragraph, we now know $A$ and $B$ in $\Soc^*(G)/\Sol(G)=A\times B$, where $A$ is the product of simple groups $T_j\leq N\Sol(G)/\Sol(G)$ and $B$ is the product of the remaining simple groups. Because conjugation by $G/\Sol(G)$ preserves this partition, the subgroup $B$ is normal. Also, the groups $B$ and $N\Sol(G)/\Sol(G)$ have trivial intersection since this intersection is normal in $B$ and contains no simple factor of $B$. Therefore, $B$ and $N\Sol(G)/\Sol(G)$ centralize each other. Let $K$ be the preimage in $G$ of the centralizer of $B$ in $G/\Sol(G)$. Then $N\Sol(G)\leq K$. We compute generators of $K$ by using the gcd test of Leedham-Green and the generators $r_1,\dots,r_l$ of $\Sol(G)$. 

Because $B$ has trivial center, we obtain
\begin{align*}
    (K\cap \Soc^*(G))/\Sol(G)=A\leq N\Sol(G)/\Sol(G).
\end{align*}
We get $K\cap \Soc^*(G)\leq N\Sol(G)$ and therefore $K/N\Sol(G)$ is a quotient of a subgroup of \(G/\Soc^*(G)\). Since $N\Sol(G)/N$ is solvable and $G/\Soc^*(G)$ admits a faithful permutation representation of degree $O(n)$, we deduce
\begin{align*}
    \nu(K/N)=\nu(K/N\Sol(G))\leq O(n).
\end{align*}
Thus, we can apply the quantum algorithm of Ivanyos, Magniez and Santha \cite{IMS} to $f|_K$ and obtain generators of $N$ in polynomial time. 


\section{Preliminaries}\label{sec:prelim}

We first recall the relevant group theory and specify the oracle model.
In \cref{sec:red} we compute the socle preimage and its index without
generators of the radical. In \cref{sec:rad} we use these data to prove
Theorem~1.1. We then derive the algorithms for group order and
membership in \cref{sec:order} and for the hidden normal subgroup
problem in \cref{sec:nhsp}. The proofs use a construction in a
single simple factor at each nonterminal step. We give the
family-specific arguments in \cref{sec:inv,sec:suz,triality:main}.

\subsection{Groups and sections}\label{sec:notation}

All groups are finite unless we explicitly work over an algebraic closure.
We use $1$ for the identity element and for the trivial group. For
$x,y\in H$ and $X\subseteq H$ we write
\[
 x^y=y^{-1}xy,\qquad [x,y]=x^{-1}x^y,\qquad
 X^y=\{x^y:x\in X\},\qquad
 \gen{X}^{H}=\gen{x^h:x\in X,\ h\in H}.
\]
Here $\gen{X}$ denotes the subgroup generated by $X$, and
$\gen{X}^{H}$ is its normal closure in $H$. Write $x^H=\{x^h:h\in H\}$
for the conjugacy class of $x$. We write
$C_H(X)$ for the subgroup centralizing every element of $X$ and
$N_H(X)$ for the subgroup preserving $X$ under conjugation. We use
$C_H(x)$ for $C_H(\{x\})$, and $Z(H)=C_H(H)$ for the center.
The order of $x$ is denoted by $\ord(x)$. An involution has order two.
For a prime $p$, we call $x$ \emph{$p$-regular} if $p\nmid\ord(x)$.

For subgroups $A,B\le H$, write $[A,B]=\gen{[a,b]:a\in A,\,b\in B}$.
If both subgroups are normal in $H$, then $[A,B]\le A\cap B$.
In particular, normal subgroups with trivial intersection centralize
each other. The derived subgroup $H'=[H,H]$ is generated by all commutators.
The derived series starts at $H^{(0)}=H$ and satisfies
$H^{(a+1)}=(H^{(a)})'$. The group is solvable if this series reaches $1$.
Products of solvable normal subgroups are solvable, by closure of
solvability under extensions. Their product $\Sol(H)$ is therefore the
largest solvable \emph{normal} subgroup of $H$. It is characteristic in
$H$, and $\Sol(H/\Sol(H))=1$. We say that $H$ is
\emph{radical-free} if $\Sol(H)=1$.

For a normal subgroup $N\trianglelefteq K\le H$, the quotient $K/N$
is a \emph{section} of $H$. A list $Y\subseteq K$ represents generators
of $K/N$ if $\gen{Y}N=K$. We use the word \emph{preimage} for an
element representing a given element of a quotient. The subgroup
$\gen{Y}$ can be proper in $K$ even if its image is the entire quotient.
For $K\le H$ we write $[H:K]$ for its index, the number of its
cosets in $H$. 

The \emph{socle} $\Soc(H)$ is the subgroup generated by the minimal
nontrivial normal subgroups of $H$. We write $\Soc^*(H)$ for the
inverse image of $\Soc(H/\Sol(H))$ under the quotient map.

\begin{lemma}\label{lem:socle}
Put $R=\Sol(H)$, $\bar H=H/R$, and let $L=\Soc^*(H)$ be the preimage
of the socle of $\bar H$. Then
\[
 L/R=\Soc(\bar H)=T_1\times\cdots\times T_s,\qquad
 C_{\bar H}(L/R)=1,\qquad \Sol(L)=R .
\]
The groups $T_j$ are nonabelian simple and conjugation by $\bar H$
permutes them. If $|H|\le 2^n$, then
$\sum_j\log_2|T_j|\le n$. For $s=0$ we use the empty product $1$.
\end{lemma}

\begin{proof}
A minimal nontrivial normal subgroup of $\bar H$ has no proper
nontrivial characteristic subgroup, since such a
subgroup would itself be normal in $\bar H$. By the structure theorem
for finite characteristically simple groups, each is a direct product
of isomorphic simple groups. None can be abelian, since $\bar H$ is radical-free.
Distinct minimal normal subgroups commute since their commutator lies
in their intersection. Their product is direct since each has trivial
center. The $T_j$ are precisely the minimal normal subgroups of this
product. Indeed, if a normal subgroup of the product has a nontrivial
projection onto $T_j$, a commutator with a suitable element of $T_j$
is a nonidentity element of its intersection with $T_j$. Simplicity
then forces it to contain $T_j$. This also proves that every normal
subgroup of the product is the product of a subset of its factors.
Since conjugation by $\bar H$ preserves the socle, it permutes the
$T_j$.

The centralizer of the socle is normal. If nontrivial, it contains a
minimal normal subgroup of $\bar H$, necessarily contained in the
center of the socle. This is impossible. Finally $R\le\Sol(L)$ and
$\Sol(L)/R$ has trivial projection onto every simple factor, since
each projection is solvable and normal. The logarithmic bound follows
by taking orders.
\end{proof}

We write $\operatorname{Aut}(T)$ for the
automorphism group of $T$, with subgroup $\operatorname{Inn}(T)$ of
inner automorphisms and quotient
$\operatorname{Out}(T)=\operatorname{Aut}(T)/\operatorname{Inn}(T)$.
For nonabelian simple $T$, conjugation identifies $T$ with
$\operatorname{Inn}(T)$. The action of $H$ on the $s$ factors has
kernel $\Pker(H)$. Every element of $L$ acts by an inner
automorphism on each factor. We thus recover the Babai--Beals
filtration~\cite{BB} of (1.1),
\[
  1\le R\le L\le \Pker(H)\le H .
\]
All four subgroups on the left are normal in $H$.
An element of $\Pker(H)$ may still induce an outer
automorphism on a factor. We will account for these automorphisms in
\cref{sec:cosets}.

\subsection{The black-box model and sampling}\label{sec:model}

Following the black-box model of Babai and Szemer\'edi \cite{babai1984complexity}
and its quantum version \cite{watrous2000succinct,Watsolv}, we assume that each element
of an ambient group has a unique valid $n$-bit encoding. See also
Le Gall, Nishimura and Thakkar \cite[Section~1]{LNT} for a discussion
of this model. The input
consists of valid encodings of $g_1,\ldots,g_k$. From now on $G$ denotes
the generated subgroup $\gen{g_1,\ldots,g_k}$. The membership problem
also supplies a valid ambient element $h$. We allow coherent
multiplication and inversion and their inverses. For example, with
encodings implicit, we may evaluate
\[
 |x\rangle|y\rangle|b\rangle
 \longmapsto |x\rangle|y\rangle|b\mathbin{\oplus}\operatorname{enc}(xy)\rangle
\]
on valid inputs $x,y$, where $\oplus$ is bitwise addition modulo two.
The corresponding map for inversion has one group input. In-place
group operations and these evaluation maps simulate one another with
constant overhead using auxiliary registers and uncomputation. No
assumption is needed about group operations on invalid names.

Running times count elementary gates and oracle calls, with one step
per call. Polynomial time refers to uniform algorithms polynomial in
$n,k$ and the bit length of any additional input. A requested failure
probability $\delta$ contributes $\log(1/\delta)$ to this bound. We
write $\log$ for $\log_2$ and $\ln$ for the natural logarithm.
In particular $|G|\le 2^n$ and a chain of strict subgroup inclusions
has length at most $n$. We can form $1=g_1g_1^{-1}$ when $k>0$.
An empty list generates the trivial group, for which the order is one.
In the membership problem with an empty list we compare $h$ with
$hh^{-1}$. We take $n\ge1$.

A bounded-error algorithm must give a correct output with probability
at least $2/3$ on each valid input. We use $\mathrm{BQP}$ for decision
problems with such a quantum polynomial-time algorithm and
$\mathrm{FBQP}$ for the corresponding computation of a function.
The order is a single integer, so independent repetitions and a
majority vote reduce its error exponentially. Generating lists need
not be unique, and we specify how their errors are controlled below.

\paragraph{Sampling.}
To sample from $H=\gen{X}$ we use Babai's nearly uniform sampler
\cite[Theorem~1.1]{BabaiSampler} with the order bound
$N=\max\{2^n,\lceil1/\eta\rceil\}$ and its accuracy and failure
parameters both at most $1/N$.
The cost is polynomial in the input length and $\log(1/\eta)$ for
total variation error at most $\eta$ on a successful construction.
The probability that the construction fails is at most $\eta$.
Here total variation distance is the maximum difference between the
probabilities assigned to the same event. A sampled
element can be accompanied by a straight-line program, that is, a
list of multiplications and inversions of input generators and earlier
results. We use independent randomness for successive samples. If a
list represents generators of a section, we sample in the subgroup
generated by the list and project. A surjective homomorphism sends the
uniform distribution to the uniform distribution because its fibers
have equal size.

We analyze uniform independent samples. For at most $Q$ calls, even
with adaptively chosen groups, coupling each call conditional on the
past changes the probability of any event by at most $2Q\eta$.
We apply this bound to the draws \emph{before} rejection. If a desired
event has probability at least $\gamma$, then
$\lceil\gamma^{-1}\ln(1/\delta)\rceil$ trials suffice to see it except
with probability $\delta$. All searches below have polynomial cutoffs.

\subsection{Normal closure, radical membership and element orders}
\label{sec:elementary}

We use the random subproducts of Babai, Cooperman, Finkelstein,
Luks and Seress \cite[Lemma~2.4, Theorem~1.5 and Corollary~1.6]{BCFLS95}
to shorten generating lists, compute normal closures and test
solvability. We give the error bounds explicitly because we will
later fix the random bits of the radical membership test and use the
same circuit on a superposition of inputs.

\begin{lemma}\label{lem:generation}
Let $H=\gen{x_1,\ldots,x_b}$ with $|H|\le 2^n$. For $0<\delta<1$,
take $\lceil8(n+\ln(1/\delta))\rceil$ independent products
$x_1^{e_1}\cdots x_b^{e_b}$ with independent uniform bits $e_j$.
They generate $H$ except with probability at most $\delta$.
\end{lemma}

\begin{proof}
For a proper subgroup $K<H$ let $j$ be the first index with
$x_j\notin K$. Fix all bits other than $e_j$. The two possible
products have the form $ab'$ and $ax_jb'$ with $a\in K$. Their
quotient $ax_ja^{-1}$ lies outside $K$, so at most one lies in $K$.
Thus, conditional on the preceding products, the generated subgroup
grows with probability at least $1/2$ until it equals $H$.
Count every later trial as a success. The success count dominates a
binomial variable with the stated number of trials and parameter
$1/2$. Its mean is at least $4(n+\ln(1/\delta))$. The probability
of fewer than $n$ successes is at most $\delta$ by the Chernoff
bound, and $n$ strict increases already suffice.
\end{proof}

\begin{lemma}\label{lem:radtest}
Given generators of $H$, one can compute generators of
$\gen{X}^H$ for $X\subseteq H$, test solvability of $H$, and test
membership of $x\in H$ in $\Sol(H)$ by randomized classical
polynomial-time algorithms with error at most $\delta$.
\end{lemma}

\begin{proof}
Starting with $X$, adjoin to the current list its conjugates by each
generator of $H$ and its inverse. After each round shorten the list by
\cref{lem:generation}. Provided these replacements preserve the
subgroups, every round either strictly increases the subgroup or
leaves it invariant under all generators. The latter condition gives
normality. All elements obtained belong to $\gen{X}^H$, so $n$ rounds
suffice even without a test for stabilization.

If $Y$ generates a group $K$, then $K'$ is the normal closure in $K$
of $\{[y,z]:y,z\in Y\}$, since killing these commutators makes the
quotient abelian. Compute $n$ derived subgroups and test whether the
last list consists of identities. A nontrivial stationary derived
subgroup can never become trivial. Finally
\[
 x\in\Sol(H)\quad\Longleftrightarrow\quad
 \gen{x}^{H}\ \text{is solvable}.
\]
Indeed the normal closure is contained in $\Sol(H)$ in one direction
and is itself solvable and normal in the other. Divide the error
allowance among the polynomially many list replacements.
\end{proof}

\paragraph{Orders in a section.}
Suppose membership in $N\trianglelefteq K$ can be tested on $K$.
We represent $xN$ by $x\in K$ and compare two representatives by
testing their quotient in $N$. In particular, \cref{lem:radtest}
allows us to work in $H/\Sol(H)$ before we have generators of
$\Sol(H)$, as in Babai and Beals \cite[Corollary~3.3]{BB}.
With Shor's period finding and
factoring algorithms \cite{Shor} we compute $\ord(x)$ in factored
form, using the period of $a\mapsto x^a$ on the original unique
encodings. Given any factored multiple $m$ of $\ord(xN)$, replace $m$
by $m/p$ whenever $p\mid m$ is prime and $x^{m/p}\in N$.
The resulting integer remains a multiple of $\ord(xN)$ throughout.
If it were a strict multiple at termination, a prime dividing the
ratio could still be removed. This computes $\ord(xN)$ using at most
$O(\log m)$ tests. We will also use this procedure for the order of
the action of $x$ under a homomorphism, by testing whether a power
acts trivially.

\subsection{Quantum algorithms for subgroups}\label{sec:ims}

A function $f:H\to\{0,1\}^b$ \emph{hides} $N\trianglelefteq H$ if
\[
 f(x)=f(y)\quad\Longleftrightarrow\quad x^{-1}y\in N .
\]
By normality this is equivalent to $xy^{-1}\in N$, as in (1.2).
A restriction to a subgroup $V\le H$ hides $V\cap N$, since for
$x,y\in V$ the element $x^{-1}y$ already belongs to $V$.
Coherent access means that we can implement
$|x\rangle|a\rangle\mapsto |x\rangle|a\oplus f(x)\rangle$ with all
work registers restored to their initial states. A membership test
for $N$ only distinguishes the identity coset from the other cosets.

For a nonabelian simple group $T$, let $\mu(T)$ be the least $d$ for
which $T$ embeds in $\Sym(d)$, the symmetric group on $d$ points.
Following Beals and Babai \cite{BealsBabai93} and Ivanyos, Magniez
and Santha \cite[Section~3 of the preprint]{IMS}, we define $\nu(K)$
for any finite group $K$ by
\[
 \nu(K)=\max\bigl(\{1\}\cup
 \{\mu(T):T\text{ is a nonabelian composition factor of }K\}\bigr).
\]
Here the composition factors are the simple factors of a composition
series. A composition series of a normal subgroup $A$ followed by
the inverse images of a composition series of $K/A$ gives one for $K$.
Thus $\nu(K)=\max\{\nu(A),\nu(K/A)\}$ by the Jordan--H\"older
theorem. In particular, $\nu(K)=1$ if $K$ is solvable, and
$\nu(K)=\nu(K/A)$ whenever $A$ is solvable.

We use the next bound in the descent to a simple factor and in
the proof of Corollary~1.5.

\begin{lemma}\label{lem:perm-section}
If $P\le\Sym(d)$, every simple section $T$ of $P$ embeds in
$\Sym(d)$. Consequently every section $Q$ of $P$ satisfies
$\nu(Q)\le\max\{1,d\}$.
\end{lemma}
\begin{proof}
Write $T$ as the image of a surjection $\varphi:U\to T$ with
$U\le P$. Let $U_i$ be the pointwise stabilizer of the first $i$
points in $U$. Since $U_0=U$ and $U_d=1$, there is a largest $i<d$
with $\varphi(U_i)=T$. Then $M=\varphi(U_{i+1})$ is a proper
subgroup of $T$, and
\[
 [T:M]\le [U_i:U_{i+1}]\le d,
\]
where the second index is the size of the orbit of point $i+1$
under $U_i$. The action of $T$ on the cosets of $M$ is nontrivial
and hence faithful by simplicity. Adding fixed points gives the
claimed embedding. Every composition factor of $Q$ is a simple
section of $P$, as one sees by taking preimages of successive
terms of a composition series of $Q$. This proves the bound on
$\nu(Q)$.
\end{proof}

By \cref{lem:perm-section}, the same value of $\nu(K)$ is obtained
by taking the maximum over all nonabelian simple sections of $K$,
as in Section~1.1. Indeed, let $\varphi:U\to T$ be
surjective, with $U\le K$ and $T$ nonabelian simple. Intersect a
composition series $1=K_0\triangleleft\cdots\triangleleft K_b=K$
with $U$. The first nontrivial image $\varphi(U\cap K_j)$ is $T$,
since the images form a subnormal series in a simple group. Thus $T$
is a quotient of $(U\cap K_j)/(U\cap K_{j-1})$, which embeds in
$K_j/K_{j-1}$. This composition factor must be nonabelian, so
\cref{lem:perm-section} gives $\mu(T)\le\nu(K)$. Conversely, every
composition factor is a section.

\begin{theorem}[Ivanyos, Magniez and Santha {\cite[Theorem~8 of the preprint]{IMS}}]
\label{thm:ims}
Given generators of a black-box group $H$ and coherent access to a
function hiding $N\trianglelefteq H$, generators of $N$ can be found
by a bounded-error quantum algorithm in time polynomial in the input
size and $\nu(H/N)$, counting evaluations of the hiding function as
oracle calls.
\end{theorem}

The original theorem also allows nonunique encodings of the domain group.
We will use it on subgroups of our uniquely encoded input group.
For radical generation we construct the oracle in \cref{sec:labels}.
We apply \cref{thm:ims} first to a quotient whose simple factors
have polynomially bounded permutation degree, and then to solvable
domains on the return from the recursion. In the hidden normal subgroup problem the oracle is part of
the input. In \cref{sec:nhsp} we show how to restrict its domain so
that the parameter of the resulting quotient is at most $\max\{1,2n\}$.

\paragraph{Amplifying the success probability.}
We always supply a polynomial upper bound on $\nu(H/N)$ and impose
the corresponding time bound. We use the construction in
\cite{IMS} with the output generators recorded as straight-line
programs in the domain generators. This is possible because the
kernel generators are obtained by evaluating relations and taking
normal closures. Recording the operations adds polynomial overhead.
Discard malformed programs and evaluate the others in $H$. Retain
only elements $x$ with $f(x)=f(1)$. Every retained element belongs
to $N$, and the retained elements from one successful run already
generate $N$. Pooling the retained lists from $r$ independent runs
therefore gives failure probability at most $3^{-r}$. If we construct
the oracle ourselves, this assertion is conditional on its correctness,
and we charge the probability of an incorrect construction separately.

\begin{theorem}[Watrous {\cite{Watsolv}}]\label{thm:wat}
Given generators of a solvable black-box group with unique encodings,
a bounded-error quantum algorithm computes its order in polynomial time.
\end{theorem}

We apply \cref{thm:wat} to the subgroup $\Sol(G)$ on the original
encodings once its generators have been found. All group operations
in $G/\Sol(G)$ use representatives in $G$.

For solvable groups whose orders divide a power of a supplied
integer $m$, Imran and Ivanyos \cite[Theorem~2]{ImranIvanyos22}
give an exact order algorithm with access to the Fourier transform
modulo $m$ and its inverse as exact operations. Our use of \cref{thm:wat} requires
no such integer. For a different use of the parameter $\nu$, Das,
Kumar, Samant and Thakkar \cite{DasEtAl26} compute minimum generating
sets when $\nu(G)$ is bounded by a fixed constant. Here any
generating set of polynomial size suffices.

\subsection{Notation for the simple groups of Lie type}\label{sec:lie}

The standard name of a finite simple group of Lie type specifies
its type, including a possible twist, its rank and the field
parameter $q$. Its defining characteristic is the prime dividing $q$.
We use the usual notation for the classical groups, including the
special linear, symplectic and orthogonal groups
$\mathrm{SL}_d(q),\mathrm{Sp}_d(q),\Omega_d^\pm(q)$ and their central
quotients. The projective general linear group $\mathrm{PGL}_d(q)$
is the quotient of the invertible matrices by the scalar matrices.
Among the twisted groups, $\operatorname{Sz}(q)={}^2B_2(q)$
and \({}^2F_4(q)\) are the Suzuki and large Ree groups, with
$q=2^{2a+1}$, and \({}^3D_4(q)\) denotes the triality group.
We use the classification and the standard order formulas throughout
\cite{Atlas,Carter}.

For the terminology of Lie type we follow \cite{Carter}. In the
underlying connected simple algebraic group over the algebraic
closure, a maximal torus is a maximal connected diagonalizable
subgroup. Its dimension is the absolute rank. The Weyl group is
the quotient of its normalizer by the torus. A weight is a character
by which the torus acts on a simultaneous eigenspace of a module.
The nonzero weights of its adjoint action are the roots, and the
associated one-parameter unipotent groups are the root subgroups.
The coroot of a root is the homomorphism from the multiplicative
group furnished by the diagonal torus of the corresponding rank-one
group. For a finite twisted group, one takes rational points with
respect to the defining endomorphism, combining root subgroups in
the same orbit. We specify the relevant tori and matrices in each
of \cref{sec:suz,triality:main}.

\section{Computing the socle preimage and its index}\label{sec:red}

The first step in Section~1.1 is to compute the socle preimage of
each group in the chain. For a fixed group $H=G_i$, put
\[
 R=\Sol(H),\qquad \bar H=H/R,\qquad L=\Soc^*(H),
 \qquad \bar x=xR\quad(x\in H).
\]
There are two distinct tasks. Working in $\bar H$, we need elements
of $H$ whose images generate the individual simple factors of
$\Soc(\bar H)$. Working in $H$, we need a generating set for the
whole of $L$, which also contains $R$. The
permutation representation of Section~1.2 will give us this second
generating set and the index of $L$ at the same time.

\begin{proposition}\label{prop:structure}
Given generators of $H$ and $0<\delta<1$, a quantum polynomial-time
algorithm computes the following data with probability at least $1-\delta$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For the decomposition $L/R=T_1\times\cdots\times T_s$, it
returns lists $Y_j\subseteq L$ satisfying
$\gen{\overline{Y_j}}=T_j$, together with the standard name and
order of each $T_j$.
\item It returns the permutations induced by the generators of $H$
in an action of degree at most $2n$ with kernel $L$.
\item It returns generators of $L$ and the indices $[H:L]$ and $[H:R]$.
\end{enumerate}
The algorithm requires no generators of $R$ as input.
\end{proposition}

As in the verification protocol of Le Gall, Nishimura and Thakkar
\cite{LNT}, we use the filtration of Babai and Beals \cite{BB}.
Their construction of the semisimple socle
\cite[Theorem~1.1]{BB} takes as input a set of primes containing
all prime divisors of $|H|$. As Le Gall, Nishimura and Thakkar
observe \cite[Section~3.1, footnote~7 of the preprint]{LNT}, the
prime list serves to compute element orders. We give the descent
argument using only factored \emph{element} orders. These are available in $\bar H$ by
\cref{sec:elementary}, since \cref{lem:radtest} tests equality
modulo $R$. All operations on subgroups of $\bar H$ use the same
test in $H$, even when the current generators are representatives
of a much smaller subgroup.

\subsection{Two estimates for simple groups}\label{sec:simplebounds}

Let $T$ be a nonabelian simple group with $|T|\le 2^n$. For a
uniform $y\in T$ and any prime $p$, Babai, P\'alfy and Saxl
\cite[Corollary~1.3]{BPS} give an absolute constant $c_0>0$ such that
\begin{equation}\label{eq:regular}
 \Pr[p\nmid\ord(y)]\ \ge\ \frac{c_0}{\sqrt{\log |T|}}
 \ \ge\ \frac{c_0}{\sqrt n}.
\end{equation}
This bound will allow us to eliminate a prime divisor common to
several element orders. To bound the degree of the permutation
actions below we use Kohl's estimate \cite[Theorem~1]{Kohl}
\begin{equation}\label{eq:outer}
 |\operatorname{Out}(T)|\le 2\log |T|.
\end{equation}

\subsection{Finding one simple factor}\label{sec:descent}

The descent of Babai and Beals \cite[Sections~6--7]{BB} passes
to a nontrivial normal subgroup at each step. The subgroup can be
the whole current group. The point is that before reaching a simple
group we have a uniform lower bound on the probability of a strict
decrease.

\begin{lemma}\label{lem:descent}
Let $J_0$ be a nontrivial radical-free section of $H$, given by
representatives of generators and with equality and factored
element orders available in the section. In polynomial time with
error at most $\delta$ one can find representatives of generators
of one simple direct factor of $\Soc(J_0)$.
\end{lemma}

\begin{proof}
Start with $J=J_0$. Sample $x$ uniformly from $J\setminus\{1\}$ and
$z$ independently from $J$. Choose $p$ uniformly among the distinct
prime divisors of $\ord(x)$. Set
\[
 y=x^{\ord(x)/p},\qquad
 w=\begin{cases}
 [y,z]&\text{if }[y,z]\ne1,\\
 y&\text{if }[y,z]=1,
 \end{cases}
 \qquad J_{\rm new}=\gen{w}^J .
\]
Thus $y$ has order $p$, and $1\ne J_{\rm new}\trianglelefteq J$.
A normal closure can be computed on representatives by
\cref{lem:radtest}, since a surjection maps a normal closure onto
the normal closure of the images.

\smallskip
\noindent\emph{The factors preserved by descent.}
If $1\ne K\trianglelefteq J$ and $J$ is radical-free, then
$\Sol(K)$ is characteristic in $K$ and normal in $J$, so it is
trivial. Moreover $J$ permutes the simple factors of $\Soc(K)$.
For each orbit their product is a minimal normal subgroup of $J$.
Indeed, as in the proof of \cref{lem:socle}, every subgroup of the
orbit product that is normal in $J$ is a product of some of its
factors. The selected factors must form a $J$-invariant subset of a
single orbit, so this subset is either empty or the whole orbit. This proves
that every simple factor of $\Soc(K)$ is a factor of $\Soc(J)$.
Inductively, any simple group reached by the procedure is a factor
of $\Soc(J_0)$, and all subsequent steps preserve it.

\smallskip
\noindent\emph{A direct product with at least two factors.}
Suppose $J=\Soc(J)$ is not simple. For uniform $x\in J$ before
rejecting the identity, the first coordinate is nontrivial with
probability at least $1/2$. Given this coordinate, fix a prime
dividing its order. By independence and \eqref{eq:regular}, the
second coordinate has order coprime to this prime with probability
at least $c_0/\sqrt n$. The prime divides $\ord(x)$, so we choose
it with probability at least $1/n$. In that case the order of the
second coordinate divides $\ord(x)/p$. Thus $y$ has trivial second
coordinate, and $J_{\rm new}\le\gen{y}^J$ lies in the kernel of that
projection. The event already implies $x\ne1$, so conditioning on
this inequality preserves the lower bound $c_0/(2n^{3/2})$.

\smallskip
\noindent\emph{A group properly containing its socle.}
Suppose $J\ne\Soc(J)$. We first show that $J$ has a nontrivial
permutation image $D$ of degree $d\le 2n$. If $J$ moves a socle
factor, use its action on the at most $n$ factors. Otherwise $J$
normalizes each factor. If all the induced automorphisms were
inner, then for every element of $J$ we could multiply the
corresponding conjugating elements of the factors to obtain an
element of $\Soc(J)$ with the same action on the entire socle.
By \cref{lem:socle} the two elements would coincide. Hence some
factor has a nontrivial outer image, whose regular action has
degree at most $2n$ by \eqref{eq:outer}.

Choose a simple quotient $U$ of $D$ and let $\psi:J\to U$ be the
composite epimorphism. Only the analysis uses $\psi$. By
\cref{lem:perm-section}, $U$ has a faithful permutation action
of degree at most $d$.

We claim that for absolute constants $a,b>0$,
\[
 \Pr\bigl[\,|\psi(y)^U|\le (2n)^b\,\bigr]
 \ \ge\ \frac{1}{2n(2n)^a}.
\]
This is immediate for cyclic $U$. Otherwise we use the small
conjugacy class estimate of Babai and Beals \cite[Lemma~6.3]{BB}.
For a uniform nonidentity $u\in U$, with probability at least
$d^{-a}$ there is a prime $p\mid\ord(u)$ such that
$u^{\ord(u)/p}$ has at most $d^b$ conjugates in $U$. Their estimate
gives this bound even for a random prime divisor of $\ord(u)$
and for the larger orbit under all automorphisms.
Now $\psi(x)\ne1$ with probability
at least $1/2$, and conditional on that event $u=\psi(x)$ has the
required distribution. A prime with the stated property is chosen
among the divisors of $\ord(x)$ with probability at least $1/n$.
For this choice,
\[
 \psi(y)=\bigl(u^{\ord(u)/p}\bigr)^{\ord(x)/\ord(u)} .
\]
The centralizer of a power contains the centralizer of the element.
This proves the claim, including the case $\psi(y)=1$.

If $\gen{y}^J<J$ we already have a strict decrease. Otherwise
$\ker\psi$ cannot centralize $y$. By normality it would centralize
every conjugate of $y$, and hence lie in $Z(J)=1$, whereas $J$ is
not simple. Thus $C_J(y)$ is a proper subgroup of
$E=\psi^{-1}(C_U(\psi(y)))$. Conditional on $y$, we have
\[
 \Pr_z[1\ne[y,z]\in\ker\psi]
 =\frac{|E|-|C_J(y)|}{|J|}
 \ \ge\ \frac{1}{2\,|\psi(y)^U|}.
\]
On this event $J_{\rm new}\le\ker\psi<J$. Combining the bounds gives
a probability of strict decrease at least $1/(4n(2n)^{a+b})$ in
this case.

\smallskip
\noindent\emph{Number of steps.}
Let $\gamma$ be the smaller of the two lower bounds for a strict
decrease. Run $n$ blocks of
$\lceil\gamma^{-1}\ln(2n/\delta)\rceil$ steps. Conditional on the
past, a block starting at a nonsimple group fails to decrease its
order with probability at most $\delta/(2n)$. Every strict decrease
at least halves the order, and all groups reached are nontrivial.
Thus with probability at least $1-\delta/2$ the final group is
simple. This argument requires no test for simplicity. In sampling
$x$, each draw succeeds with probability at least $1/2$, so we may
truncate the rejection loop after logarithmically many trials in
the number of steps and $1/\delta$. We reserve the other $\delta/2$
for these cutoffs, sampling errors and errors in the elementary
operations.
\end{proof}

\subsection{Testing inner actions and centralizing a factor}\label{sec:inner}

Let $J$ be radical-free, with the same representation as in
\cref{lem:descent}, and let $T$ be a simple direct factor of its
socle. To find the remaining factors we will pass to $C_J(T)$.
Although this centralizer can have large index, we can first pass
to a subgroup of small index. Define
\[
 I_J(T)=\{x\in N_J(T): x\text{ induces an inner automorphism on }T\}.
\]
An element inducing conjugation by $t\in T$ differs from $t$ by
an element of $C_J(T)$. As $T\cap C_J(T)=Z(T)=1$, we obtain
\[
 I_J(T)=T\times C_J(T).
\]
The kernel of the action of $N_J(T)$ in $\operatorname{Out}(T)$
is $I_J(T)$. Therefore
\begin{equation}\label{eq:innerindex}
 [J:I_J(T)]\le [J:N_J(T)]\,|\operatorname{Out}(T)|.
\end{equation}
The first factor is the length of the orbit of $T$, at most $n$.
By \eqref{eq:outer} the second is at most $2n$.

\begin{lemma}\label{lem:gcd}
Given representatives of generators of $J$ and $T$, one can test
membership in $I_J(T)$ and compute representatives of generators of
$C_J(T)$ in polynomial time with error at most $\delta$.
\end{lemma}

\begin{proof}
First test whether $x\in J$ normalizes $T$. Since $T^x$ is a socle
factor, either $T^x=T$ or the two factors commute elementwise. These
possibilities are mutually exclusive because $T$ is nonabelian.
It suffices to test the commutators of generators of $T^x$ with
generators of $T$.

For $x\in N_J(T)$ we apply Leedham-Green's gcd test
\cite[Section~4.4, Theorem~4.6]{BS} to the automorphisms induced on $T$.
Draw independent uniform $h_1,\ldots,h_b\in T$. Let $m_a$ be the
order of the automorphism induced by $xh_a$. Starting with the
factored order of $xh_a$, remove prime factors as in
\cref{sec:elementary}, testing whether a power centralizes every
generator of $T$. This gives the exact order of the automorphism
even when the element $xh_a$ has larger order in $J$.

If the action of $x$ is outer, all $xh_a$ have the same nontrivial
image in $\operatorname{Out}(T)$, so the order of this image divides
every $m_a$. If $x\in I_J(T)$, write $x=tc$ with $t\in T$ and
$c\in C_J(T)$. Since $T$ is centerless, $m_a=\ord(th_a)$, and
the $th_a$ are independent uniform elements of $T$. Conditional
on $m_1$, any prime common to the $m_a$ must be among the at most
$n$ prime divisors of $m_1$. By \eqref{eq:regular} and a union bound,
\[
 \Pr[\gcd(m_1,\ldots,m_b)>1\mid x\in I_J(T)]
 \le n(1-c_0/\sqrt n)^{b-1}.
\]
We accept exactly when the gcd is one. Taking
$b=1+\lceil c_0^{-1}\sqrt n\ln(n/\varepsilon)\rceil$ bounds the
error of one test by $\varepsilon$ for ideal samples and orders.

Now write $I=I_J(T)$. We enumerate its right cosets by breadth-first
search from $I$, multiplying representatives on the right by
generators of $J$ and their inverses. The membership test suffices
since $Ir=Ir'$ if and only if $r(r')^{-1}\in I$. Choose $1$ as the
representative of $I$. For every transition $Ir\mapsto Irx=Ir'$
record the element $rx(r')^{-1}$. These elements generate $I$ by
Schreier's lemma. Indeed a word representing an element of $I$
traces a path from $I$ to itself, and multiplying the recorded
elements cancels all intermediate representatives. We stop with
failure if more than $2n^2$ cosets are encountered, which by
\eqref{eq:innerindex} cannot happen with correct tests.

Finally, for each resulting generator $x=tc$ of $I$, obtain a fresh
list of $m_a$ of gcd one, reporting failure if the test rejects.
We compute the projection onto $C_J(T)$ without knowing either
component of $x$, using the direct product decomposition as in
Babai, Beals and Seress \cite[Lemma~6.4]{BBS}. In fact,
\[
 (xh_a)^{m_a}=(th_a)^{m_a}c^{m_a}=c^{m_a}.
\]
The extended Euclidean algorithm gives integers $u_a$ with
$\sum_a u_a m_a=1$. Hence we can recover the required component as
\[
 \prod_{a=1}^b \bigl((xh_a)^{m_a}\bigr)^{u_a}
 =c^{\sum_a u_a m_a}=c .
\]
Doing this for each generator of $I$ gives generators of $C_J(T)$
because the projection from $I$ is surjective. All products and powers are formed on representatives.
The coset bound gives a polynomial upper bound on the number of
tests, so we can divide $\delta$ among the tests, the sampling
and the order computations.
\end{proof}

\paragraph{Recovering all the factors.}
Starting with $J=\bar H$, apply \cref{lem:descent} to obtain a factor
$T$ and record its list of representatives. Replace $J$ by
$K=C_J(T)$ using \cref{lem:gcd}. To justify repeating this procedure,
write $\Soc(J)=T\times P$, where $P$ is the product of the other
factors. The group $K$ contains $P$ and normalizes it, since $K$
fixes $T$ and permutes the remaining factors. Moreover
\[
 C_K(P)=C_J(T)\cap C_J(P)=C_J(\Soc(J))=1
\]
by \cref{lem:socle}. Every minimal normal subgroup of $K$ intersects
$P$ nontrivially, since otherwise it centralizes $P$. It is therefore
contained in $P$. Conversely, the products over the $K$-orbits
of factors of $P$ are minimal normal in $K$, by the orbit argument
in \cref{lem:descent}. It follows that $\Soc(K)=P$. In particular
$K$ is radical-free, since any nontrivial solvable normal subgroup
would contain a solvable minimal normal subgroup. If $P=1$, the
centralizer identity forces $K=1$.

Each iteration thus removes precisely one factor. Testing whether
all current generators are trivial in $\bar H$ detects termination.
After each step we shorten the list by \cref{lem:generation} to
prevent the sizes of successive Schreier lists from accumulating.
The at most $s\le n$ iterations produce the lists $Y_1,\ldots,Y_s$.
Their images generate $L/R$, so
\[
 \gen{Y_1\cup\cdots\cup Y_s}R=L.
\]
At this point we have no reason to assume that the subgroup
generated by the lists contains $R$.

\paragraph{Names and orders.}
Apply $\mathsf{NameSimple}$ of Holt, Leedham-Green and O'Brien
\cite[Sections~2.3--2.4]{HLG} to each $T_j$ with generating list
$\overline{Y_j}$ and strict order bound $|T_j|<2^{n+1}$.
Conditional on the preceding steps succeeding, every input is
nonabelian simple. The algorithm allows multiple encodings of the
same element and uses an oracle for factored element orders. Both
the identity test and the order oracle are implemented modulo $R$.
For groups of Lie type the underlying results determine the
characteristic and then the standard name \cite{LOChar,BKPS}.
The restrictions on exceptional families in the constructive
recognition algorithm of \cite{HLG} do not apply to
$\mathsf{NameSimple}$.

The name determines the isomorphism type, including the parameters
of the family. For $A_d$ we compute $d!/2$, for sporadic groups
we use the tabulated orders, and for groups of Lie type we use the
standard order formulas \cite{Atlas,Carter}. The rank and the bit
length of the field size are $O(n)$ by the same formulas. Thus all
orders can be evaluated in polynomial time. We need no explicit
isomorphism from a factor to a standard copy.

\begin{remark}\label{rem:smallclass}
For the computation of orders and bounds on permutation degrees
one can also avoid naming the alternating and sporadic factors.
For a factor $T$, sample a prime-order element $y$ as in
\cref{lem:descent} and enumerate $y^T$ by conjugating by generators
and their inverses, stopping a trial if a polynomial size bound is
exceeded. A completed enumeration gives a faithful permutation
action on the class. Its kernel is normal in $T$ and cannot be all
of $T$, since $1\ne y$ and $Z(T)=1$. The stabilizer computation
below then gives $|T|$.

For $T=A_d$ we have $2^{d-2}\le d!/2\le 2^n$. Thus the bound
$(n+2)^b$ from the small class estimate in \cref{lem:descent}
suffices with probability at least $(n+2)^{-a}$ per trial, using
the random prime version of \cite[Lemma~6.3]{BB}. Enlarge the
bound to include the orders of the sporadic groups and the Tits
group. After $\lceil(n+2)^a\ln(1/\delta)\rceil$ unsuccessful
independent trials, treating the remaining group as a group of
Lie type and invoking \cite{LOChar,BKPS} incurs probability at
most $\delta$ of misclassifying a group outside that family.
A completed enumeration for a group of Lie type supplies the same
order and permutation degree information.
\end{remark}

\subsection{A faithful permutation action of the quotient by the socle preimage}
\label{sec:cosets}

\begin{proof}[Completion of the proof of \cref{prop:structure}]
For each generator $x$ of $H$, the image of $j$ in the action on
the factors is the unique $a$ for which $T_j^{\bar x}$ and $T_a$
do not commute elementwise. This can be determined on the lists
$Y_j^x$ and $Y_a$ by testing commutators for membership in $R$.
The kernel of this action is $\Pker(H)$. Its elements can still
induce outer automorphisms on individual factors. For black-box groups
of given finite characteristic, Babai, Beals and Seress
\cite[Theorems~5.1 and~5.2]{BBS} compute a faithful permutation
action of $\Pker(H)/L$ and determine $[H:R]$. Adapting their
construction, we obtain a single faithful action of $H/L$ on at
most $2n$ points.

Choose one index $j$ from each orbit on the factors and denote
the set of chosen indices by $\mathcal J$. For $j\in\mathcal J$
let $\mathcal O_j$ be the orbit of $T_j$ and let $I_j$ be the
preimage of $I_{\bar H}(T_j)$ in $H$. Let $H$ act by right
multiplication on the disjoint union
$\mathcal X=\bigsqcup_{j\in\mathcal J} I_j\backslash H$ of its
right coset spaces. By \eqref{eq:innerindex} and \eqref{eq:outer},
\begin{equation}\label{eq:degree}
 |\mathcal X|
 =\sum_{j\in\mathcal J}[H:I_j]
 \le\sum_{j\in\mathcal J}|\mathcal O_j|\,|\operatorname{Out}(T_j)|
 \le 2\sum_{a=1}^s\log|T_a|
 \le 2n .
\end{equation}
Here all factors in one orbit have the same order, and the product
of their orders over all orbits is $|L/R|$. The coset enumeration
in \cref{lem:gcd} gives the permutation of each generator, since
we can test $x\in I_j$ by testing $\bar x\in I_{\bar H}(T_j)$.

The stabilizer of $I_jr$ is $r^{-1}I_jr$, the subgroup acting by
inner automorphisms on $T_j^{\bar r}$. As $j$ and $r$ vary, these
factors exhaust the socle. Thus an element $x$ fixes every point
precisely when it normalizes every $T_a$ and induces an inner
automorphism on each one. Choose $t_a\in T_a$ inducing that same
automorphism on $T_a$. The other $t_b$ centralize $T_a$, so
$\bar x(\prod_a t_a)^{-1}$ centralizes $\Soc(\bar H)$ and is trivial
by \cref{lem:socle}. Hence $x\in L$. Conversely, every element of
$L/R$ acts by an inner automorphism on each factor, proving that
the kernel is $L$.

We now compute generators of the kernel in $H$ using the
permutation kernel algorithm of Babai and Beals
\cite[Proposition~3.4]{BB}. We describe how to retain representatives
in $H$ throughout this computation. Order the points as
$\alpha_1,\ldots,\alpha_\ell$. Put $H_0=H$ and let $H_a$ be the
stabilizer of $\alpha_a$ in $H_{a-1}$. Given generators of $H_{a-1}$
and their permutations, enumerate the orbit of $\alpha_a$ and
store for each point an element of $H_{a-1}$ taking $\alpha_a$ to
that point. The Schreier construction in \cref{lem:gcd} gives
generators of $H_a$ in $H$. Apply \cref{lem:generation} to shorten
each list and compute the same products of permutations. Retaining
the group elements throughout is essential, since their permutations
are all trivial at the last step. We obtain
\[
 H_\ell=L,\qquad
 [H:L]=\prod_{a=1}^{\ell}|\alpha_a^{H_{a-1}}|,\qquad
 [H:R]=[H:L]\prod_{j=1}^s |T_j|.
\]
For $s=0$ we have $\bar H=1$, the action is empty, both products
are one and the original generators suffice.

The degree bound and the list reductions bound the number of
operations by a polynomial. We cap the factor search at $n$
iterations and the coset and stabilizer computations at the stated
size bounds. Conditional on all earlier calls being correct, each
call satisfies its input promises. Dividing the error budget among
the polynomially many calls and bounding the probability of the
first failure by a union bound gives the claimed success probability.
\end{proof}

In particular the index of the radical is available before its
generators. In the order formula of Section~1.2,
\begin{equation}\label{eq:order}
 |H|=|R|\left(\prod_{j=1}^s |T_j|\right)[H:L],
\end{equation}
only $|R|$ remains to be determined. We next use the generators
of $L$ and the lists $Y_j$ to construct generators of $R$.

\section{Generating the solvable radical and computing its index}\label{sec:rad}

Computing the index of the radical and finding generators for it
are distinct tasks. For matrix groups over $\mathbb F_p$, Babai,
Beals and Seress \cite[Theorems~2.4--2.5]{BBS} compute the index
for every prime $p$ and construct generators of the radical for
odd $p$. We now prove Theorem~1.1, which gives both outputs in
quantum polynomial time for any uniquely encoded black-box group $G$.
The algorithm constructs a single descending chain
\[
  G=G_0>G_1>\cdots>G_m .
\]
At level $i$ we are given generators of $G_i$. Set
\[
 R_i=\Sol(G_i),\qquad L_i=\Soc^*(G_i),\qquad
 L_i/R_i=T_{i,1}\times\cdots\times T_{i,s_i}.
\]
By \cref{prop:structure} we can compute generators of $L_i$, the
index $[G_i:L_i]$, and lists $Y_{i,j}\subseteq L_i$ whose images
modulo $R_i$ generate the individual factors $T_{i,j}$. In particular,
each element of $Y_{i,j}$ has trivial image on every other factor.
Write $\pi_{i,j}:L_i\to T_{i,j}$ for the coordinate maps. We already
obtain the numerical part of Theorem~1.1 at level zero, since
\begin{equation}\label{eq:radindex}
 [G_i:R_i]=[G_i:L_i]\prod_{j=1}^{s_i}|T_{i,j}|.
\end{equation}
The remaining task is to find generators of $R_i$. We first explain
how to distinguish its cosets in $L_i$. This will let us compute
$R_m$ directly and then recover $R_{m-1},\ldots,R_0$ in that order.

\subsection{Distinguishing cosets of the radical}\label{sec:labels}

Fix $i$ and omit it from the notation, writing $H=G_i$, $L=L_i$,
$R=R_i$, $s=s_i$, $T_a=T_{i,a}$, $Y_a=Y_{i,a}$ and
$\pi_a=\pi_{i,a}$. Since $T_a$
is centerless and $\overline{Y_a}$ generates it,
\begin{equation}\label{eq:coordinate}
 \pi_a(x)=1\quad\Longleftrightarrow\quad
 [x,y]\in R\quad\text{for every }y\in Y_a,\qquad x\in L.
\end{equation}
This supplies a test for a trivial coordinate without computing a
representative of that coordinate. To distinguish arbitrary values,
we apply Gharibi's random-translation construction
\cite[Section~2, equation~(2) and Theorem~5]{Gharibi13} to the
element-order function on each simple factor. The next lemma
gives a uniform lower bound on the probability that a nonidentity
translation changes the order. We then show how to evaluate the resulting labels
coherently on representatives in $L$.

\begin{lemma}\label{lem:separate}
There is an absolute $c_1>0$ such that, for every nonabelian simple
group $T$ of order at most $2^n$, distinct $a,b\in T$ and uniform
$y\in T$,
\[
 \Pr[\ord(ay)\ne\ord(by)]\ge c_1 n^{-3/2}.
\]
\end{lemma}
\begin{proof}
Put $p(d)=\Pr_y[\ord(dy)\ne\ord(y)]$. Uniformity and invariance of
element order under conjugation give $p(d^g)=p(d)=p(d^{-1})$.
If the orders of $dey$ and $y$ differ, then at least one of them
differs from the order of $ey$. Since $ey$ is uniform,
$p(de)\le p(d)+p(e)$. If $d$ and $y$ are independent uniform
elements, so are $dy$ and $y$. Conditional on any $y\ne1$, choose
a prime dividing $\ord(y)$. By \eqref{eq:regular}, the order of
$dy$ avoids that prime with probability at least $c_0/\sqrt n$.
Consequently
\[
 \mathbb E_d p(d)\ge (1-|T|^{-1})c_0/\sqrt n.
\]
For each fixed $d\ne1$, the covering theorem of Liebeck and Shalev
\cite[Theorem~1.1]{LS} applied to the conjugation-invariant subset
$\{1\}\cup d^T\cup(d^{-1})^T$ expresses every element of $T$ as a
product of at most $C\log|T|$ members of this subset for an absolute
$C$. Subadditivity therefore gives $p(g)\le Cn\,p(d)$ for every
$g\in T$. Comparing with the lower bound on the mean yields
$p(d)\ge (c_0/2C)n^{-3/2}$. Now take $d=ab^{-1}$ and use the
uniform element $by$ in place of $y$.
\end{proof}

\begin{proposition}\label{prop:hide}
Given the data of \cref{prop:structure}, one can construct in quantum
polynomial time a circuit that, with probability at least $1-\delta$
over its construction, coherently evaluates a function $F$ hiding
$R$ in $L$. On the same event, for every subgroup $V\le L$ the
restriction $F|_V$ hides $V\cap R$ in $V$.
\end{proposition}
\begin{proof}
Choose independent uniform $r_1,\ldots,r_b\in L$ and define
\begin{equation}\label{eq:signature}
 F(x)=\bigl(\ord(\pi_a(xr_j))\bigr)_{1\le a\le s,\ 1\le j\le b}.
\end{equation}
Encode each order in $n+1$ bits, so the output has length
$(n+1)sb$. For $s=0$ the empty tuple is a constant label.
Since $\bigcap_{a=1}^s\ker\pi_a=R$, elements in the same coset of
$R$ have equal labels. For each pair in distinct cosets choose a
coordinate $a$ on which the two elements differ. The elements
$\pi_a(r_j)$ are independent uniform elements of $T_a$. By
\cref{lem:separate}, the probability that all $b$ comparisons on
that coordinate fail to distinguish them is at most
$\exp(-bc_1n^{-3/2})$. There are at most $2^{2n}$ ordered pairs in
$L$. Taking
\[
 b=\left\lceil c_1^{-1}n^{3/2}
 \bigl(2n\ln 2+\ln(4/\delta)\bigr)\right\rceil
\]
makes the probability of any unintended collision at most
$\delta/4$. The same shifts work simultaneously on the entire domain.

We next construct a reversible circuit for these labels. Factor
$Q_a=|T_a|$ once for each coordinate, using \cite{Shor}.
For $w=xr_j$ and each $p^{e_p}$ exactly dividing $Q_a$, compute
\[
 d_p=\max\{d:0\le d\le e_p,\ 
       [w^{Q_a/p^d},y]\in R\ \text{for every }y\in Y_a\}.
\]
By \eqref{eq:coordinate} we are testing precisely the divisibility
$\ord(\pi_a(w))\mid Q_a/p^d$. Thus the answer is
$\prod_{p\mid Q_a}p^{e_p-d_p}$. These computations use only
group operations, integer arithmetic and the classical test of
\cref{lem:radtest}.

Fix a single random tape for that test with per-input error at most
$\delta/(4\cdot 2^n)$. A union bound over $H$ shows that, except
with probability $\delta/4$, this deterministic circuit is correct
on every argument that can arise. Its size remains polynomial, since
the logarithm of the reciprocal error is $O(n+\log(1/\delta))$.
Use the remaining error allowance for factoring and nearly uniform
sampling. Hardwire the preprocessing data, compute the fixed-length
tuple reversibly, add it into the output register and reverse the
computation. On the joint good event this is an exact oracle for
\eqref{eq:signature}, including on superpositions. No random bits
are resampled during an oracle call. For any $V\le L$ and $x,y\in V$
we then have
\[
 F(x)=F(y)\quad\Longleftrightarrow\quad xy^{-1}\in R
 \quad\Longleftrightarrow\quad xy^{-1}\in V\cap R .
\]
The shifts $r_j$ remain the original elements of $L$, even when
we restrict the input to $V$.
\end{proof}

Returning to level $i$, we have constructed the function of (1.2)
with polynomial output length $\ell_i$,
\[
 F_i:L_i\longrightarrow\{0,1\}^{\ell_i},\qquad
 F_i(x)=F_i(y)\quad\Longleftrightarrow\quad xy^{-1}\in R_i .
\]
We used only a membership test for $R_i$. In particular, we can
store this circuit now and later restrict it to a subgroup whose
generators become available only on the return from the recursion.

\subsection{When the recursion stops}\label{sec:base}

If $s_i=0$, then $G_i=R_i$ by \cref{lem:socle}, so we can return
the given generators. Otherwise, applying \cref{thm:ims} to $F_i$
on $L_i$ would cost time polynomial in the input length and
\[
 \nu(L_i/R_i)=\max_{1\le j\le s_i}\mu(T_{i,j}).
\]
We use the following sufficient test, which can be evaluated from
the names and orders of the factors. Stop if every factor is
alternating, sporadic, the Tits group \({}^2F_4(2)'\), or has order
at most $(2n+1)^{30}$.

To see why this suffices, consider the factors separately. An alternating group $A_d$ has an action
of degree $d\le n+2$, since $d!/2\le2^n$. The sporadic groups and
the Tits group have bounded order. The regular action of any
remaining group on the list has degree at most $(2n+1)^{30}$.
These bounds are uniform even when the direct product has
exponential order. The exponent $30$ is a convenient choice because
\[
 |{}^2F_4(q)|=q^{12}(q^6+1)(q^4-1)(q^3+1)(q-1)<q^{30}
 \qquad(q\ge8).
\]
Thus any Ree factor of this type selected for a recursive step
necessarily has $q>2n+1$, as needed in \cref{sec:ree}. We need
neither the exact value of $\mu(T_{i,j})$ nor a permutation
representation of each factor.

When the test succeeds, \cref{thm:ims} thus gives generators of
$R_i$ in quantum polynomial time. If the test fails, we descend
even if a better permutation degree bound happens to exist.

\subsection{Constructing a smaller subgroup}\label{sec:conditions}

Choose a factor $S=T_{i,j}$ that fails the test and put
$\pi_i=\pi_{i,j}:L_i\to S$. By the classification of finite simple
groups, $S$ is of Lie type. We will construct $G_{i+1}=D\le L_i$
satisfying precisely the two conditions (1.3) and (1.4),
\begin{equation}\label{eq:step}
 |D|\le \tfrac12|G_i|,\qquad \gen{D\cap R_i}^{L_i}=R_i .
\end{equation}
For the first inequality it suffices to keep $\pi_i(D)$ inside
a fixed proper subgroup of $S$. For the second equality we must
ensure that $D$ contains enough elements of $R_i$ to generate it
by conjugation in $L_i$. We will achieve this by sampling elements
of $L_i$, even though we cannot yet sample from $R_i$.

We need two results about the selected factor. We prove them in
\cref{thm:families}, using
\cref{sec:suz,triality:main} for the Suzuki and triality groups.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $S$ is not a large Ree group \({}^2F_4(q)\), we can find
$t_i\in\gen{Y_{i,j}}$ such that $u_i=t_iR_i$ has order two in
$S\le L_i/R_i$. The element $t_i$ may have larger order.
\item If $S={}^2F_4(q)$, the stopping test gives $q>2n+1$.
The powering procedure of \cref{sec:ree} produces generators of a
subgroup $D\le\ker\pi_i$ with $\gen{D\cap R_i}^{L_i}=R_i$.
Since $\pi_i$ is onto, $[L_i:D]\ge |S|$ in this case.
\end{enumerate}
Both procedures run in quantum polynomial time with arbitrarily
small error. Finding $t_i$ in case~\textup{(i)} is the main technical
part of the argument. Given $t_i$, the construction below is the
same for all simple groups in that case.

\subsection{Growth of the sampled subgroup}\label{sec:growth}

Write $L=L_i$, $R=R_i$ and $\pi=\pi_i$. Suppose the first $a$
samples generate $D=\gen{z_1,\ldots,z_a}$, with $D=1$ for $a=0$.
Suppose $\gen{D\cap R}^L<R$. We will show that the next sample
lies outside $D$ with probability at least a constant $\gamma>0$.
Each time this happens, adjoining the sample at least doubles $|D|$.
Since $|D|\le2^n$, this can happen at most $n$ times. We only need
to track the growth of $D$ itself, even if $D\cap R$ stays unchanged
for several steps.

To bound this probability we pass to an elementary abelian quotient
of $R$, adapting the argument of Babai, Beals and Seress
\cite[Section~6, Lemmas~6.2--6.3 and Algorithm~2a]{BBS}. Their
samples lie in the radical, so they can count increases of the
normal closure of the sampled elements. Our samples can lie outside
$R$, which is why we count increases of $D$.

We choose $M\trianglelefteq L$ inside $R$ so that in $L/M$ the image
of $D$ meets $R/M$ only in the identity. We can then use translations
by elements of $R/M$ to bound the probability of landing in $DM$.

\begin{lemma}\label{lem:growth}
At any stage with $H_D=\gen{D\cap R}^{L}<R$, let $M$ be maximal
among the proper subgroups of $R$ that contain $H_D$ and are normal
in $L$. Then $V=R/M$ is a nonzero elementary abelian $\ell$-group
for some prime $\ell$, with an action of $L/R$ by conjugation,
and $(DM/M)\cap V=1$.

Suppose that, conditional on the preceding choices, the next sample
$z\in L$ satisfies $\Pr[z\notin DM]\ge\gamma>0$ for such a choice of $M$ at
every unfinished stage. After
$\lceil 8(n+\ln(1/\delta))/\gamma\rceil$ samples, the resulting
subgroup satisfies $\gen{D\cap R}^L=R$ except with probability
at most $\delta$.
\end{lemma}
\begin{proof}
The subgroup $V$ is minimal normal in $L/M$ and solvable. Its derived
subgroup is characteristic and proper, so $V$ is abelian. For a
prime $\ell$ dividing $|V|$, the subgroup killed by $\ell$ is
nontrivial and characteristic. It is therefore all of $V$.
We regard $V$ as a vector space over $\mathbb F_\ell$, of dimension
at most $n$. Because $V$ is abelian, conjugation factors through
$L/R$. Also $DM\cap R=(D\cap R)M=M$.

Whenever $z\notin DM$ the subgroup $\gen{D,z}$ strictly contains $D$.
The condition $H_D=R$ is preserved by enlarging $D$. Counting all
subsequent trials as successes after this condition holds, the
number of successes dominates a binomial variable of mean at least
$8(n+\ln(1/\delta))$. A Chernoff bound gives fewer than $n$
successes with probability at most $\delta$. There can be at most
$n$ strict enlargements, and if there have been $n$ then $2^n\le |D|\le |L|\le 2^n$,
which forces $D=L$.
No test of $H_D=R$ and no computation of $M$ is needed.
\end{proof}

\subsection{The centralizer construction}\label{sec:bray}

Borovik \cite[discussion after Theorem~2.3 of the preprint]{Borovik01}
proposed recursing on involution centralizers to detect a nontrivial
$p$-core, the largest normal $p$-subgroup. For algorithms in odd
characteristic see Parker and Wilson \cite[Theorem~7 and Algorithm~42]{PW}
and Yal{\c c}{\i}nkaya \cite[Algorithm~8.3]{Yalcinkaya10}. Here
we use a centralizer in a simple quotient to construct a single
proper subgroup $D<L$ such that $\gen{D\cap R}^L=R$. This allows
us to recover generators of the entire radical after one recursive
call.

We now treat case~\textup{(i)} of \cref{sec:conditions}. Suppress
the level index on $t_i$ and $u_i$ as well.

\begin{proposition}\label{prop:bray}
Suppose $t\in L$ satisfies $tR=u$ for an involution $u$ of the
direct factor $S\le L/R$. Given $t$, one can construct generators of a
subgroup satisfying \eqref{eq:step} in bounded-error quantum
polynomial time.
\end{proposition}

\begin{proof}
We adapt Bray's involution-centralizer construction \cite{Bray}
to the simple quotient. For independent uniform $x\in L$ set
\[
 a=tt^x,\qquad m=\ord(\pi(a)).
\]
Keep the trial if $m$ is odd, including $m=1$, and in that case put
\begin{equation}\label{eq:bray}
 z=xa^{(m-1)/2}.
\end{equation}
We compute $m$ by stripping prime powers from $|S|$, using
\eqref{eq:coordinate} on powers of $a$. With $s=\pi(x)$ and
$v=uu^s$ we have $v^u=v^{-1}$ and $u^s=uv$. Consequently
\[
 u^{\pi(z)}=(uv)^{v^{(m-1)/2}}=uv^m=u .
\]
Here $u^{v^k}=uv^{2k}$ follows from $v^u=v^{-1}$.
Thus $\pi(z)\in C_S(u)$ even though $t$ need not be an involution
in $L$.

The image $s$ is uniform in $S$. The probability that $uu^s$ has
odd order is bounded below by an absolute positive constant for
exceptional groups and by $c/d$ for classical groups of natural
dimension $d$, for an absolute $c>0$. These are
\cite[Theorems~1 and~2]{PW} in odd characteristic and
\cite[Theorems~1 and~2]{LieProd} in characteristic two. They apply
to every involution in the simple group. Since $d=O(n)$, we can
obtain polynomially many independent retained trials with polynomial
cost, using the rejection bounds of \cref{sec:model}.

\smallskip
\noindent\emph{The order bound.}
Let $D$ be generated by the retained elements $z$. Then
$\pi(D)\le C_S(u)<S$, the strict inclusion following from $Z(S)=1$.
Hence $[L:D]\ge2$, which implies $|D|\le |G_i|/2$.

\smallskip
\noindent\emph{The normal closure bound.}
Fix a stage at which $\gen{D\cap R}^{L}<R$ and choose $M,V$
as in \cref{lem:growth}. We claim that $u\in S\le L/R$ fixes a
nonzero vector of $V$. In fact, if its matrix $U$ had $U-I$ invertible,
then $(U-I)(U+I)=0$ would imply $U=-I$. In characteristic two this
already contradicts invertibility. In odd characteristic the action
of $S$ would be nontrivial and therefore faithful, but the
nonidentity element $u$ would act by a central scalar. This would
contradict $Z(S)=1$.

Choose $r\in R$ representing a nonzero fixed vector $rM$.
Then $[t,r]\in M$ since $tR=u$. The bijection $x\mapsto rx$
preserves the retention event and the integer $m$. Modulo $M$ it
preserves $tt^x$, since $t^{rx}=(t^r)^x\equiv t^x\pmod M$.
Consequently it sends the output $zM$ to $(rM)(zM)$.
The conditional distribution of $zM$ given retention is invariant
under this translation. As $(DM/M)\cap V=1$, the subgroup $DM/M$
and its left coset by $rM$ are disjoint. They have equal probability,
so $\Pr[z\notin DM\mid m\text{ odd}]\ge1/2$. Apply
\cref{lem:growth} with $\gamma=1/2$. This proves both conditions
of \eqref{eq:step}.
\end{proof}

\subsection{Recovering the radical}\label{sec:return}

We turn to the reverse traversal of the chain. For $D=G_{i+1}$ we
will know generators of $\Sol(D)$. This group may be larger than
$D\cap R_i$, but we can remove the additional elements using the
circuit stored at level $i$.

\begin{lemma}\label{lem:recover}
Let $D\le L_i$. Given generators of $\Sol(D)$, we can compute
generators of $D\cap R_i$ in bounded-error quantum polynomial time.
If $D$ satisfies \eqref{eq:step}, we can also compute generators of
$R_i$ in the same time bound.
\end{lemma}
\begin{proof}
Since $R_i$ is solvable and normal in $G_i$, the subgroup $D\cap R_i$
is solvable and normal in $D$. Hence $D\cap R_i\le\Sol(D)\le D$.
Intersecting these inclusions with $R_i$ gives
\begin{equation}\label{eq:recovery}
 D\cap R_i=\Sol(D)\cap R_i
           =\{x\in\Sol(D):F_i(x)=F_i(1)\},
\end{equation}
where the last equality holds on the success event of \cref{prop:hide}.
In fact, $F_i|_{\Sol(D)}$ distinguishes all cosets of this
intersection. We apply \cref{thm:ims} with domain $\Sol(D)$ and
this restricted oracle. The quotient $\Sol(D)/(D\cap R_i)$ is
solvable, so its $\nu$ parameter is one, irrespective of the degrees
of the simple factors of $L_i/R_i$. This gives generators of
$D\cap R_i$. Under \eqref{eq:step}, taking their normal closure in
$L_i$ by \cref{lem:radtest} gives generators of $R_i$.
\end{proof}

\subsection{The full algorithm and its running time}

\begin{proof}[Proof of Theorem~1.1]
Start with $G_0=G$. At level $i$ compute the data of
\cref{prop:structure}. Record the integer in \eqref{eq:radindex}
for $i=0$. Construct $F_i$ by \cref{prop:hide}. If the criterion
of \cref{sec:base} holds, set $m=i$ and compute generators of $R_m$
as described there. Otherwise use \cref{thm:families} and, in
case~\textup{(i)}, \cref{prop:bray} to construct $G_{i+1}\le L_i$.
Retain the generators of $L_i$ and the circuit for $F_i$.

By \eqref{eq:step}, $|G_i|\le 2^{-i}|G|$, so $m\le n$. For
$i=m-1,\ldots,0$, apply \cref{lem:recover} with $D=G_{i+1}$.
Explicitly, the restricted oracle $F_i|_{R_{i+1}}$ hides
\[
 N_i=R_{i+1}\cap R_i=G_{i+1}\cap R_i
 \qquad\text{and}\qquad
 R_i=\gen{N_i}^{L_i}.
\]
The first return step uses the generators of $R_m$ from the stopping
test. Inductively each subsequent step has generators of its domain
$R_{i+1}$ available. This proves that the final list generates
$R_0=\Sol(G)$. Together with the stored index it gives both outputs
claimed in the theorem. If $G$ is solvable the chain has length zero
and the stored index is one. For an empty input list we return the
empty list and index one directly.

\emph{Running time.}
There is only one recursive call at each level. Shorten each new
generating list by \cref{lem:generation} and store its elements in the
original $n$-bit encoding. In particular, the membership test for
$R_i$ is built directly from generators of $G_i$ by
\cref{lem:radtest}. It does not call any earlier membership test.
Consequently the circuits for $F_i$ have polynomial size uniformly
in $i$. There are at most $n+1$ sets of data to store. The number
of calls to \cref{thm:ims} is at most $m+1$ before amplification.
The stopping test bounds its parameter at the bottom, and the
parameter is one at every return step.

\emph{Success probability.}
Fix $0<\delta<1/2$. Impose the stated bounds on recursion depth,
generator lists, orbit sizes and search lengths on every branch,
reporting failure if a bound is exceeded. Assign error at most
$\delta/(n+1)$ to each level, including its return step. Split
this allowance among the polynomially many operations at that
level, using \cref{sec:model,sec:ims} for sampling and amplification.
For instance, in \cref{prop:bray} take the number of retained trials
in \cref{lem:growth} with $\gamma=1/2$ and allocate a separate
failure allowance to obtaining each retained trial. The trial
bounds and all the precision parameters are polynomial in $n,k$
and $\log(1/\delta)$. Conditional on correctness up to any call,
its hypotheses hold, so a union bound over the first error gives
total failure probability at most $\delta$. In particular, we can
take $\delta=2^{-n}$ for $n\ge2$.
\end{proof}

\section{Group order, order verification and membership}\label{sec:order}

Watrous \cite[Section~5]{Watsolv} asked how far the algorithms for
solvable groups extend to arbitrary finite groups, singling out
the computation of the group order. Ivanyos, Magniez and Santha
\cite[Corollary~5 and Theorem~6 of the preprint]{IMS} gave algorithms
for order and constructive membership with running time polynomial
in the input length and $\nu(G)$. For matrix groups of odd
characteristic and certain families in characteristic two,
Babai, Beals and Seress \cite[Remark~3.6]{BBS} observed that their
algorithms together with Shor's yield quantum polynomial-time
algorithms for order and membership. Here we compute the order
and decide membership for arbitrary finite black-box groups with
unique encodings.

Theorem~1.1 gives both a generating set for $R=\Sol(G)$ and its
index. As in Section~1.2, we use the generating set to compute the
only factor in (1.5) that is still unknown.

\begin{proof}[Proof of Corollary~1.2]
Apply \hyperref[thm:radical]{Theorem~1.1} to the given generators of
$G$. Since $R$ is solvable and its elements retain their original
unique encodings, we can apply \cref{thm:wat} to the returned list.
Multiplying the resulting order by the index gives
\[
 |G|=|R|\,[G:R]
     =|R|\left(\prod_{j=1}^s|T_j|\right)[G:\Soc^*(G)],
\]
where the second equality follows from \eqref{eq:radindex} at
$i=0$. Each integer has at most $n+1$ bits. If the two algorithms
have error at most $\delta/2$ each, the product is correct with
probability at least $1-\delta$. Both computations and the final
integer multiplication run in time polynomial in $n,k$ and
$\log(1/\delta)$.
\end{proof}

Verifying a proposed order was a separate question of Watrous
\cite[Section~6]{watrous2000succinct}. Le Gall, Nishimura and Thakkar
\cite[Theorem~1.1 and Corollaries~1.1--1.2]{LNT} gave
$\mathrm{QCMA}$ protocols for this problem and for group
non-membership. Computing the order removes the need for a witness.

\begin{proof}[Proof of Corollary~1.3]
Given a proposed order $m$ in binary, compute $|G|$ with error at
most $1/3$ and accept exactly if the output equals $m$. Whenever
the computation is correct the decision is correct, for both
positive and negative instances. Thus group order verification
belongs to $\mathrm{BQP}$.
\end{proof}

\begin{proof}[Proof of Corollary~1.4]
We use the order comparison of Watrous \cite[Section~4.1]{Watsolv}.
For the given ambient group element $h$ put
$G^+=\gen{g_1,\ldots,g_k,h}$. Since $G\le G^+$ and both groups are
finite,
\[
 h\in G \quad\Longleftrightarrow\quad G=G^+
          \quad\Longleftrightarrow\quad |G|=|G^+|.
\]
Compute both orders with error at most $1/6$ each and accept if
they agree. A union bound gives error at most $1/3$. Complementing
the decision also gives a $\mathrm{BQP}$ algorithm for group
non-membership.
\end{proof}

Membership lies in $\mathrm{NP}$ by the
straight-line program bound of Babai and Szemer\'edi \cite{babai1984complexity}.
For non-membership, earlier bounds include $\mathrm{AM}$ \cite{babai1992bounded},
$\mathrm{QMA}$ \cite{watrous2000succinct} and $\mathrm{SZK}$
\cite[p.~257]{FennerZhang15}. In the oracle problem of Aaronson
\cite[Section~2.2]{Aaronson05}, the subgroup is fixed for each input
length $n$. At most $n$ generators suffice, since each strict
enlargement at least doubles the order. Giving these generators as
classical advice places this particular problem in
$\mathrm{BQP}/\mathrm{poly}$ relative to the group oracle.

\section{The hidden normal subgroup problem}\label{sec:nhsp}

Let $G=\gen{g_1,\ldots,g_k}$ and suppose we have coherent access to
a function $f:G\to\{0,1\}^m$ satisfying
\[
 f(x)=f(y)\quad\Longleftrightarrow\quad x^{-1}y\in N
\]
for some unknown normal subgroup $N\trianglelefteq G$. Our task is
to output generators of $N$.

Ettinger, H{\o}yer and Knill \cite{EHK04} established polynomial
quantum query complexity for arbitrary hidden subgroups of finite
groups. Their algorithm takes exponential time. Hallgren, Russell
and Ta-Shma \cite[p.~918 and Theorem~4.3]{HRT03} showed how Fourier
samples identify the largest normal subgroup contained in the hidden
subgroup, which here is $N$ itself. Efficient reconstruction by this
route also requires an efficient Fourier transform and a way to
compute generators of intersections of representation kernels.
Aaronson and Kuperberg \cite[pp.~132 and 148--149]{AK07} discussed
the running-time question for normal hidden subgroups in their
approach to group non-membership.

The algorithm of Ivanyos, Magniez and Santha \cite{IMS}
already handles solvable groups and permutation groups in polynomial
time. In general, a direct application of \cref{thm:ims} has cost
polynomial in the input length and $\nu(G/N)$. The latter
parameter can be exponentially large. Following Section~1.3, we will compute
generators of a subgroup $K$ with
\begin{equation}\label{eq:nhsp-goal}
 N\le K\le G,\qquad \nu(K/N)\le 2n .
\end{equation}
The restriction $f|_K$ then hides exactly $N$ and has the same
evaluation cost as $f$.

\subsection{Determining the intersection with the socle}
\label{sec:nhsp-test}

Put $R=\Sol(G)$ and $L=\Soc^*(G)$, write $p:G\to\bar G=G/R$
for the quotient map, and let $\bar N=p(N)=NR/R$. Compute the
data of \cref{prop:structure}, in particular the lists $Y_j$
representing generators of the factors of
\[
 P=L/R=\Soc(\bar G)=T_1\times\cdots\times T_s .
\]
Since $\bar N\trianglelefteq\bar G$, we have
$\bar N\cap T_j\trianglelefteq T_j$. Thus $\bar N\cap T_j$ is
either $1$ or $T_j$. By \cref{lem:socle} and its proof, the normal
subgroup $\bar N\cap P$ of $P$ is the product of precisely the
factors in the second case.

For each $j$ choose $x_j\in Y_j$ with $p(x_j)\ne1$ using
\cref{lem:radtest}. Such an element exists because $p(Y_j)$
generates $T_j$. The question is whether $x_jR$ contains an element
of $N$. A query at $x_j$ alone tells us only whether $x_j$ itself
belongs to $N$.

We now use \hyperref[thm:radical]{Theorem~1.1} to compute a generating
list $X_R$ for $R$. Form
\[
 H_j=\gen{X_R,x_j}=\gen{R,x_j}.
\]
It is solvable, since $R$ is solvable and $H_j/R$ is the cyclic
group generated by $x_jR$. Therefore $\nu(H_j/(H_j\cap N))=1$.
Apply \cref{thm:ims} to $f|_{H_j}$ to obtain a generating list
$X_j$ for $H_j\cap N$.

\begin{lemma}\label{lem:nhsp-test}
For each $j$ we have $T_j\le\bar N$ if and only if
$X_j\setminus R\ne\varnothing$.
\end{lemma}
\begin{proof}
Since $R\le H_j$,
\begin{equation}\label{eq:nhsp-test}
 p(H_j\cap N)=p(H_j)\cap \bar N=\gen{x_jR}\cap \bar N .
\end{equation}
For the first equality, the forward inclusion is immediate. If
$h\in H_j$ and $y\in N$ have the same image, then $y\in hR\subseteq H_j$,
which gives the reverse inclusion. Since $1\ne x_jR\in T_j$,
the last intersection is nontrivial precisely when
$T_j\cap\bar N=T_j$. The left-hand side is generated by $p(X_j)$
and is nontrivial precisely when some member of $X_j$ is outside
$R$.
\end{proof}

We decide whether $X_j\setminus R$ is nonempty by applying
\cref{lem:radtest} to each member of the returned list.
In particular we never require an oracle on $\bar G$ hiding $\bar N$.

\subsection{Constructing the subgroup \texorpdfstring{$K$}{K}}
\label{sec:nhsp-ambient}

Let $A$ be the product of the factors $T_j$ contained in $\bar N$
and let $B$ be the product of the remaining factors. Then
\[
 P=A\times B,\qquad A=\bar N\cap P .
\]
Conjugation by $\bar G$ permutes the factors and preserves $\bar N$,
so it preserves both subproducts. In particular $B$ and $\bar N$
are normal in $\bar G$ and
$[\bar N,B]\le\bar N\cap B=A\cap B=1$. They therefore centralize
each other. Define $K$ to be the preimage in $G$ of the centralizer
of $B$ in $\bar G$,
\begin{equation}\label{eq:nhsp-ambient}
 K=p^{-1}\bigl(C_{\bar G}(B)\bigr).
\end{equation}
We have $NR=p^{-1}(\bar N)\le K$.

To compute generators, write $B=T_{j_1}\times\cdots\times T_{j_t}$,
put $J_0=\bar G$ and successively compute
\[
 J_a=C_{J_{a-1}}(T_{j_a})\qquad (1\le a\le t)
\]
using Leedham-Green's gcd test as in \cref{lem:gcd}. The argument
following that lemma shows that $J_a$ is radical-free with socle
$A\times\prod_{b>a}T_{j_b}$. Consequently each subsequent factor is
still a direct factor of the current socle and its original list of
representatives can be used. The result is a list $Z\subseteq G$
with $\gen{p(Z)}=J_t=C_{\bar G}(B)$. Since $\ker p=R$, adjoining
the previously computed generators gives $K=\gen{X_R,Z}$.
Indeed, each element of $K$ has the same image as some element of
$\gen{Z}$ and differs from it by an element of $R$.

\subsection{Recovering the hidden subgroup}\label{sec:nhsp-recover}

The only remaining issue is to bound $\nu(K/N)$. We will show that
every nonabelian composition factor of $K/N$ is a section of $G/L$,
so the permutation representation of \cref{sec:cosets} suffices.

\begin{proof}[Proof of Corollary~1.5]
Compute $K$ as above. Since $B$ is a product of centerless groups,
the centralizer of $B$ in $P=A\times B$ is exactly $A$. Hence
\[
 (K\cap L)/R=C_{\bar G}(B)\cap P=A\le\bar N .
\]
It follows that $K\cap L\le NR\le K$. The map $k\mapsto kL$
identifies $K/(K\cap L)$ with the subgroup $KL/L$ of $G/L$.
Furthermore, $k(K\cap L)\mapsto kNR$ is a well-defined surjection
from $K/(K\cap L)$ onto $K/NR$. Thus $K/NR$ is a quotient of a
subgroup of $G/L$. By \eqref{eq:degree} and \cref{lem:perm-section}
its nonabelian composition factors all embed into $\Sym(2n)$.

Finally, $NR/N\cong R/(R\cap N)$ is solvable, while the quotient
of $K/N$ by $NR/N$ is $K/NR$. It follows that
\[
 \nu(K/N)=\nu(K/NR)\le 2n.
\]
This proves \eqref{eq:nhsp-goal}. We now apply the algorithm of
Ivanyos, Magniez and Santha \cite[Theorem~8 of the preprint]{IMS}
to the original hiding function restricted to $K$. By \cref{thm:ims}
it returns generators of $K\cap N=N$ in quantum polynomial time.

The construction also covers the empty products. If $B=1$, the
centralizer is all of $\bar G$ and $K=G$. If $A=1$, then $B=P$
and \cref{lem:socle} gives $K=R$. In particular, if $G$ is solvable
there are no factor tests and the last call is on $G$ itself.

For the running time we use $s\le n$ by \cref{lem:socle}.
After radical generation there are $s$ calls to \cref{thm:ims}
on solvable domains and one on $K$, before amplification.
At most $s$ centralizer computations are needed, with lists shortened
by \cref{lem:generation} after each step. For error at most $\delta$,
allocate $\delta/(2(s+1))$ to each hidden subgroup computation using
\cref{sec:ims} and divide the remaining $\delta/2$ among the other
calls. As in the proof of Theorem~1.1, impose the stated bounds on
all branches and take a union bound over the first error. This gives
running time polynomial in $n,k,m$ and $\log(1/\delta)$.
\end{proof}

A complementary result of Imran and Sands
\cite[Theorem~1.1]{ImranSands26} allows arbitrary hidden subgroups
in nilpotent groups of fixed class. Their exact algorithm assumes
the prime divisors of the group order, exact Fourier transforms
modulo those primes and reversible access to a purification of the
subgroup state. In Corollary~1.5 the ambient group is arbitrary,
and the promise of normality enables the restriction to $K$.

\section{Finding a first involution and the Ree case}\label{sec:inv}

We return to the choice of a smaller subgroup at a nonterminal step
of the radical algorithm. Fix the selected factor $S$ and abbreviate
\[
 R=\Sol(G_i),\qquad L=\Soc^*(G_i),\qquad
 S=T_{i,j},\qquad \pi=\pi_i\colon L\longrightarrow S .
\]
Let $Y_S=Y_{i,j}$ be the list supplied by \cref{prop:structure} and
put $H=\gen{Y_S}$. The image of $H$ in $L/R$ is precisely the direct
factor $S$. In particular, $\pi$ maps $H$ onto $S$ with kernel
$H\cap R$. Working in $H$ ensures that a word representing an
involution of $S$ has trivial image in every other factor.

\begin{theorem}\label{thm:families}
Suppose that $S$ is a nonabelian finite simple group of Lie type
whose type, rank and field parameter $q$ are given. In odd
characteristic the types $B_r$ and $C_r$ need not be distinguished.
For $0<\delta<1$ the following tasks can be performed in quantum
polynomial time with error at most $\delta$ and dependence polynomial
in $\log(1/\delta)$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Unless $S={}^2F_4(q)$ with $q>2n+1$, find $t\in\gen{Y_S}$ such
that $\pi(t)$ has order two.
\item If $S={}^2F_4(q)$ with $q>2n+1$, construct a generating set for
a subgroup $D\le L$ satisfying
\[
 \pi(D)=1,\qquad \gen{D\cap R}^{L}=R .
\]
\end{enumerate}
\end{theorem}

In part~\textup{(i)}, the coset $tR$ is the involution required by
\cref{prop:bray}. The representative $t$ itself can have order
greater than two. In part~\textup{(ii)}, $D$ lies in $\ker\pi$, so
$[L:D]\ge [L:\ker\pi]=|S|$. We can therefore take $G_{i+1}=D$
directly. By the stopping test of \cref{sec:base}, any factor of
type \({}^2F_4\) selected for the recursion falls under part~\textup{(ii)}.
The two parts use different sampling distributions. To
find an involution we sample in $H$, whereas the direct construction
of $D$ uses elements of all of $L$.

\subsection{Involutions in the simple factor}

\begin{proof}[Proof of \cref{thm:families}\textup{(i)}]
We implement the black-box operations in $S$ on representatives
in $H$. For $x,y\in H$ we compare $\pi(x)$ and $\pi(y)$ by testing
$xy^{-1}\in R$. We compute factored orders in the section
$H/(H\cap R)$ as in \cref{sec:elementary}. Uniform sampling in $H$
induces uniform sampling in $S$, since every fiber has size
$|H\cap R|$. These procedures also apply to any subgroup of $S$
given by representatives of its generators. We retain the
straight-line programs for the sampled elements as in \cref{sec:model}.

Whenever $y\in H$ has $\ord(\pi(y))=2a$, the element $t=y^a$
satisfies $\pi(t)^2=1$ and $\pi(t)\ne1$. Thus it suffices to find
an element of even order in the section. We check any proposed
answer by testing $t^2\in R$ and $t\notin R$.

\paragraph{Random powers.}
Write $r$ for the absolute Lie rank and, for a classical group,
$d$ for the dimension of its natural module. The order formulas
\cite{Carter} give $r,\log q=O(n)$ and $d=O(n)$, since $|S|\le 2^n$.
Indeed, for the classical families the order of a Sylow subgroup
in the defining characteristic is at least $q^r$ and $d\le 2r+1$.
For the exceptional families the rank is bounded and the order is
at least $q$. We handle any exceptional parameters of bounded group
order by enumerating the elements of $S$. Starting from the identity,
multiply representatives by generators and their inverses, retaining
one representative of each new coset modulo $R$. This enumerates at
most $|S|$ cosets, irrespective of the size of $H\cap R$.

If $q$ is odd, fix any conjugacy class of involutions in $S$.
By Parker and Wilson \cite[Theorems~3 and~4]{PW}, the proportion
of elements having a power in this class is bounded below by an
absolute positive constant for exceptional groups and by $c/d^3$
for classical groups, for some absolute $c>0$. Every such element
has even order. The algorithm accepts any even order, so it need
not specify the class. For types $B_r$ and $C_r$ the common lower
bound $c/(2r+1)^3$ suffices.

If $q$ is even and $q\le 2n+1$, Liebeck and O'Brien
\cite[Theorem~3.8]{LOChar} give a lower bound of $1/(2rq)$ on the
proportion of elements having a power equal to a long root element.
This means a nonidentity element of the center of a long root
subgroup. Root subgroups in characteristic two are $2$-groups, so
the original element has even order. This argument includes the
Ree groups in the indicated range.

In both cases we have an inverse polynomial lower bound $\eta$ on
the probability of an even order. With $k$ independent trials the
probability of finding none is at most $(1-\eta)^k\le e^{-k\eta}$.
For even $q>2n+1$, the dependence on $q$ is a genuine obstacle
to random powering. By Guralnick and L{\"u}beck
\cite{GuralnickLubeck01}, in the form stated in
\cite[Theorem~3.2]{BS}, the proportion of even-order elements
is $O(1/q)$. Thus independent uniform sampling can require
exponentially many trials in $\log q$. Finding an involution in
characteristic two is the case $p=2$ of the problem of finding
an element of order $p$ in defining characteristic $p$ posed by
Babai and Beals \cite[Problem~10.1]{BB}. We use the additional
oracles specified below.

\paragraph{Classical groups in even characteristic.}
We use the isomorphism $\Omega_{2r+1}(q)\cong\mathrm{Sp}_{2r}(q)$
for type $B_r$. Dietrich, Leedham-Green and O'Brien
\cite[Definition~1.1 and Theorem~1.2]{DLO} give a Las Vegas algorithm
for constructing standard generators of a central quotient of the
classical group of given type, dimension and field parameter $q\ge4$.
Its output consists of straight-line programs in the input generators.

The algorithm requires element orders, powering, random elements
given by straight-line programs and constructive recognition of
central quotients of $\mathrm{SL}_2(q)$. The first three operations
are available by the preceding discussion and repeated squaring.
For the fourth, recall that in characteristic two the homomorphism
\[
 \mathrm{SL}_2(q)\longrightarrow\mathrm{PGL}_2(q)
\]
is an isomorphism. Its kernel is trivial because $c^2=1$ forces
$c=1$, and any invertible matrix can be scaled to determinant one
by taking the square root of the inverse determinant. Consequently
Kantor and Kassabov \cite[Theorem~1]{KK} supply the required
isomorphism with an explicit matrix group and algorithms for both
directions. If two field models occur, finding a root of the defining
polynomial of one in the other identifies them by \cref{sec:fields}.
The same recognition algorithm handles $\mathrm{SL}_2(q)$ itself
and $\Omega^-_4(q)\cong\mathrm{SL}_2(q^2)$ directly, by mapping
an upper unitriangular matrix with off-diagonal entry one into the
black-box group.

For the other classical groups it suffices to test the standard
generators. In the basis notation of \cite[Table~1]{DLLGO}, the
list for linear, unitary and symplectic groups includes the
permutation $(e_1,f_1)$. For the even-dimensional orthogonal groups
of either sign in dimension at least six it includes
$(e_1,e_2)(f_1,f_2)$. These matrices square to the identity and
are nonscalar, so each retains order two in the simple quotient.
Evaluating the returned programs on $Y_S$ gives representatives in
$H$ with the required images.

\paragraph{Exceptional groups in even characteristic.}
For the types $G_2,F_4,E_6,{}^2E_6,E_7,E_8$, apply Kantor and
Magaard \cite[Theorem~1.1(ii),(v),(vi) and Section~2.2]{KM}.
Each group on this list is simple of twisted rank greater than one
and belongs to a family covered by their theorem.
In this characteristic the algorithm requires no additional
recognition or discrete logarithm oracle. With probability greater
than $1/2$ it returns a list of size $O(\log q)$ containing a
generating set of root elements. At least one of these is nonidentity
and hence has order a positive power of two. Testing the orders of
the entire list suffices.

The theorem of Kantor and Magaard \cite[Theorem~1.1]{KM} excludes
triality groups in even characteristic. For \({}^2B_2(q)\) and
\({}^3D_4(q)\) we use \cref{thm:suzuki,thm:triality},
respectively. Both results apply to the section $H/(H\cap R)$ and
return a representative of an involution. This exhausts the families
in part~\textup{(i)}.

\paragraph{Running time and error.}
All the preceding costs are polynomial in the input length. When a
Las Vegas algorithm has expected running time at most $P$, stopping
it after $2P$ steps gives a correct output with probability at least
$1/2$ by Markov's inequality. We use independent runs and check every
candidate. In the random power cases use
$\lceil\eta^{-1}\ln(2/\delta)\rceil$ trials. For a procedure of success
probability at least $1/2$ use $\lceil\log(2/\delta)\rceil$ runs.
Thus with ideal sampling and exact auxiliary operations the failure
probability is at most $\delta/2$. We distribute the remaining
$\delta/2$ over all sampling errors and fallible auxiliary operations,
including the final checks, using the polynomial bounds on the
numbers of calls as in \cref{sec:model}.
\end{proof}

\subsection{Powering in the large Ree groups}\label{sec:ree}

Suppose now that $S={}^2F_4(q)$ with $q=2^{2a+1}>2n+1$. For a
uniform $x\in L$ compute
\begin{equation}\label{eq:ree-power}
 m=\ord(\pi(x)),\qquad z=x^m .
\end{equation}
The test in \eqref{eq:coordinate} allows us to compute $m$ even
when $x$ has nontrivial image in several factors. Write
\[
 L/R=S\times B,\qquad B=\prod_{k\ne j}T_{i,k}.
\]
If $xR=(s,b)$, then $zR=(1,b^m)$. Thus $z$ always belongs to
$\ker\pi$, but it may lie outside $R$. To apply \cref{lem:growth}
we must show that powering leaves enough variation in $z$ on an
elementary abelian quotient of $R$. The following property of the
action of $S$ will allow us to do this for every fixed $b\in B$.

\begin{lemma}\label{lem:ree-fixed}
Let $\ell$ be prime and let $V$ be a nonzero $\mathbb F_\ell S$-module
of dimension at most $n$. If $\ell\ne2$, the action of $S$ on $V$
is trivial. If $\ell=2$, then for every finite extension $E$ of
$\mathbb F_\ell$ and every nonzero $S$-invariant subspace $W$ of
$E\otimes_{\mathbb F_\ell}V$, each $s\in S$ fixes a nonzero vector
of $W$.
\end{lemma}

\begin{proof}
Suppose $\ell\ne2$ and the action is nontrivial. Since $S$ is simple,
the action is faithful. The derived subgroup of a Levi complement
in the short-root maximal parabolic subgroup of $S$ is isomorphic
to $\mathrm{SL}_2(q)$ \cite[Section~4, proof of Lemma~7(iii)]{Ree}.
Inside this copy consider the subgroups
\[
 U=\left\{\begin{pmatrix}1&u\\0&1\end{pmatrix}:u\in\mathbb F_q\right\},
 \qquad
 T=\left\{\operatorname{diag}(c,c^{-1}):c\in\mathbb F_q^\times\right\}.
\]
The elements of $U$ commute and their squares are the identity.
Since $\ell$ is odd, their actions are simultaneously diagonalizable.
Faithfulness implies that some nontrivial character $\chi$ of the
additive group of $\mathbb F_q$ occurs on a common eigenspace.
For $t=\operatorname{diag}(c,c^{-1})$, the map $x\mapsto txt^{-1}$
on $U$ sends the parameter $u$ to $c^2u$. If this fixes $\chi$, then
$\chi((c^2-1)u)=1$ for every $u$, which forces $c^2=1$ and hence
$c=1$. The group $T$ permutes the character spaces, so all $q-1$
characters in the orbit of $\chi$ occur. Their nonzero spaces form
a direct sum, contradicting $\dim V\le n<q-1$.

For $\ell=2$ we use the unisingularity of \({}^2F_4(q)\) in its
defining characteristic \cite{GT}, also stated in
\cite[Definition~2.2 and Theorem~2.4(f)]{BS}. This property means
that every element of $S$ fixes a nonzero vector on every nonzero
module in characteristic two. Apply it to $W$ viewed by restriction
of scalars as an $\mathbb F_2 S$-module.
\end{proof}

\begin{proof}[Proof of \cref{thm:families}\textup{(ii)}]
Starting with $D=1$, replace $D$ by $\gen{D,z}$ for independent
samples from \eqref{eq:ree-power}. Every such $D$ lies in $\ker\pi$.
Fix the preceding samples and suppose $\gen{D\cap R}^L<R$.
Choose $M$ as in \cref{lem:growth}. Then $V=R/M$ is a nonzero
elementary abelian $\ell$-group of dimension at most $n$, on which
conjugation induces an action of $S\times B$. Moreover,
\begin{equation}\label{eq:ree-intersection}
 (DM/M)\cap V=((D\cap R)M)/M=1 .
\end{equation}

\paragraph{Variation among the preimages of a fixed pair.}
For a fresh uniform $x\in L$ the coordinates $(s,b)$ of $xR$
are independent and uniform. Condition first on both coordinates.
The integer $m=\ord(s)$ is now fixed. If $x_0\in L$ is a preimage of
$(s,b)$ and $g=x_0M$, then $xM=vg$ for a uniform $v\in V$. Write
$V$ additively and let $A$ be the linear map $v\mapsto gvg^{-1}$.
We use the norm calculation for an abelian normal subgroup
as in Babai and Shalev \cite[Proposition~3.6]{BS}. Here $m$ is
the order of $s$ alone, so the commuting coordinate $b$ can
contribute to $g^m$. Moving the copies of $v$ to the left in
$(vg)^m$ gives
\begin{equation}\label{eq:ree-norm}
 zM=(vg)^m=(N_m(A)v)g^m,\qquad
 N_m(A)=I+A+\cdots+A^{m-1}.
\end{equation}
Indeed, the successive conjugates of $v$ contribute
$v,Av,\ldots,A^{m-1}v$ in $V$. By linearity, $zM$ is uniform on
$(\operatorname{im}N_m(A))g^m$. At most one element of this coset
can lie in $DM/M$, since the quotient of two such elements belongs
to the intersection in \eqref{eq:ree-intersection}. If $N_m(A)\ne0$,
the coset has at least $\ell$ elements and therefore
\[
 \Pr[z\notin DM\mid s,b]\ge 1-1/\ell\ge 1/2 .
\]

\paragraph{A lower bound for the probability of a nonzero map.}
Fix $b$ and choose an eigenvalue $\lambda$ of its action on $V$
over a finite splitting field $E$. Since the two direct factors
commute, the $\lambda$-eigenspace in $E\otimes_{\mathbb F_\ell}V$
is $S$-invariant. By \cref{lem:ree-fixed}, for every $s\in S$ there
is a nonzero vector in this eigenspace fixed by $s$. On this vector
$A$ acts by $\lambda$ and $N_m(A)$ acts by
\[
 1+\lambda+\cdots+\lambda^{m-1}
 =
 \begin{cases}
  m & \text{if }\lambda=1,\\[2pt]
  (\lambda^m-1)/(\lambda-1) & \text{if }\lambda\ne1 .
 \end{cases}
\]
If $\lambda=1$, put $p=\ell$. Otherwise choose a prime divisor $p$
of the multiplicative order of $\lambda$ in $E^\times$. In either
case $p\nmid m$ guarantees that the displayed scalar is nonzero.
The operator $N_m(A)$ is then nonzero over the original field as well.

The prime $p$ depends on $b$ and the module, and can be fixed before
drawing $s$. Thus the bound of Babai, P\'alfy and Saxl
\cite[Theorem~1.1(c)]{BPS} for exceptional simple groups yields
\[
 \Pr[N_m(A)\ne0\mid b]\ \ge\ \Pr[p\nmid\ord(s)\mid b]\ >\ 1/15 .
\]
Combining the two conditional estimates and averaging over $b$
gives $\Pr[z\notin DM]>1/30$ at every unfinished stage.

Apply \cref{lem:growth} with $\gamma=1/30$. After
$\lceil240(n+\ln(2/\delta))\rceil$ samples we have
$\gen{D\cap R}^L=R$ except with probability at most $\delta/2$
in the uniform model. The algorithm outputs the list of powers
in \eqref{eq:ree-power}. Neither $M$ nor any of the linear actions
used in the proof need be computed. Allocating the remaining
$\delta/2$ to sampling and order computations gives the asserted
error and running time.
\end{proof}

\subsection{Finite fields and group words in characteristic two}
\label{sec:fields}

We describe the field operations shared by the two remaining
constructions.

\paragraph{Field operations.}
For $q=2^d$ let $\mathbb F_q$ be the field of order $q$ and
$\mathbb F_q^\times$ its multiplicative group. The Frobenius map
$x\mapsto x^2$ is an automorphism and $\sqrt{x}=x^{2^{d-1}}$.
We distinguish the matrix trace $\operatorname{tr}$ from the
absolute field trace
\[
 \tau:\mathbb F_q\longrightarrow\mathbb F_2,\qquad
 \tau(x)=\sum_{j=0}^{d-1}x^{2^j}.
\]
This binary linear map satisfies $\tau(x^2)=\tau(x)$ and is nonzero
since the defining polynomial has degree less than $q$.
Thus $(x,y)\mapsto\tau(xy)$ is a nondegenerate pairing. The image
of $x\mapsto x^2+x$ is $\ker\tau$, since the kernel of this map has
size two and its image has trace zero. The same proof applies to
$x\mapsto x^{2^a}+x$ whenever $\gcd(a,d)=1$, since the fixed field
of this Frobenius power is then $\mathbb F_2$.

We may construct an explicit field by sampling monic binary
polynomials of degree $d$ and testing irreducibility. The fraction
of irreducibles is $\Omega(1/d)$, by counting the elements of
$\mathbb F_{2^d}$ outside its proper subfields and grouping them
into Frobenius orbits. Rabin's irreducibility test \cite{Rabin80}
uses $Z^{2^d}=Z$ modulo the polynomial
and coprimality with $Z^{2^{d/p}}-Z$ for each prime $p\mid d$.
Indeed, the first test says that the polynomial is square-free
and all irreducible factor degrees divide $d$. Every proper divisor
of $d$ divides $d/p$ for some prime $p\mid d$, so the remaining
tests exclude precisely the smaller degrees. All powers are computed
by repeated squaring. To list the roots in
$\mathbb F_q$ of a nonzero polynomial $f$, first compute
$\gcd(f,Z^q-Z)$. Following Berlekamp's trace method
\cite{Berlekamp70}, we split this product of distinct linear factors
by taking gcds with the trace polynomials $\tau(bZ)$ for $b$
in a binary basis of $\mathbb F_q$. For distinct roots $u,v$, nondegeneracy gives some basis element
$b$ with $\tau(b(u-v))=1$. Exactly one of $u,v$ is then a root of
$\tau(bZ)$, so these gcds split the product into linear factors. Reducing the successive squares modulo the
current polynomial keeps the cost polynomial in $d$ and $\deg f$.
We use an oracle for discrete logarithms in the explicit cyclic group
$\mathbb F_q^\times$. Shor's algorithm \cite{Shor} implements this
oracle in quantum polynomial time. When the proof depends on
an unknown identification of a matrix field with our explicit field,
we fix any one such identification. We only require a list containing
the parameter in this identification.

An element of a cyclic group of order $m$ is \emph{primitive} if it
generates the group. With $\varphi$ denoting Euler's totient function,
the probability that a uniform element is primitive satisfies
\[
 \frac{\varphi(m)}m
 =\prod_{j=1}^b(1-1/p_j)\ \ge\ \frac{1}{b+1}
 \ \ge\ \frac{1}{1+\log m},
\]
where $p_1<\cdots<p_b$ are the distinct prime divisors of $m$.
Indeed $p_j\ge j+1$ and $2^b\le m$.

\paragraph{Square roots and hidden matrix models.}
For an element $M$ of odd order $m$ the notation
$\sqrt M=M^{(m+1)/2}$ means its unique square root in $\gen{M}$.
For even order $m$, the middle power $M^{m/2}$ is an involution.
These operations use only element orders and powering in the relevant
section. In the matrix calculations, $A^*$ denotes the adjoint
with respect to the specified nondegenerate bilinear form, so
$A^*=A^{-1}$ for an isometry. The polar form of a quadratic form
$Q$ is $(v,w)\mapsto Q(v+w)-Q(v)-Q(w)$.

In both \cref{sec:suz,triality:main} we consider products $M=XY$ of
a torus element and a conjugate and analyze the word $(\sqrt M)^{-1}X$.
Kantor and Kassabov \cite[Proposition~4 and Section~3]{KK} use
this word in $\mathrm{PGL}_2(q)$. Here we use its order to obtain
information about an unknown torus parameter.
We fix a single identification with the standard matrix group for
each analysis. The matrices are unknown to the algorithm. Its data
are powers, products and element orders in the black-box group, and
field elements in the explicit model used to list candidates.
Every proposed involution is checked by a group operation and an
equality test in the section.

\section{Finding the first involution in a Suzuki group}\label{sec:suz}

\begin{theorem}\label{thm:suzuki}
Let $S\cong\operatorname{Sz}(q)$, where $q=2^{2m+1}$ is known and $m\ge 1$.
Given black-box generators of $S$ and oracles for element orders in
$S$, integer factorization and discrete logarithms in $\mathbb F_q^\times$,
a randomized polynomial-time algorithm finds an involution in $S$ with
bounded error. In particular, with sampling and factored element orders
available in $S$, the problem is solvable in quantum polynomial time.
If $S$ is given as a section, the output is a preimage of an
involution of $S$.
\end{theorem}

Bray and B{\"a}{\"a}rnhielm \cite[Algorithm~1 and Theorem~6]{BBsz}
use the natural matrix representation to recognize Suzuki groups.
Their subsequent black-box recognition algorithm
\cite[Theorem~1.1 and Section~5]{BrayBaarnhielm26} starts with a
search for an element of order four and has a running-time bound
that includes a factor of $q$. For the recursion it suffices to find
one involution. Under the oracle assumptions of \cref{thm:suzuki},
our running time depends polynomially on $\log q$.

In the setting of \cref{thm:families}, uniform sampling and group
operations in $S$ are implemented on representatives in $\gen{Y_S}$.
In the black-box model alone we use the nearly uniform sampler of
\cref{sec:model}. The algorithm seeks a nonidentity element of matrix trace zero in the
natural four-dimensional representation. We use this representation
only in the proof. In particular, even the trace of a given element is
unknown to the algorithm. We first show how an order test provides a
single bit of information about the trace. Applied to suitable words
in a fixed torus element and a random conjugate, this test gives a
family of affine linear equations over $\mathbb F_2$. We use their row
space to list the possible traces of a torus element. Three such lists
then suffice to recover, among polynomially many candidates, a quadratic
polynomial whose roots describe the desired powers of the torus element.

Throughout this section, put $d=2m+1$, $\theta=2^{m+1}$ and $r=\theta+1$.
For nonzero field elements we reduce exponents modulo $q-1$. In particular,
\[
 \theta^2\equiv 2,\qquad
 r(\theta-1)\equiv1,\qquad r\theta\equiv\theta+2\pmod{q-1}.
\]
Thus raising to $r$ permutes $\mathbb F_q$, and raising to $\theta/2$
inverts the Frobenius power $u\mapsto u^\theta$. We use $\tau$ for
the absolute field trace and $\operatorname{tr}$ for the matrix trace
as in \cref{sec:fields}.

\subsection{The split torus and an order test}

Fix an identification of $S$ with the standard matrix group over
$\mathbb F_q$ for the analysis. Denote the antidiagonal permutation
matrix by $J_0$ and put
\[
 T(z)=\operatorname{diag}(z^r,z,z^{-1},z^{-r}),\qquad
 U(a,b)=\begin{pmatrix}
 1&0&0&0\\
 a&1&0&0\\
 a^r+b&a^\theta&1&0\\
 a^{\theta+2}+ab+b^\theta&b&a&1
 \end{pmatrix}.
\]
We recall the standard description of the Suzuki group
\cite{Suz,BBsz}. The matrices $U(a,b)$ form a Sylow $2$-subgroup $V$,
the matrices $T(z)$ for $z\ne0$ form a cyclic group $T$, and
$S=\gen{V,T,J_0}$ preserves the alternating form with matrix $J_0$.
In the doubly transitive action on $q^2+1$ points, $VT$ is a point
stabilizer, $V$ acts regularly on the remaining points and $T$ is the
pointwise stabilizer of a pair. In particular,
\[
 |S|=q^2(q^2+1)(q-1).
\]
Let $\infty$ be the point fixed by $VT$. The element $J_0$ exchanges
$\infty$ with the other point fixed by $T$. Since $V$ acts regularly
away from $\infty$, for each $g\notin VT$ there is exactly one $v\in V$
such that $g\infty=vJ_0\infty$. Hence $g\in vJ_0VT$. As $V\cap T=1$,
this gives a unique expression
\[
  g=U(a,b)J_0 U(c,e)T(z).
\]
We call $S\setminus VT$ the \emph{big cell}. A uniform element belongs
to it with probability $q^2/(q^2+1)$. Conditional on this event, the
parameters $a,b,c,e\in\mathbb F_q$ and $z\in\mathbb F_q^\times$ are
independently uniform.

Call a nonidentity element \emph{split} if it is conjugate to an element
of $T$. Every nonidentity element of $T$ fixes exactly two points.
Identify the points other than $\infty$ with $V$ using the regular
action and the second fixed point as origin. Then
$T(z)U(a,b)T(z)^{-1}=U(z^{-\theta}a,z^{-\theta-2}b)$, and both
scalars differ from $1$ when $z\ne 1$ since both $\theta$ and
$\theta+2\equiv\theta r$ are coprime to $q-1$.

Conversely, suppose $1\ne h\in S$ has order dividing $q-1$. Take a
power of $h$ of prime order $p$. Its orbits have length $1$ or $p$,
and $q^2+1\equiv 2\pmod p$ with $p$ odd. It therefore fixes at least
two points, so it lies in a conjugate of $T$ and fixes exactly those
two points. The element $h$ permutes these points and, having odd
order, fixes them individually. This proves that $h$ is split.
The fixed pair determines the conjugate of $T$ uniquely. Its setwise
stabilizer is conjugate to $T\rtimes\gen{J_0}$, in which $J_0$ acts by
inversion. A centralizing element preserves the pair and cannot
interchange the points, since $h\ne h^{-1}$. We conclude that
$|C_S(h)|=q-1$.

\begin{lemma}\label{lem:sz-order}
For $H\in S$ with $c=\operatorname{tr}H$, we have $c=0$ if and only if
$H^4=1$. If $c\ne0$, then $H$ has odd order, and
\[
 \ord(H)\mid q-1
 \quad\Longleftrightarrow\quad
 \tau(c^{\theta-2})=\tau(c^{2-2\theta})=0 .
\]
\end{lemma}
\begin{proof}
We first verify that the characteristic polynomial of $H$ is
\[
 Z^4+cZ^3+c^\theta Z^2+cZ+1.
\]
Preservation of $J_0$ gives $\det H=1$ and
$H^{-1}=J_0H^\top J_0$, so the polynomial is reciprocal.
Its middle coefficient is the trace on the exterior square.
Writing $e_{ij}=e_i\wedge e_j$ for the standard basis vectors there,
contraction by the alternating form sends $e_{14},e_{23}$ to $1$ and
the other four vectors to $0$. Its kernel contains the fixed line
spanned by $e_{14}+e_{23}$, which represents the inverse form.
The quotient of the kernel by this line has ordered basis given by the
images of $e_{12},e_{13},e_{24},e_{34}$.

In this basis each generator acts by its entrywise $\theta$-th power.
For $J_0$ the action reverses the basis, and for $T(z)$ the diagonal
exponents are $\theta+2,\theta,-\theta,-(\theta+2)$. For $U(a,b)$ put
$\rho(a,b)=a^{\theta+2}+ab+b^\theta$. Taking the minors indexed by
the four basis pairs gives the matrix
\[
 \begin{pmatrix}
  1&0&0&0\\
  a^\theta&1&0&0\\
  ab+\rho(a,b)&a^2&1&0\\
  (a^r+b)b+a^\theta\rho(a,b)&b^\theta&a^\theta&1
 \end{pmatrix}.
\]
The last two entries of the first column are $(a^r+b)^\theta$ and
$\rho(a,b)^\theta$, respectively. This verifies the assertion on
generators and hence on $H$. The two remaining one-dimensional factors
are trivial and contribute $1+1=0$ to the trace. The middle coefficient
is therefore $c^\theta$.

When $c=0$ the polynomial is $(Z+1)^4=Z^4+1$, so $H^4=1$ by
Cayley--Hamilton. Conversely $H^4=1$ forces every eigenvalue to be $1$.
For $c\ne0$, division by $Z^2$ and the substitution $L=Z+Z^{-1}$ give
\[
 L^2+cL+c^\theta=0.
\]
The two roots are distinct and nonzero. For each of them the equation
$Z^2+LZ+1=0$ has two distinct roots. Thus $H$ is diagonalizable over
a finite extension of $\mathbb F_q$ and has odd order. Dividing the
equation for $L$ by $c^2$ shows that its roots belong to $\mathbb F_q$
precisely when $\tau(c^{\theta-2})=0$, by \cref{sec:fields}. In that
case all eigenvalues lie in $\mathbb F_{q^2}$, so $\ord(H)$ divides
$\gcd(q^2-1,|S|)=q-1$. Conversely, if $\ord(H)$ divides $q-1$, all
eigenvalues lie in $\mathbb F_q$, as do the corresponding values of
$L$. Finally $\tau$ is invariant under the $\theta$-th power and
$\theta(\theta-2)\equiv 2-2\theta\pmod{q-1}$.
\end{proof}

\subsection{Linear measurements from group words}

Fix a split element $h$ and choose the basis in the analysis so that
$h=T(z_0)$. For an index $i$ with $h^i\ne1$ put
\[
 x=z_0^i,\qquad y=x^r+x^{-r},\qquad z=x+x^{-1},\qquad
 s=y+z,\qquad f_i=z/s .
\]
Here $s=\operatorname{tr}(h^i)\ne0$ by \cref{lem:sz-order}. The two
reciprocal pairs of eigenvalues give the roots $y,z$ of
$L^2+sL+s^\theta=0$, whence $yz=s^\theta$. We will measure the
unknown quantities $f_i$ for several indices using the same element
$g\in S$, which we call a \emph{probe}. For each index compute
\[
 X=h^i,\qquad Y=gXg^{-1},\qquad M_i=XY.
\]
If $M_i^4=1$, set $\beta_g(i)=0$. Otherwise $M_i$ has odd order
by \cref{lem:sz-order}, so we can compute $K_i=(\sqrt{M_i})^{-1}X$ by
powering. In this case set $\beta_g(i)=1$ precisely when $K_i$ has odd
order not dividing $q-1$, and $\beta_g(i)=0$ otherwise.
All these tests take place in $S$. In the search for an involution
one may stop at any element of even order and take its middle power.
We analyze the full sequence of bits without conditioning on the
absence of such an early success.

\begin{lemma}\label{lem:sz-measure}
In the chosen basis put
\begin{align*}
 A&=g_{11}g_{44}, & B&=g_{22}g_{33}, &
 W&=g_{12}g_{43}+g_{21}g_{34},\\
 E&=A+B+W, & C&=\begin{cases} W^{2-2\theta}&W\ne0,\\0&W=0,\end{cases}
 & D_g&=\sqrt{CE}+CW.
\end{align*}
For $P_g(F)=C(A+WF+EF^2)$ we have
\begin{equation}\label{eq:sz-bit}
 \beta_g(i)=\tau(P_g(f_i))=\tau(CA)+\tau(D_g f_i).
\end{equation}
Moreover, $\operatorname{tr}(M_i)=s^2(A+Wf_i+Ef_i^2)$, and whenever
$W\operatorname{tr}(M_i)\ne0$,
\begin{equation}\label{eq:sz-value}
 P_g(f_i)=(\operatorname{tr} K_i)^{2-2\theta}.
\end{equation}
\end{lemma}
\begin{proof}
Write $M=M_i$, $t=\operatorname{tr}M$ and
$w=\operatorname{tr}(X^2Y+XY^2)$. If $\xi_j$ are the diagonal
entries of $X$, then $g^{-1}=J_0g^\top J_0$ gives
\[
 \operatorname{tr}(X^aY^b)=
 \sum_{j,k}\xi_j^a\xi_k^b g_{jk}g_{5-j,5-k}.
\]
Put $p_{jk}=g_{jk}g_{5-j,5-k}$. Then $p_{jk}=p_{5-j,5-k}$.
The diagonal entries of $gg^{-1}$ and $g^{-1}g$ give row and column
sums equal to $1$. Adding the first row sum and first column sum
cancels the terms $p_{11}$ and $p_{14}=p_{41}$, so
$p_{13}+p_{31}=p_{12}+p_{21}=W$. For $t$, terms with both indices
in the same reciprocal pair contribute $Ay^2+Bz^2$ and the cross
terms contribute $Wyz$. For $w$, the terms in the same pair cancel,
and the cross terms give $W(y^2z+yz^2)$. Hence
\[
 t=Ay^2+Bz^2+Wyz,\qquad w=Wyz(y+z)=Ws^r .
\]
Dividing the first expression by $s^2$ proves the formula for $t$.

Suppose $t\ne0$ and let $U=\sqrt M$, $a=\operatorname{tr}U=\sqrt t$.
The characteristic polynomial of $U$ implies that $P=U+U^{-1}$
satisfies $P^2+aP+a^\theta I=0$. Since $M^{-1}+I=U^{-1}P$ and
$P(P+aI)=a^\theta I$, we have
$M+M^{-1}+(t+a^\theta)I=P^2+(a^2+a^\theta)I=a(P+aI)$.
Multiplying these identities gives
\[
 U^{-1}=a^{-r}(M^{-1}+I)\big(M+M^{-1}+(t+a^\theta)I\big).
\]
After multiplication by $X$ and taking the trace, the terms with $X$
and $M^{-1}X=Y^{-1}$ cancel. The remaining two traces are those of
$X^2Y$ and $XY^2$, since $M^{-2}X=(YXY)^{-1}$ and trace is invariant
under inversion in $S$. Consequently $\operatorname{tr}K_i=w/a^r$.
If $W\ne0$, raising to $2-2\theta$ gives $Ct/s^2$ because
$r(2-2\theta)\equiv-2\pmod{q-1}$. This proves \eqref{eq:sz-value}.

When $t=0$, both the bit and $P_g(f_i)$ vanish. When $t\ne0$ but $W=0$,
the trace of $K_i$ is zero and again the bit vanishes.
In the remaining case $K_i$ has nonzero trace and therefore odd order.
By \cref{lem:sz-order}, the bit equals the field trace of the right-hand
side of \eqref{eq:sz-value}. In all cases this gives $\tau(P_g(f_i))$.
Expanding the polynomial and using
$\tau(CE f_i^2)=\tau(\sqrt{CE} f_i)$ proves \eqref{eq:sz-bit}.
\end{proof}

\subsection{The distribution of the linear forms}

The algorithm knows the row $(\beta_g(i))_i$ but neither the constant
term $\tau(CA)$ nor the linear functional $f\mapsto\tau(D_g f)$ in
\eqref{eq:sz-bit}. After adjoining the all-ones row we may ignore the
constant terms when analyzing the row space. It therefore suffices to
show that the $D_g$ of independent probes span $\mathbb F_q$ over
$\mathbb F_2$ with high probability. The following counting lemma
will serve both for this purpose and for choosing interpolation points.

\begin{lemma}\label{lem:sz-quadric}
For $b_0\in\mathbb F_q^\times$, each level of
$Q(u)=\tau(b_0u^r)$ occupies at least one quarter of every affine
hyperplane of $\mathbb F_q$ over $\mathbb F_2$.
\end{lemma}
\begin{proof}
The function $Q$ is balanced since $u\mapsto u^r$ is bijective.
Its binary degree is at most two because $u^r=u^\theta u$.
It is not affine, since its polar form is
\[
 Q(u+v)+Q(u)+Q(v)
 =\tau\big((b_0v^\theta+(b_0v)^{\theta/2})u\big).
\]
The coefficient is nonzero for some $v$, as the two powers are distinct
and less than $q$, and the trace pairing is nondegenerate. If $Q$ were
constant on a hyperplane, balance would make it the opposite constant
on the complementary hyperplane, hence affine. Thus each level indicator
restricts to a nonzero polynomial of degree at most two in binary
coordinates on the hyperplane. Choose a monomial of highest degree in
the multilinear expression for the indicator. For any assignment to the
other variables the coefficient of this monomial remains one, since
no strictly larger monomial contains it. The resulting function of at
most two bits is therefore one on at least one quarter of its inputs.
Averaging over the assignments proves the claim.
\end{proof}

\begin{lemma}\label{lem:sz-span}
For independent uniform $g\in S$, a sample of
$O(d+\log(1/\delta))$ coefficients $D_g$ spans $\mathbb F_q$ over
$\mathbb F_2$ with probability at least $1-\delta$ for all sufficiently
large $q$. Also $\Pr[W=0]=O(q^{-1})$.
\end{lemma}
\begin{proof}
We first express $W$ and $E$ in coordinates on the big cell.
Right multiplication by $T(z)$ scales each pair of opposite columns
by reciprocal scalars, leaving $A,B,W$ unchanged. Thus we may work
with $g=U(a,b)J_0U(c,e)$. Write $\rho(a,b)=a^{\theta+2}+ab+b^\theta$ as above. Direct multiplication
gives
\begin{align*}
 g_{11}&=\rho(c,e), & g_{44}&=\rho(a,b),\\
 g_{22}&=c^\theta+ae, & g_{33}&=a^\theta+c(a^r+b),\\
 g_{12}&=e, & g_{43}&=b+c\rho(a,b),\\
 g_{21}&=c^r+e+a\rho(c,e), & g_{34}&=a^r+b .
\end{align*}
Condition on $a,c\ne0$ and put
\[
 u=ac,\qquad \ell=1+b/a^r,\qquad k=e/c^r,\qquad p=\ell+k.
\]
Condition further on $p\ne0$. All exclusions so far have total
probability $O(1/q)$. For fixed $a,c$, the pair $(\ell,k)$ was uniform
before the last conditioning. The change of variables
$(\ell,k)=(p h_0,p(1+h_0))$ is bijective when $p\ne0$. Thus $u$,
$v=u^r p$ are independently uniform in $\mathbb F_q^\times$, and
$h_0$ is independently uniform in $\mathbb F_q$.
Substituting in the entry products gives
\begin{align*}
 A&=u^{\theta+2}(1+\ell+\ell^\theta)(1+k+k^\theta),\\
 B&=u^\theta+v+u^{\theta+2}\ell k,\\
 W&=v(1+u)+u^{\theta+2}(k\ell^\theta+\ell k^\theta)
   =v(1+u)+(v/u)^r(h_0+h_0^\theta),\\
 E&=u^\theta+u^{\theta+2}\big((1+\ell)(1+k)\big)^\theta .
\end{align*}
Here $k\ell^\theta+\ell k^\theta=p^r(h_0+h_0^\theta)$ and
$u^{\theta+2}p^r=(v/u)^r$. The formula for $E$ follows by summing
$A,B,W$ in characteristic two.

The map $h_0\mapsto h_0+h_0^\theta$ has kernel $\mathbb F_2$
since $\gcd(m+1,d)=1$, and its image is the trace-zero hyperplane.
Hence for fixed $u,v$ the exceptional values $W=0$ and $W=v^\theta$
have combined probability at most $4/q$.

Fix $v,W$ outside these exceptions and set $j=W/v$. The admissible
$u\ne0$ are uniform subject to
\begin{equation}\label{eq:sz-condition}
 \tau\big((v^{-\theta}(j+1)+v^{-1})u^r\big)=0.
\end{equation}
Indeed, solving the expression for $W$ gives
\[
  H:=h_0+h_0^\theta=v^{-\theta}u^r(j+1+u).
\]
There are exactly two choices for $h_0$ when the right-hand side has
trace zero, and none otherwise. This trace condition is
\eqref{eq:sz-condition} since $r+1\equiv r\theta$ implies
$\tau(v^{-\theta}u^{r+1})=\tau(v^{-1}u^r)$.

Next observe that $\ell k=p^2(h_0+h_0^2)=p^2(H+H^\theta)$. Substituting
$p=v/u^r$ and the expression for $H$ gives
\[
 u^r p^2H=v^{2-\theta}(j+1+u),\qquad
 u^r p^2H^\theta=u(j^\theta+1+u^\theta).
\]
These identities eliminate $h_0$ from the expression for $E$. Since
$C=W^{2-2\theta}$, we obtain
\begin{align*}
 E^{\theta/2}
 &=u+u^r\big(1+p+p^2(H+H^\theta)\big)\\
 &=v+v^{2-\theta}(j+1+u)+uj^\theta,\\
 D_g^\theta&=W^{\theta-2}E^{\theta/2}+W^{3\theta-4}.
\end{align*}
In particular $D_g^\theta$ is affine in $u$ with nonzero slope, since
$v^{2-\theta}+j^\theta=0$ would imply $W=v^\theta$.

For any nonzero binary linear functional $L$, the condition $L(D_g)=1$
therefore specifies an affine hyperplane in $u$, since the inverse of
the $\theta$-th power is binary linear. By \cref{lem:sz-quadric}, at
least $q/8-1$ nonzero points on it satisfy \eqref{eq:sz-condition}.
When the coefficient of $u^r$ vanishes every point is admissible.
In either case the conditional probability of $L(D_g)=1$ is at least
$(q/8-1)/(q-1)$. The excluded events have total probability $O(1/q)$,
so there is an absolute $\epsilon>0$ such that
$\Pr[L(D_g)=1]\ge\epsilon$ for every $L\ne0$ and all sufficiently
large $q$. A proper span is annihilated by a nonzero functional.
For $k$ independent probes its probability is therefore at most
$(2^d-1)(1-\epsilon)^k$, proving the lemma.
\end{proof}

\subsection{Listing the hidden torus parameter}

\begin{lemma}\label{lem:sz-list}
For a split $h=T(z_0)$ in an unknown basis, one can compute a list of
field elements containing $z_0$ with probability at least $1-\delta$.
The list size and running time are polynomial in $d$ and
$\log(1/\delta)$, counting each group operation, sample and order query
as one step. The same holds for a list containing $\operatorname{tr}h$.
\end{lemma}
\begin{proof}
Put $N=10(d+1)^2$. Since $\ord(h)=\ord(z_0)$, if $\ord(h)\le N$
we need only list the roots in $\mathbb F_q$ of $Z^{\ord(h)}-1$.
Otherwise all powers $h^i$ with $1\le i\le N$ are nonidentity.
Form a binary matrix with these column indices, one row
$(\beta_g(i))_i$ for each of the independent probes of
\cref{lem:sz-span}, and an additional all-ones row. Its rank is at
most $d+1$ by \eqref{eq:sz-bit}. On the spanning event of
\cref{lem:sz-span} the row space contains $(\tau(D f_i))_i$ for
every $D\in\mathbb F_q$, since the all-ones row removes the constant
term from any measurement.

Let $\alpha_1,\ldots,\alpha_d$ be a binary basis of $\mathbb F_q$
and $\alpha_1^\vee,\ldots,\alpha_d^\vee$ its dual under the trace
pairing. The identity
\[
 f_i=\sum_{j=1}^d \alpha_j\tau(\alpha_j^\vee f_i)
\]
shows that the row space after extension of scalars to $\mathbb F_q$
contains the vector with entries $\omega_i=1+f_i$. We will exploit
this inclusion without computing the coordinates of the vector.

Set $\lambda=z_0^\theta$ and $b_i=(1+\lambda^i)^{-1}$. For
$u=\lambda^i$ we have $x^2=u^\theta$ and $x^r=xu$ in the notation
for $h^i$. Hence $xu\,y=1+u^{\theta+2}$ and
$xu\,(y+z)=(1+u)(1+u^r)$. Since $\omega_i=y/(y+z)$ we get
\[
 \omega_i=\frac{1+u^{\theta+2}}{(1+u)(1+u^r)}
     =(1+b_i+b_i^\theta)^{\theta-1}.
\]
For the second equality, write
$1+b_i+b_i^\theta=(1+u^r)/((1+u)(1+u^\theta))$ and divide its
$\theta$-th power by itself. None of these denominators vanish since
$u\ne1$ and powering to $r$ permutes the field.
Thus $\omega_i^r=1+b_i+b_i^\theta$. Adding this equality to its
$\theta$-th power and using $r\theta\equiv\theta+2\pmod{q-1}$ gives
\begin{equation}\label{eq:sz-rational}
 \omega_i^{\theta+1}+\omega_i^{\theta+2}=b_i+b_i^2
   =\frac{\lambda^i}{1+\lambda^{2i}} .
\end{equation}

Take a binary row basis of the measured matrix and form a new matrix
whose rows are the coordinatewise products of all pairs of basis rows,
including squares. Each Frobenius power of $(\omega_i)_i$ belongs to
the original extended span, since Frobenius acts only on the scalar
coefficients of a binary basis. By bilinearity the coordinatewise
product of $(\omega_i^\theta)_i$ and $(\omega_i+\omega_i^2)_i$ belongs
to the extended row space of the new matrix. This product is exactly
the vector on the right of \eqref{eq:sz-rational}.

The new matrix has at most $(d+1)^2<N$ rows, so we can compute a
nonzero binary vector $(c_i)_i$ in its right kernel. Its inner product
with every vector of the extended row space vanishes. Clearing
denominators in $\sum_i c_i\lambda^i/(1+\lambda^{2i})=0$ shows that
\[
 F(Z)=\sum_{i=1}^N c_i Z^i
       \prod_{\substack{1\le j\le N\\j\ne i}}(1+Z^{2j})
\]
vanishes at $\lambda$. No denominator vanishes there because
$\ord(h)>N$. Moreover, $F$ is nonzero since its lowest power is $Z^i$
for the smallest $i$ with $c_i=1$. The degree is $O(N^2)$.
List the nonzero roots of $F$ in $\mathbb F_q$ and raise each to
$2^m=\theta/2$ to obtain candidates for $z_0$. For each candidate $z'$ the
corresponding trace is $(z')^r+z'+(z')^{-1}+(z')^{-r}$.
The root procedure of \cref{sec:fields} takes polynomial time in $d$
and the degree, here $O(d^4)$. Allocate failure probability $\delta/2$
to failure of the spanning event and $\delta/2$ to the elementary routines.
For bounded $q$ we may simply list every nonzero field element and
its corresponding trace.
\end{proof}

\subsection{Finding a zero by interpolation}

\begin{proof}[Proof of \cref{thm:suzuki}]
We now use the lists to recover a root of $P_g$ for a random probe
$g$. We first choose $h$ so that the multiplicity of each value of
$f_i$ is known.

\paragraph{Choosing a split element.}
There are $|S|/(2(q-1))$ conjugates of $T$, one for each unordered
pair of points. Each contains $\varphi(q-1)$ elements of order $q-1$,
and no such element is counted twice. Thus a uniform sample has order
$q-1$ with probability
\[
  \frac{\varphi(q-1)}{2(q-1)}\ge\frac{1}{2(1+\log(q-1))}
\]
by \cref{sec:fields}. Testing $O(d\log(1/\delta))$ independent samples
therefore finds such an element $h$ with probability at least $1-\delta$
for $0<\delta\le 1/2$. Fix the basis in which $h=T(z_0)$. Both $z_0$
and $\lambda=z_0^\theta$ are primitive. As $i$
ranges from $1$ to $q-2$, $b_i$ ranges over
$\mathbb F_q\setminus\{0,1\}$. The map $b\mapsto b+b^\theta$ has kernel
$\{0,1\}$ and image $\ker\tau$. Since
$\omega_i^r=1+b_i+b_i^\theta$, $\tau(1)=1$ and powering to $r$ is
bijective, the values $\omega_i$ cover
\begin{equation}\label{eq:sz-nodes}
 \{\omega\in\mathbb F_q:\tau(\omega^r)=1\}\setminus\{1\}
\end{equation}
exactly twice.

\paragraph{Existence of a useful probe.}
Call $g$ \emph{useful} if $AW\ne0$ and $M_i=h^i g h^i g^{-1}$
has even order for at least one $1\le i\le q-2$. We show that a
uniform probe is useful with probability bounded below by an absolute
positive constant for sufficiently large $q$. The proof counts the
successful indices for a fixed probe. The algorithm will never need
to enumerate these indices or to recognize a useful probe.

Fix $i$ and conjugate $M_i$ by an independent uniform $a\in S$.
The conjugated product is $L^{-1}L'$ with
\[
 L=ah^{-i}a^{-1},\qquad L'=(ag)h^i(ag)^{-1}.
\]
The elements $a$ and $ag$ are independently uniform in $S$, and
$J_0$ inverts $h^i$. Hence $L,L'$ are independent uniform conjugates
of $h^i$. For a Sylow $2$-subgroup $V'$ let $p_D$ be the probability
that $L$ belongs to the left coset $D$ of $V'$. By Cauchy--Schwarz,
\[
 \Pr[L^{-1}L'\in V']=\Pr[LV'=L'V']=\sum_D p_D^2\ge [S:V']^{-1}.
\]
Each conjugate of $V$ fixes one point and acts regularly on the other
points. It is the unique Sylow $2$-subgroup of its point stabilizer
since $V$ is normal in $VT$. Thus there are $q^2+1$ such subgroups
and their nonidentity parts are pairwise disjoint. The conjugacy
class has size $|S|/(q-1)$ by the centralizer calculation above.
Subtracting $\Pr[L=L']=(q-1)/|S|$ for each subgroup gives
\[
 \Pr[\ord(M_i)\text{ is even}]
 \ \ge\ (q^2+1)\left(\frac{q^2}{|S|}-\frac{q-1}{|S|}\right)
 =\frac{1}{q-1}-\frac{1}{q^2}.
\]
Let $Z_g$ count the indices $i$ for which $M_i$ has even order.
Summing the lower bound over $q-2$ indices gives
$\mathbb E[Z_g]\ge 1-O(1/q)$ without any assumption of independence
between indices.

The event $A=0$ has probability $O(q^{-2})$. Indeed, on the big cell
the two corner entries, up to nonzero diagonal factors, have the form
$a^{\theta+2}+ab+b^\theta$ for the two parameter pairs.
If $a\ne0$, division by $a^{\theta+2}$ gives $1+y+y^\theta$ for
$y=b/a^r$, which has trace one. Hence a corner entry vanishes only for
the zero pair. Including the complement of the big cell, we obtain
$\Pr[A=0]\le 2/q^2+1/(q^2+1)$. Since $Z_g\le q-2$, this event contributes
at most $O(1/q)$ to the expectation.

For $A\ne0$ the polynomial $A+WF+EF^2$ is nonzero and has at most two
roots. An element of even order has trace zero by \cref{lem:sz-order},
so each successful index gives a root $f_i$ by \cref{lem:sz-measure}.
Each such value occurs twice by \eqref{eq:sz-nodes}. Hence $Z_g\le4$
whenever $A\ne0$, and so
\[
 4\Pr[A\ne0,\ Z_g>0]\ \ge\ \mathbb E[Z_g]-(q-2)\Pr[A=0]
 \ \ge\ 1-O(1/q).
\]
Excluding $W=0$ costs only $O(1/q)$ by \cref{lem:sz-span}.

\paragraph{Obtaining three values.}
Fix a useful probe. The condition $\beta_g(i)=0$ is an affine
linear equation in $\omega_i=1+f_i$ by \eqref{eq:sz-bit}. It has a solution
at every successful index, so its solution set is either the whole
field or an affine hyperplane. By \cref{lem:sz-quadric} it contains at
least $q/8-1$ elements of \eqref{eq:sz-nodes}. There are at most four
indices with $\operatorname{tr}M_i=0$. For every other index
the identity $\operatorname{tr}K_i=Ws^r/(\sqrt{t})^r$ in the proof
of \cref{lem:sz-measure}, with $t=\operatorname{tr}M_i$, implies that
$K_i$ has nonzero trace as well. Thus a zero bit at any of them gives a split $K_i$.
Each of the $q/8-1$ or more nodes just counted occurs twice.
We lose at most four indices with $\operatorname{tr}M_i=0$ and at
most four more to avoid repeating either of two previously chosen
nodes. The probability of a split $K_i$ at a new node is therefore
at least $(q/4-10)/(q-2)$ at each of three independent draws. For
large $q$ their joint probability is bounded below by a positive
constant. The algorithm draws these three indices and uses the order
tests to check that each $K_i$ is defined and split. It can check
distinctness of the nodes later, for each candidate parameter.

\paragraph{Recovering and checking the index.}
Use \cref{lem:sz-list} for $h$ and the three split elements just
obtained. Fix the same matrix model throughout the analysis. With high
probability the four lists simultaneously contain the true parameter
of $h$ and the three true traces in this model. The trace is invariant
under the changes of basis used to analyze the separate lists.
For each candidate $z'$ for $z_0$, test primitivity by checking
$(z')^{(q-1)/p}\ne1$ for every prime $p\mid q-1$, using the factored
order of $h$. For each primitive candidate compute the three nodes
$f_i$ using $x=(z')^i$ and discard choices with repeated nodes.
For each triple of nonzero candidate traces $c_i$, interpolate the
unique polynomial of degree at most two taking the values
$c_i^{2-2\theta}$ at these nodes. By \eqref{eq:sz-value} the true
choices give $P_g$, whose constant term $CA$ is nonzero since $AW\ne0$.

For each field root $f$ of a nonzero interpolant, solve
\[
 b+b^\theta=1+(1+f)^r
\]
by binary linear algebra. The kernel of the left-hand side is
$\{0,1\}$, so there are at most two solutions. For each solution
$b\notin\{0,1\}$ compute the discrete logarithm of $1+1/b$ to base
$(z')^\theta$ in $\mathbb F_q^\times$ \cite{Shor}. This gives an
index $1\le i\le q-2$. Test it by computing $\ord(M_i)$ in $S$.
For the true choices, a successful index is recovered because its
$f_i$ is a root of $P_g$, the corresponding $b_i$ solves the displayed
equation, and $1+1/b_i=\lambda^i$. An even order gives the involution
$M_i^{\ord(M_i)/2}$. We check that the output is nonidentity and
squares to the identity in $S$, so spurious candidates cause no error.

\paragraph{Cost and success probability.}
Only four lists of polynomial size are combined, and each nonzero
interpolant contributes at most two roots. After the initial sampling
of $h$, a trial consists of one probe, three indices and the listing
and verification steps. The preceding bounds hold for every $h$ of
order $q-1$. With the four lists each given failure probability at
most $1/16$, the probability that all four contain the required entries
is at least $3/4$ conditional on the successful choice of probe and
indices. Thus independent trials have success probability bounded
below by an absolute constant, and $O(\log(1/\delta))$ trials reduce
the failure probability to at most $\delta$. For the finitely many
smaller fields we may enumerate $S$ from its generators.

This analysis uses uniform samples and correct elementary operations.
There are polynomially many calls under the displayed trial bounds.
Choosing their total sampling and computational error at most $\delta$
by a union bound, and taking $\delta$ a sufficiently small constant,
gives the claimed bounded error. Apart from the supplied group routines,
the quantum computation is confined to discrete logarithms in the
explicit field. All group words can be evaluated on the supplied
preimages, with orders and equality always tested in $S$.
\end{proof}

\section{Finding the first involution in a triality group}\label{triality:main}

\begin{theorem}\label{thm:triality}
Let $S\cong{}^3D_4(q)$, where $q=2^a$ is known. Given black-box
generators of $S$, one can find an involution in $S$ in randomized
polynomial time with oracles for element orders in $S$, integer
factorization and discrete logarithms in $\mathbb F_q^\times$.
In particular, the problem admits a bounded-error quantum
polynomial-time algorithm using the routines of
\cref{sec:elementary,sec:fields}.
If $S$ is given as a section, the algorithm returns a representative
of the involution.
\end{theorem}

For even $q>4$, the black-box recognition algorithm of Kantor and
Magaard \cite[Section~3.2]{KantorMagaard13} uses up to $90q$ samples
to search for a root element. In the matrix group setting, Liebeck
and O'Brien \cite[Section~10.2, Proposition~10.2]{LiebeckOBrien16}
give an $O(q)$ procedure that starts by finding a root involution.
Our recursion accepts an involution in any class. With the oracles
in \cref{thm:triality}, we find one with polynomial dependence on
$\log q$.

In the recursion $S=T_{i,j}$, and we evaluate every group word on
the preimages in $Y_{i,j}$. In particular, if the image of a word
$y$ has even order $2d$ in $S$, then $t_i=y^d$ satisfies
$\ord(t_iR_i)=2$ in $S\le L_i/R_i$. We check this equality in the
section and return $t_i$ immediately. This convention applies to
every order test below. For bounded $q$ we may enumerate $S$.
We analyze the algorithm for sufficiently large $q$, first assuming
exact orders and independent uniform samples.

The proof uses a one-parameter subgroup $h$ for which we can sample
$h_0=h(\lambda)$ with $\lambda$ primitive in $\mathbb F_q^\times$. The
parameter $\lambda$ is unknown. We first construct a bit from element orders
and then evaluate it on a family of words formed from $h_0$ and its
conjugates. The crucial feature of the construction is that we can vary
the conjugate while preserving a particular pole $\rho$ of a rational
function. This gives many binary rows in a common low-dimensional space.
A binary relation among the columns will give an equation for the
unknown $\lambda$. A second family of equations will then give a list
of candidates for $\rho$. When an associated quadratic splits, the
correct pair of candidates yields an element of even order. We use
matrices, traces and changes of basis only in the proof.

The proof separates the two variables in the experiment. A column
is indexed by a power $x$ of $\lambda$. To obtain a new row we change
the conjugating element using a second power $z$ of $\lambda$.
In \cref{triality:mid,triality:lead,triality:pole} we derive the
dependence of a row on $x$ and prove that the change preserves
$\rho$. In \cref{triality:rows,triality:experiment,triality:decode}
we use the dependence on $z$ to control all binary relations among
the columns. Finally, in \cref{triality:cubic,triality:split} we prove
that the recovered pole yields an involution with constant probability.

\subsection{The torus and the order bit}\label{triality:bit}

Let $\kappa=\overline{\mathbb F}_2$ and let $\mathbf G$ be the simply
connected group of type $D_4$ over $\kappa$. We realize $S$ as the fixed
points of the $q$-power Frobenius followed by the diagram automorphism
$\sigma$ of order three. Denote the composite endomorphism by
$\Phi$ and call a point \emph{rational} if $\Phi$ fixes it.
A torus is a connected diagonalizable algebraic
subgroup. For a stable maximal torus we call its group of rational points
a rational maximal torus. An element is semisimple if it is diagonalizable
over $\kappa$, and regular semisimple if its centralizer in $\mathbf G$
is a maximal torus. The three eight-dimensional modules are the vector
module and the two half-spin modules. Triality permutes them cyclically
\cite[Section~4.3, p.~1024]{Sin94}.
We use hyperbolic pairs $e_i,f_i$ in the vector module. In the usual
description of the roots as $\pm\epsilon_i\pm\epsilon_j$, take
simple roots $\epsilon_1-\epsilon_2,\epsilon_2-\epsilon_3,
\epsilon_3-\epsilon_4,\epsilon_3+\epsilon_4$. The highest root is
$\epsilon_1+\epsilon_2$. Its coroot $h$ is fixed by $\sigma$ and, with
$f_1,f_2$ placed last in the ordered basis, acts by
\[
  X(x)=h(x)=\operatorname{diag}(x,x,1,1,1,1,x^{-1},x^{-1}).
\]
The same weights occur on both half-spin modules, since these are
obtained by twisting the vector module by $\sigma$ and $\sigma^2$.
We equip each module with the corresponding invariant quadratic
form. The adjoints used below refer to its polar form.

\paragraph{Sampling a generator.}
The highest root and the three outer simple roots are mutually orthogonal.
Their rank-one subgroups commute since no sum or difference of two of
these roots is a root. The endomorphism $\Phi$ stabilizes the first
subgroup and cycles the other three. Its fixed points in the latter
product are determined by one component fixed by $q^3$-Frobenius.
This gives commuting rational subgroups
$\mathrm{SL}_2(q)$ and $\mathrm{SL}_2(q^3)$
\cite[proof of Lemma~3.3]{KantorMagaard13}.
In characteristic two the central identifications are trivial
on geometric points. The seven classes of rational maximal tori
have the following structures, where $C_m$ denotes a cyclic group of order
$m$ \cite[Lemma~2.4 and Table~2]{LDG}.
\[
\begin{array}{ll}
 C_{q-1}\times C_{q^3-1}, & C_{q+1}\times C_{q^3+1},\\
 C_{(q-1)(q^3+1)}, & C_{(q+1)(q^3-1)},\\
 C_{q^2+q+1}\times C_{q^2+q+1}, &
 C_{q^2-q+1}\times C_{q^2-q+1},\\
 C_{q^4-q^2+1}. &
\end{array}
\]
We call the two types in the second row \emph{mixed}. They arise by taking
a split torus in one rank-one factor and a nonsplit torus in the other.
Indeed the four coroots span a lattice of full rank, so the resulting
algebraic torus is maximal. The rational component orders are coprime
since $q$ is even and $\gcd(q^3-1,q^3+1)=1$.

The root characters record the action of the torus by conjugation on the
root subgroups. In coordinates for the four orthogonal coroots they are
the squares of individual coordinates and their inverses, together with the
products of all four coordinates with independent exponents $\pm1$.
Indeed, a root outside the orthogonal frame has inner product $\pm1$
with each of its four members. In a mixed torus the coordinates are
$(v,b,b^{\pm q},b^{\pm q^2})$. If $v,b\ne1$, the single-coordinate
characters are nontrivial. A product character could equal one only
if $v^{\pm1}$ belonged to the cyclic group generated by $b$, which
coprimality excludes. Conversely, if $v=1$ or $b=1$,
some root character is trivial. Thus regularity in a mixed torus is
equivalent to both components being nonidentity.

Set $m_T=(q-1)(q^3+1)$. For sufficiently large $q$ none of the other
six torus orders is divisible by $m_T$, since the order polynomials are
distinct and all their ratios tend to one. An element of order $m_T$
has odd order, hence is semisimple and lies in a rational maximal torus
\cite{Carter}. It must therefore generate the rational points of a torus of the desired type.
Such a generator is regular, so its centralizer determines this torus
uniquely. The normalizer has order $4m_T$ \cite[Table~2]{LDG}. Counting
$\varphi(m_T)$ generators in each of $|S|/(4m_T)$ conjugates shows
that a uniform element has order $m_T$ with probability
\[
 \frac{\varphi(m_T)}{4m_T}\ \ge\ \frac{1}{4(1+\log_2 m_T)}.
\]
Raising such an element to $q^3+1$ eliminates the nonsplit component and
preserves primitivity in the split component. All tori of this type
are conjugate under $S$. We may therefore make a single change of basis
by an element of $S$ in the analysis and write the result as
$h_0=h(\lambda)$. This leaves the distribution of each independent
uniform conjugator unchanged.

\paragraph{The sign detected by orders.}
For $s\in\mathbf G$ write the eigenvalues on the vector module as
$z_i,z_i^{-1}$ for $1\le i\le4$ and put $Y_i=z_i+z_i^{-1}$.
These scalars refer to $s$ even when we suppress its name.
Define $A,B,C,D$ by
\begin{equation}\label{eq:triality-quartic}
 \prod_{i=1}^4(V+Y_i)=V^4+AV^3+BV^2+CV+D .
\end{equation}
Let $A_1,A_2,A_3$ be the traces of $s$ on the vector and two half-spin
modules, respectively. Then
\[
 A=A_1,\qquad C=A_2A_3,\qquad D=(A_2+A_3)^2 .
\]
Indeed, the unipotent part of $s$ preserves every eigenspace of its
semisimple part and has all eigenvalues one. Thus it suffices to
compute on a torus. The half-spin weights are $\prod_i z_i^{\pm1/2}$,
distinguished by the parity of the number of minus signs.
Squaring the sum of all weights gives $\prod_i Y_i$. In the
product of the two half-spin sums the signs differ in one or three places.
For one differing sign, the other three signs determine it by parity.
These contributions sum to $\sum_{i<j<k}Y_iY_jY_k$. When three signs
differ, each contribution occurs four times and vanishes in the sum.
The trace on the second exterior power of the vector module equals $B$,
since the four inverse pairs contribute $4=0$ and all other terms sum
to $\sum_{i<j}Y_iY_j$. The latter terms are exactly the root characters.
In particular $B$ and the two expressions
\[
 P=B^2+AC,\qquad
 Q=ABC+C^2+A^2D=\prod_{i<j}(Y_i+Y_j)
\]
are invariant under triality. Here $AC=A_1A_2A_3$ and
$C^2+A^2D=\sum_{i<j} A_i^2 A_j^2$. The product formula for $Q$ follows
by expanding the three factors $(Y_i+Y_j)(Y_k+Y_l)$ indexed by
partitions into two pairs, as in the proof below.
Thus $P,Q\in\mathbb F_q$ when $s\in S$. The equality $Y_i=Y_j$ holds
precisely when $z_i=z_j^{\pm1}$, since both $z_i$ and $z_i^{-1}$ solve
$Z^2+Y_iZ+1=0$. Hence $Q\ne0$ excludes every trivial root value on the
semisimple part. Its centralizer in the simply connected group is then
a torus \cite{Carter}, so the commuting unipotent part is trivial.

\begin{lemma}\label{lem:triality-bit}
For $s\in S$ let $\epsilon(s)$ be one if $\ord(s)$ divides none of
$q^3-1$, $q^3+1$, $q^4-q^2+1$, and zero otherwise. If $Q(s)\ne0$, then
\[
 \epsilon(s)=\tau(R(s)),\qquad R(s)=1+P(s)^3/Q(s)^2,
\]
where $\tau$ is the absolute trace from $\mathbb F_q$ to $\mathbb F_2$.
\end{lemma}
\begin{proof}
We give the characteristic-two resolvent computation explicitly
\cite{Berlekamp,Carmon}. For each partition of $\{1,2,3,4\}$ into
pairs form
\[
  (Y_i+Y_j)(Y_k+Y_l)=Y_iY_j+Y_kY_l+B.
\]
Write $r,s',t$ for the three resulting numbers. Each monomial
$Y_iY_j$ occurs twice in the sum, so $r+s'+t=0$. Expanding the other
two elementary symmetric functions gives
\[
 rs'+s't+tr=B^2+AC,\qquad rs't=ABC+C^2+A^2D .
\]
Thus $r,s',t$ are roots of $Z^3+PZ+Q$. They are distinct since any
equality, together with the vanishing sum, would force $Q=0$.
For this cubic the parity criterion is the trace test of Williams
\cite[Theorem~1, equation~(2.2)]{Williams75}. We derive it here to
track the action on the four original roots. The expression
\[
 \gamma=\frac{r^2s'+(s')^2t+t^2r}{Q}
\]
is unchanged by a three-cycle. A transposition adds one, since the sum
of the two numerators is $(r+s')(s'+t)(t+r)=Q$. Substituting
$t=r+s'$ gives $\gamma^2+\gamma=1+P^3/Q^2$. The action on the three
partitions has the same sign as the permutation of the four $Y_i$,
since each transposition exchanges exactly two partitions.
The $q^3$-power Frobenius permutes the $Y_i$, as $\Phi^3$ is the
ordinary $q^3$-power Frobenius. Its parity, written in $\mathbb F_2$,
is therefore
\[
 \gamma^{q^3}+\gamma
   =\sum_{b=0}^{3a-1}(\gamma^2+\gamma)^{2^b}
   =3\tau(R)=\tau(R),
\]
where the penultimate equality uses $R\in\mathbb F_q$.

Conjugating a stable maximal torus to the standard one identifies the
defining endomorphism on the torus with the $q$-power map followed by
$w\sigma$ for a Weyl group element $w$ \cite{Carter}. Thus on a rational
point the $q^3$-power map acts by $(w\sigma)^{-3}$. Now $(w\sigma)^3$ is in the
Weyl group of type $D_4$, a group of signed permutations with an even
number of sign changes. The sign changes invert individual $z_i$ and
therefore disappear on the $Y_i$. The permutation sign is
$\det((w\sigma)^3)=\det(w\sigma)$. This is the constant coefficient of
the torus order polynomial $\det(qI-w\sigma)$ \cite{Carter}. In the
displayed list precisely the two mixed types have negative constant
coefficient.

For the other types the exponent divides one of the three integers in
the statement. In a mixed torus regularity forces nontrivial components
of coprime orders dividing $q^3-1$ and $q^3+1$, respectively. Their
product divides neither integer. It also cannot divide $q^4-q^2+1$,
since the latter divides $q^6+1$ and the product divides $q^6-1$.
\end{proof}

\paragraph{Passing from geometric to rational parameters.}
A property holds \emph{generically} if it holds on a nonempty Zariski
open subset of the irreducible parameter space over $\kappa$.
We explain why the exceptional sets in this proof are small for
uniform samples from the finite group, even though its defining
endomorphism varies with $q$. The open Bruhat cell is the product
$\mathbf U^-\mathbf T\mathbf U^+$ of the negative and positive maximal
unipotent subgroups with the standard maximal torus between them.
Multiplication gives unique coordinates on this open subset
\cite{Carter}. Order the roots in each unipotent group by absolute
height, grouping the commuting roots in each triality orbit.
An orbit of length three has rational
coordinates $v,v^q,v^{q^2}$ with $v\in\mathbb F_{q^3}$. Writing $v$ in a
fixed $\mathbb F_q$-basis $(b_1,b_2,b_3)$ gives linear forms with
coefficient matrix $(b_j^{q^i})_{0\le i\le2,\,1\le j\le3}$. Its
determinant is nonzero by separability. A fixed root contributes one
$\mathbb F_q$-coordinate. The simple coroots form a basis of the
cocharacter lattice, so the same description works in the torus,
excluding zero in each multiplicative coordinate. Over $\kappa$ these
changes of variables are invertible and linear. In particular, their
degrees are bounded independently of $q$ despite the Frobenius powers
in the description of rational points.

There are twelve positive roots, and the simple roots form one fixed
point and one orbit of length three. Consequently the rational cell has
$q^{24}(q-1)(q^3-1)$ points, a fraction $1-O(q^{-1})$ of
$|S|=q^{12}(q^8+q^4+1)(q^6-1)(q^2-1)$. A nonzero polynomial of total
degree $D$ in $b$ variables over $\kappa$ has at most $Dq^{b-1}$ zeros on
$\mathbb F_q^b$, by induction on $b$. Applying this bound in the cell
coordinates shows that a fixed number of proper algebraic exceptional
conditions of bounded degree cost $O(q^{-1})$ in probability.
For conditions involving a bounded number
of successive square roots one can first raise to a fixed power of two
and clear denominators.

\subsection{The three traces of the square-root word}\label{triality:mid}

For a conjugator $g\in S$, a sign $\varepsilon\in\{1,-1\}$ and
$x\in\mathbb F_q^\times$, put
\[
 Y(x)=g h(x)^\varepsilon g^{-1},\qquad M(x)=X(x)Y(x),\qquad
 J(x)=\sqrt{M(x)},\qquad W(x)=J(x)^{-1}X(x).
\]
We start with $\varepsilon=1$. Later we change both $g$ and $\varepsilon$
to generate the rows of the binary matrix. As in \cref{sec:fields},
the last two expressions are used by the algorithm only for odd
$m=\ord(M(x))$, when $J(x)=M(x)^{(m+1)/2}$. At a regular semisimple
point this is the unique square root in the centralizing torus,
since squaring is bijective there. Our goal is to express the three
traces of $W$ with a common quadratic denominator.

For the calculation take $g$ and $x$ to be geometric variables. The
nonvanishing conditions used below hold on a common dense open set,
as proved in \cref{triality:cubic,triality:split}. The two signs are
equivalent for this purpose, since a Weyl representative in the
highest-root subgroup inverts $h$. Set
\[
 u=x+x^{-1},\qquad \xi=\frac1{1+x},\qquad U=\frac1u=\xi^2+\xi.
\]
Work first in any one of the three modules. Write $E,F$ for the
projectors onto the $x$-weight spaces of $X,Y$, respectively, along
their other weight spaces. These projectors are independent of $x$.
Since the polar form pairs opposite weights, $E^*,F^*$ project onto
the inverse weight spaces. For example,
\[
 X=I+(x+1)E+(x^{-1}+1)E^* .
\]
All four projectors have rank two and hence have trace zero. In the
trace of $XY$ the mixed products $EF^*,E^*F$ have the same trace by
adjunction, so their contributions cancel. Likewise
$\operatorname{tr}(EF)=\operatorname{tr}(E^*F^*)$. Their scalar
multipliers sum to $(x+1)^2+(x^{-1}+1)^2=u^2$. Writing $a_i$ for
$\operatorname{tr}(EF)$ on module $i$, we obtain
\[
 A_i(M)=a_i u^2,\qquad
 B(M)=u^2(b+cu+du^2)
\]
for suitable $b,c,d$. For the second formula, $B(M)$ is a Laurent
polynomial of degree at most four in either direction and is invariant
under inversion of $x$, since $M(x^{-1})$ is conjugate to $M(x)^{-1}$.
It belongs to $\kappa[u]$ for fixed $g$, since $x^j+x^{-j}$ is a
polynomial of degree $j$ in $u$ for $j>0$, by induction. Moreover,
$M+M^{-1}=(M-I)^2M^{-1}$ vanishes to order at least two at $x=1$.
The eigenvalues $Y_i$ have valuation at least two there, as is seen by
dividing the matrix by $(x+1)^2$ before taking its characteristic
polynomial. Hence $B(M)$ vanishes to order at least four, and $u$ has a
double zero there.

Put $C_0=a_2a_3$ and $D_0=(a_2+a_3)^2$ in the vector module. Then
$C(M)=C_0u^4$ and $D(M)=D_0u^4$. Define
\begin{equation}\label{eq:triality-def}
 \begin{aligned}
 N&=a_1 C_0, & e&=C_0^2+a_1^2 D_0,\\
 Q_0(u)&=e+N(b+cu+du^2), & Q(M)&=u^8 Q_0(u),\\
 \mathcal B&=bU^2+cU+d, & \Omega&=U^2 Q_0(u)=eU^2+N\mathcal B .
 \end{aligned}
\end{equation}
The quantities $N,e,b,c,d$ are invariant under triality, hence lie
in $\mathbb F_q$ for rational pairs. In the half-spin modules we
cyclically permute $a_1,a_2,a_3$ when defining $C_0,D_0$.

\begin{lemma}\label{lem:triality-traces}
On the open set where $uQ_0(u)\ne0$ and $D_0\ne0$ in all three modules,
\begin{equation}\label{eq:triality-traces}
  A_i(W)^2=\frac{a_i c^2}{\Omega},\qquad i=1,2,3 .
\end{equation}
\end{lemma}

\begin{proof}
We first obtain an expression for the whole matrix $W$ after entrywise
squaring. This expression will also control $B(W)$ in the next subsection.
We work in the vector module, the other calculations following by triality.
Within the matrix calculation, $C,H,P,R$ denote matrices. We distinguish
the scalar invariants by writing their arguments. For a matrix $Z$ let
$Z^{[2]}$ denote entrywise squaring in a hyperbolic basis, and put
$Z^\#=ZZ^*Z$.

\smallskip\noindent\emph{The matrix formula.}
We start from the sum of the two torus matrices. Using $J^2=XY$
and $W=J^{-1}X$ gives $JW=X$ and $J^{-1}W=Y^{-1}$. Hence
\[
 B_0=X+Y^{-1}=(J+J^{-1})W,\qquad K=M+M^{-1}=B_0B_0^*.
\]
Define
\[
 \begin{aligned}
 C_*&=E+E^*+F+F^*, & C&=C_*^{[2]},& H&=(E+F^*)^{[2]},\\
 R&=U^2B_0^{[2]}=H+\xi^2 C, & P&=C^{-1}RC^{-1}. &&
 \end{aligned}
\]
Indeed, $U(x+1)=1+\xi$ and $U(x^{-1}+1)=\xi$, giving the expression
for $R$. To justify the inverse in $P$, note that the eigenvalues of
$K$ are the four $Y_i$, each twice. Thus $D(M)\ne0$ implies that
$K$ and $B_0$ are invertible. The images of $E+E^*$ and $F+F^*$,
which we call the two supports, have dimension four. Their sum
contains $\operatorname{im}B_0$, so they are complementary. If
$C_*v=0$, then $(E+E^*)v=(F+F^*)v=0$. Both projectors are self-adjoint,
so $v$ is perpendicular to both supports and must vanish. This proves
that $C_*$ and $C$ are invertible.

Likewise $C=H+H^*$ is a sum of two matrices of rank at most four
whose images are complementary. The equality
$I=HC^{-1}+H^*C^{-1}$ identifies the two summands as the projections
onto these images. In particular $HC^{-1}H^*=0$. Expanding now gives
\[
 RC^{-1}R^*=HC^{-1}H^*+\xi^2(H+H^*)+\xi^4C=U^2C,
 \qquad PR^*=U^2 I .
\]

We claim the following polynomial identity.
\begin{equation}\label{eq:triality-L}
 \begin{aligned}
 L=\Omega W^{[2]}={}& C_0\bigl(R^\#+(\mathcal B+a_1^2)R+D_0U^2P\bigr)\\
     &+a_1\bigl(D_0^2P^\#+(D_0\mathcal B+C_0^2)P+D_0U^2R\bigr).
 \end{aligned}
\end{equation}
Indeed, write $R=mW^{[2]}$ with $m=U^2(J+J^{-1})^{[2]}$. In our
hyperbolic basis the Gram matrix has entries in $\mathbb F_2$, so
entrywise squaring commutes with adjunction. Since $W^*=W^{-1}$,
the relation $PR^*=U^2I$ gives $P=lW^{[2]}$ with $l=U^2m^{-1}$.
The matrices $m,l$ are commuting self-adjoint semisimple matrices.
In fact the eigenvalues of $J+J^{-1}$ are the square roots of the
$Y_i$, each twice, and entrywise squaring squares these eigenvalues.
Thus $m,l$ have corresponding eigenvalues $U^2Y_i,1/Y_i$.
Dividing \eqref{eq:triality-quartic} at $Y_i$ by $u^4Y_i^2$ yields
\[
 lm=U^2I,\qquad D_0l^2+C_0l+\mathcal B I+a_1m+m^2=0.
\]
Multiply the second relation by $C_0m+a_1D_0l+NI$. The coefficients of
$m^2$ and $l^2$ vanish since $N=a_1C_0$. After using $lm=U^2I$, the
constant term is $(eU^2+N\mathcal B)I=\Omega I$. Multiplication on the
right by $W^{[2]}$ gives \eqref{eq:triality-L}, using
$m^3 W^{[2]}=R^\#$ and $l^3 W^{[2]}=P^\#$.

\smallskip\noindent\emph{Traces of the four matrix terms.}
With $\partial=x\,d/dx$ we have, for every integer $j$,
\begin{equation}\label{eq:triality-trace-derivative}
 \operatorname{tr}(K^j B_0)=u\sum_{i=1}^4 Y_i^{j-1}\partial Y_i .
\end{equation}
To prove this identity, work over a splitting field of the
characteristic polynomial of $M$ in the variable $x$. The eight
eigenvalues are distinct, since $Q(M)D(M)\ne0$. Thus the field
extension is separable, the derivation $\partial$ extends uniquely,
and the eigenbasis may be chosen in hyperbolic pairs. In pair $i$
the sum of the two diagonal entries of $B_0$ equals either diagonal
entry of $B_0+B_0^*$. Logarithmic differentiation of $M=XY$ gives
\[
 u(\partial M)M^{-1}
 =X+X^{-1}+X(Y+Y^{-1})X^{-1}.
\]
Here $u(\partial X)X^{-1}=X+X^{-1}$ by the weight decomposition,
and the same identity holds for $Y$. As $XYX^{-1}=MYM^{-1}$, the
displayed matrix and $B_0+B_0^*$ have the same diagonal entries in
the chosen eigenbasis. Differentiating $Mv_i=z_i v_i$ and taking
the $v_i$-coordinate cancels the terms involving $\partial v_i$.
The corresponding entry of $u(\partial M)M^{-1}$ is therefore
$u\,\partial z_i/z_i=u\,\partial Y_i/Y_i$. Since $K$ acts by $Y_i$
on the whole pair, summing proves \eqref{eq:triality-trace-derivative}.

Set $r_i=1/Y_i$. We have
\[
 \sum_iY_i=a_1u^2,\qquad \sum_i r_i=C_0/D_0,\qquad
 \sum_{i<j}r_i r_j=\mathcal B/D_0 .
\]
For $j=1$ the right side of \eqref{eq:triality-trace-derivative}
is $u\partial\sum_iY_i=0$. For $j=-1$ it is
$u\partial\sum_i r_i=0$. For $j=-2$ it equals
\[
 u\sum_i r_i\partial r_i
 =u\partial\sum_{i<j}r_i r_j
 =u\partial(\mathcal B/D_0)=c/D_0 .
\]
The first equality uses $(\sum_i r_i)\partial(\sum_i r_i)=0$ in
characteristic two, and the last uses $u\partial U=1$. Also
$\operatorname{tr}B_0=0$ by the multiplicities of the weights.
Using $K=B_0B_0^*$ and $PR^*=U^2I$ gives
\[
 R^\#=U^6(KB_0)^{[2]},\qquad
 P=(K^{-1}B_0)^{[2]},\qquad P^\#=(K^{-2}B_0)^{[2]}
\]
and hence
\[
 \operatorname{tr}R=\operatorname{tr}R^\#=\operatorname{tr}P=0,\qquad
 \operatorname{tr}P^\#=c^2/D_0^2 .
\]
Consequently $\operatorname{tr}L=a_1c^2$. Applying the same argument
in each module proves \eqref{eq:triality-traces}.
\end{proof}

\subsection{The leading coefficient and the change of conjugator}\label{triality:lead}

The three traces determine all the coefficients of the quartic for $W$
except $B(W)$. We next bound the degree of its numerator. In the following
calculation we retain the matrix notation of \eqref{eq:triality-L}.

\begin{lemma}\label{lem:triality-leading}
The matrix $L(\xi)$ has degree at most four. The polynomial
$\Gamma=\Omega^2 B(W)^2$ in $U$ satisfies
\begin{equation}\label{eq:triality-gamma}
 \deg_U\Gamma\le2,\qquad [U^2]\Gamma=bc^2e .
\end{equation}
\end{lemma}
\begin{proof}
The formula for $L$ has degree at most six in $\xi$. Only the summand
$cU$ in $\mathcal B$ contributes odd powers, and it is multiplied by
matrices of degree at most two. Thus there is no term of degree five.

To compute the term of degree six, consider $K/u$ at $x=1$.
The expansion $B_0=(x+1)C_*+O((x+1)^2)$ shows that the limit is $C_*^2$.
Its characteristic polynomial is $(V^4+bV^2+D_0)^2$, by taking the
limit of the quartic for the four values $Y_i/u$, each counted twice.
Relative to the direct sum of the two supports, let $A',B'$ denote the
cross projections from one support onto the other. Then
\[
  C_*=\begin{pmatrix} I&A'\\ B'&I\end{pmatrix},
  \qquad
  C_*^2=\begin{pmatrix} I+A'B'&0\\0&I+B'A'\end{pmatrix}.
\]
The two blocks have identical characteristic polynomials by
$\det(I+sA'B')=\det(I+sB'A')$. Their product is
$(V^4+bV^2+D_0)^2$, so each equals $V^4+bV^2+D_0$.

On the first support, take dual bases in $\operatorname{im} E$ and
$\operatorname{im} E^*$. Since $C_*$ is self-adjoint, the bilinear
form $(v,w)\mapsto\langle C_*v,C_*w\rangle=\langle v,C_*^2w\rangle$
is alternating, where $\langle\, ,\,\rangle$ is the polar form.
The resulting block form of the restriction of $C_*^2$ is
\[
 D'=\begin{pmatrix}D&hJ_2\\ kJ_2&D^\top\end{pmatrix},
 \qquad J_2=\begin{pmatrix}0&1\\1&0\end{pmatrix},
 \qquad
 \operatorname{tr}D=\operatorname{tr}(EC_*^2)
 =\operatorname{tr}\bigl(E(F+F^*)\bigr).
\]
Here the last equality follows by expanding $C_*^2$ and using
$\operatorname{tr}E=0$. For a $2$-by-$2$ matrix $D$ we have
$DJ_2+J_2D^\top=(\operatorname{tr}D)J_2$. Together with
Cayley--Hamilton for $D$, block multiplication gives
\[
 (D')^2+(\operatorname{tr}D)D'+(\det D+hk)I=0,\qquad
 \det(VI-D')=(V^2+(\operatorname{tr}D)V+\det D+hk)^2 .
\]
For the determinant identity, interchange the two block rows of
$VI-D'$. This gives an alternating matrix with diagonal blocks
$kJ_2,hJ_2$ and lower left block $VI-D$. Expansion of its determinant
gives $(hk+\det(VI-D))^2$.
The same calculation applies to the second support. Comparing
coefficients and applying entrywise squaring to the two quadratic
identities yields
\[
 b=\bigl(\operatorname{tr}(E(F+F^*))\bigr)^2,\qquad
 (C^2)^2+bC^2+D_0 I=0 ,
\]
where $C=C_*^{[2]}$.
The coefficients of $\xi^6$ in the two parentheses of
\eqref{eq:triality-L} are respectively
\[
 C^3+bC+D_0C^{-1},\qquad
 D_0^2 C^{-3}+D_0 b C^{-1}+D_0 C.
\]
Both vanish by this quadratic relation, proving the degree bound.

Inverting $x$ sends $\xi$ to $\xi+1$ and $W$ to $W^{-1}$, since
$M(x^{-1})=X^{-1}M(x)^{-1}X$. It follows that
\[
 L(\xi)+L(\xi+1)=\Omega(W+W^{-1})^{[2]}=Z_0+UZ_1,
 \qquad Z_1=[\xi^3]L=c(C_0C+a_1D_0 C^{-1}).
\]
Indeed the translated sum of the fourth powers is constant, and the
coefficient of $\xi^3$ in $L$ comes only from $cU$ in $\mathcal B$.

Let $e_j$ denote the $j$th elementary symmetric function of the eigenvalues
of a matrix. Then $\Gamma=e_2(L)$ is polynomial in $\xi$ and is invariant
under $\xi\mapsto\xi+1$. It is a polynomial in $U$ since each polynomial
in $\xi$ has a unique decomposition $f(U)+\xi g(U)$. The eigenvalues of
$Z_0+UZ_1$ are the four scaled inverse-pair sums $\Omega Y_i(W)^2$,
each counted twice. Thus
\[
 \Gamma^2=e_4(Z_0+UZ_1),
\]
of degree at most four. To evaluate the leading coefficient let $t_1,t_2$
be the roots of $V^2+bV+D_0$. Generically they are distinct, and each
occurs four times for $C^2$. The eigenvalues of $Z_1^2$ are
$\omega_i=c^2(C_0^2 t_i+a_1^2D_0^2/t_i)$ with these multiplicities.
Indeed $C^2$ is annihilated by that quadratic. The polynomial for
$Z_1$ is therefore $(V+\sqrt{\omega_1})^4(V+\sqrt{\omega_2})^4$.
Its fourth elementary coefficient equals $(\omega_1+\omega_2)^2$.
Taking the square root of $[U^4]\Gamma^2=e_4(Z_1)$ gives
\[
 [U^2]\Gamma
   =c^2\bigl(C_0^2(t_1+t_2)+a_1^2D_0^2(t_1^{-1}+t_2^{-1})\bigr)
   =bc^2 e .
\]
\end{proof}

\paragraph{Changing the conjugator.}
We now describe the operation that varies a row. At a parameter $z$ with
$t=z+z^{-1}$ and $M(z)$ regular semisimple, define the \emph{move}
\[
  m_z(g,\varepsilon)=(J(z)g,-\varepsilon).
\]
We use primes for the quantities attached to the new pair. Thus
$Y'(x)=J(z)Y(x)^{-1}J(z)^{-1}$, where $x$ is still a free variable.
At $x=z$ one has
\[
 M'(z)=\bigl(X(z)J(z)^{-1}\bigr)^2\ \sim\ W(z)^2 ,
\]
where $\sim$ denotes conjugacy. Hence \eqref{eq:triality-traces} gives
$a_i't^2=A_i(W(z))^2$ and, since $\Omega(1/t)=Q_0(t)/t^2$,
\[
  a_i'=k a_i,\qquad k=\frac{c^2}{Q_0(t)}.
\]

To justify reversing the operation, we first check regularity. From
\eqref{eq:triality-traces} and \eqref{eq:triality-gamma} we obtain
\begin{equation}\label{eq:triality-delta}
 Q(W)^2=\frac{\Delta}{\Omega^5},\qquad
 \Delta=Nc^6\Gamma+ec^8\Omega,\qquad
 [U^2]\Delta=c^8e^2\ne0 .
\end{equation}
Indeed, the leading coefficient is
$Nbc^8 e+ec^8(e+Nb)=c^8e^2$, nonzero generically by
\cref{triality:cubic}. Hence $M'(z)$ is generically regular semisimple,
since $Q(M'(z))=Q(W(z))^2$. Every square root of a regular semisimple
element centralizes it and thus lies in its centralizing torus.
Consequently $J'(z)=X(z)J(z)^{-1}$. Applying $m_z$ twice returns
$(X(z)g,\varepsilon)$, which amounts to simultaneous conjugation by
$X(z)$ since $X(z)$ commutes with every $X(x)$.

In particular, at a generic value of $z$ the new pair is generic
whenever the original pair is generic. To see the precise meaning
of this assertion, work over $\kappa(z)$ and take $g$ to be a generic
point of $\mathbf G$. Both square roots are algebraic over their
inputs, and the second output recovers $g$ by left multiplication
by $X(z)^{-1}$. Thus the fields generated by $g$ and by $J(z)g$ over
$\kappa(z)$ have equal transcendence degree. This justifies applying
identities of generic pairs to the moved pair.

The reverse application of \eqref{eq:triality-traces} at the very same
$z$ is valid since $D_0'=k^2D_0\ne0$ in each module and
$Q(M'(z))=Q(W(z))^2\ne0$. It requires no independence of $z$ from the
moved pair. The two multipliers are reciprocal because $a_1''=a_1\ne0$,
so $Q_0'(t)=k(c')^2$. Combining
$Q(W(z))^2=t^8Q_0'(t)$ with \eqref{eq:triality-delta} yields
\begin{equation}\label{eq:triality-move}
 T=\frac{c}{a_1^2},\qquad
 (T')^2=\frac{t^2\Delta(1/t)}{a_1^4 c^{10}} .
\end{equation}
The right side has degree at most two in $t$. We next show that its
linear coefficient vanishes, and that the resulting zero of $\Delta$
is preserved by the move.

\begin{lemma}[Trace estimate]\label{lem:triality-balance}
Let $R$ be a rational function over $\mathbb F_q$ of bounded degree in a
fixed number of variables. Suppose $R$ is not of the form $v^2+v$ in the
rational function field over $\kappa$. For uniform inputs off the poles,
each bit occurs as $\tau(R)$ with probability $1/2+O(q^{-1/2})$.
\end{lemma}
\begin{proof}
Write $R=A/B$ in lowest terms, and let $d$ denote the number of input
variables. For a prescribed bit, choose $\alpha\in\mathbb F_q$ of that
trace. The polynomial $y^2+y+R+\alpha$ is irreducible over the geometric
function field, since $\alpha$ itself is an Artin--Schreier value over
$\kappa$. Clearing denominators gives a geometrically irreducible affine
hypersurface $B(y^2+y+\alpha)+A=0$ by Gauss's lemma. Each matching input
off $B=0$ gives exactly two rational points by \cref{sec:fields}.
The Lang--Weil upper bound \cite[equation~(1.2)]{Slavov} is $q^d+O(q^{d-1/2})$ for this
hypersurface, with constant controlled by the degrees and $d$. Dividing
by twice the number $q^d+O(q^{d-1})$ of admissible inputs bounds either
probability by $1/2+O(q^{-1/2})$. The two probabilities sum to one,
which proves the assertion. In particular a simple pole, even after
adding a function of the form $v^2+v$, certifies the hypothesis since every pole of such
a function has even order.
\end{proof}

\subsection{The common pole}\label{triality:pole}

The move changes the coefficients of the rational function whose trace
gives the order bit. The essential point is that we can choose a
representative of this function with just one possible finite pole
$\rho$ in the column variable $U$, and that the move preserves
$\rho$. In this subsection $z$ is the parameter of the move,
$t=z+z^{-1}$ and $x$ is the independent column parameter.
Primes always refer to the moved pair, including in $Q_0'$ and
$\Delta'$. We write derivatives explicitly.

\begin{lemma}\label{lem:triality-pole}
For a generic pair $(g,\varepsilon)$ there are scalars $\alpha,\beta$,
independent of $z$, such that
\begin{equation}\label{eq:triality-affine}
 T'=\alpha+\beta t,\qquad
 \Delta(U)=a_1^4c^{10}(\alpha U+\beta)^2,\qquad
 T\alpha=e/a_1^4 .
\end{equation}
The ratio $\rho=\beta/\alpha$ is invariant under the move. In particular,
$\Delta(U)=c^8e^2(U+\rho)^2$.
\end{lemma}

\begin{proof}
By \eqref{eq:triality-move}, $(T')^2$ is a polynomial of degree at most two
in $t$. To rule out a linear term we prove that $T'$ is rational in $z$
over the algebraic closure of the coefficient field of the initial pair.
Here we hold that pair fixed. This requires some
care since the move uses a square root.

By \eqref{eq:triality-L} the entries of $W(z)$ and $W(z)^{-1}$ have
rational squares. Since $J=XW^{-1}$, the same is true of $J(z)$ and its
inverse. Under the move the projector $F$ becomes
$F'=J(z)F^*J(z)^{-1}$. The formula
$b'=(\operatorname{tr}(E(F'+(F')^*)))^2$ in \cref{triality:lead}
therefore makes $b'$ rational.

To treat $d'$, note that the coefficient of $x^4$ in
$B(M)=e_2(M)$ equals $d$. It is $e_2(EF)$ because the coefficient
of $x^2$ in $M$ is $EF$, and the entries of $M$ have Laurent degree
at most two. The image of $EF$ lies in the two-dimensional space
$\operatorname{im}E$, so this second exterior trace equals
$\det_{\operatorname{im}E}(EFE)$. Conjugation by $X(z)$ has no effect
on the compression to $\operatorname{im}E$ since $X(z)$ commutes with
$E$ and is scalar on its image. Hence
\[
 d'=\det_{\operatorname{im} E}\big(EW(z)^{-1}F^*W(z)E\big).
\]
At $z$, use $WY=XW^{-1}$, or equivalently $W^{-1}=X^{-1}WY=YWX^{-1}$.
Since $X^{-1}$ acts by $z^{-1}$ on the image of $E$ and $Y$ acts by
$z^{-1}$ on the image of $F^*$, we have
\[
 EW^{-1}F^*=z^{-2}EWF^*,\qquad
 F^*W^{-1}E=z^{-2}F^*WE.
\]
For the remainder of this calculation let $\xi=1/(1+z)$ and define
\[
 A(\xi)=E^{[2]}L(\xi)(F^*)^{[2]},\qquad
 A_{\rm rev}(\xi)=(F^*)^{[2]}L(\xi)E^{[2]} .
\]
Inversion of $z$ replaces $\xi$ by $\xi+1$ and $W$ by $W^{-1}$,
fixing $\Omega$. Squaring the two identities entrywise and using
$z=(1+\xi)/\xi$ gives
\[
 (1+\xi)^4 A(\xi+1)=\xi^4A(\xi)
\]
and the same equality for $A_{\rm rev}$. Since $\xi$ and $1+\xi$ are
coprime, every entry of $A(\xi)$ is divisible by $(1+\xi)^4$.
The degree bound on $L$ thus gives $A(\xi)=(1+\xi)^4 A(0)$,
and likewise for $A_{\rm rev}$. In the product
$A(\xi+1)A_{\rm rev}(\xi)$ the scalar factor is
$(\xi(1+\xi))^4=t^{-4}$. Taking determinants on the two-dimensional
image of $E^{[2]}$ and using $\Omega(1/t)=Q_0(t)/t^2$ gives
\[
 (d')^2
 =\frac{\det(A(\xi+1)A_{\rm rev}(\xi))}{\Omega(1/t)^4}
 =\frac{\det(A(0)A_{\rm rev}(0))}{Q_0(t)^4}.
\]
By injectivity of squaring, $d'Q_0(t)^2$ is constant over the
algebraic closure of the initial coefficient field. In particular
$d'$ is rational in $z$. Finally $M'(z)$ is
conjugate to $W(z)^2$, so
\[
 c'=\frac{B(W(z))^2/t^2+b'+d't^2}{t}.
\]
This is rational in $z$ since $B(W)^2=\Gamma/\Omega^2$. The same
holds for $T'=c'/(a_1')^2$. The derivative of its square must vanish.
Writing the right side of \eqref{eq:triality-move} as
$\gamma_0+\gamma_1 t+\gamma_2t^2$ and differentiating with respect to
$z$ gives $\gamma_1(1+z^{-2})=0$. Hence $\gamma_1=0$ and
$T'=\alpha+\beta t$. Substituting $t=1/U$ into
\eqref{eq:triality-move} gives the claimed expression for $\Delta$.
Its leading coefficient is $a_1^4c^{10}\alpha^2=c^8e^2$ by
\eqref{eq:triality-delta}, so $\alpha=e/(a_1^2 c)\ne0$ and
$T\alpha=e/a_1^4$.

Now $a_1'=ka_1$ and $e'=k^4e$, so $T'\alpha'=T\alpha$. Applying
the move again at $z$ gives $T=\alpha'+\beta't$, as conjugation by
$X(z)$ preserves the original coefficients. Multiplying the two
affine expressions by $T$ and $T'$ respectively gives
\[
 T\alpha+T\beta t=TT'=T'\alpha'+T'\beta't.
\]
Thus $T'\beta'=T\beta$. Dividing by $T'\alpha'=T\alpha$ proves
$\rho'=\rho$.
\end{proof}

\paragraph{The order bit as a function of the column.}
Put $w=U+\rho$ and abbreviate
\[
 A_*=Nc^6,\qquad B_*=ec^8,\qquad H=\Gamma^2+A_*\Omega,
 \qquad \Delta=A_*\Gamma+B_*\Omega .
\]
Here $H$ is a scalar polynomial. Using \eqref{eq:triality-traces},
we have $(AC)(W)^2=Nc^6/\Omega^3$. Substitution in $P,Q$ gives
$P(W)^2=H/\Omega^4$ and $Q(W)^2=\Delta/\Omega^5$. Thus the square of
the argument of the absolute trace in the sign test is
\[
 R(W)^2=1+\frac{H^3}{\Omega^2\Delta^2}.
\]
We first eliminate the denominator $\Omega^2$ inside the absolute
trace. The following identity is obtained by substituting
$\Delta=A_*\Gamma+B_*\Omega$ and clearing the common denominator
$B_*^2\Omega^2\Delta^2$.
\begin{align*}
 1+\frac{(\Gamma^2+A_*\Omega)^3}{\Omega^2\Delta^2}
 &=1+\frac{(A_*^2+B_*\Gamma)^3}{B_*^2\Delta^2}+L_*^2+L_*,\\
 L_*&=\frac{B_*\Gamma^3+A_*^3\Omega}{B_*\Omega\Delta}.
\end{align*}
For a rational starting pair the polynomials $\Omega,\Gamma,\Delta$
and the scalars $A_*,B_*,\rho$ are defined over $\mathbb F_q$.
Indeed $N,e$ and the coefficients of $B(M)$ are triality invariant.
The torus square root is unique at regular semisimple arguments, so
formation of $W$ commutes with triality and Frobenius. Consequently
$\Gamma=\Omega^2 B(W)^2$ is triality invariant as a polynomial in
$U$, and the coefficients of $\Delta$ are rational as well.
Its unique root $\rho$ is fixed by Frobenius. On an evaluation with
$\Omega\Delta\ne0$, the absolute trace kills $L_*^2+L_*$ and is
unchanged by
squaring. By \cref{lem:triality-pole}, the remaining rational function
is a Laurent polynomial in $w$ with exponents between $-4$ and $2$.
Repeatedly applying $\tau(\gamma w^{2i})=\tau(\sqrt{\gamma}\,w^i)$
leaves only the exponents
\begin{equation}\label{eq:triality-exponents}
 -3,\quad -1,\quad 0,\quad 1 .
\end{equation}

The coefficients at these four exponents depend on the row, but
the four functions of the column do not.

\paragraph{Dependence on the move.}
To distinguish genuine column relations from accidental ones, we also
need the dependence of these coefficients on the row parameter $t$.
From now on $K$ denotes a scalar polynomial. Normalize the moved data by
putting
\[
 K(t)=1/k=Q_0(t)/c^2,\qquad
 \widehat c(t)=c'/k^2=(e/c)(1+\rho t),\qquad
 \widehat d=d'/k^2 .
\]
The expression for $\widehat c$ follows from \eqref{eq:triality-affine}.
The determinant calculation above gives
$\widehat d^2=\det(A(0)A_{\rm rev}(0))/c^8$, in particular
$\widehat d$ is constant. For a rational starting pair, it belongs
to $\mathbb F_q$ since $d'$ and $k$ do at any admissible rational $z$.
Such a $z$ exists for sufficiently large $q$, since the nonzero
denominators have bounded degree. Write
\begin{align}
 \mathcal O(t,U)&=\Omega'(U)/k^5
   =\widehat c^2 U^2+N\widehat c U(1+tU)+N\widehat d(1+tU)^2,
       \label{eq:triality-O}\\
 \mathcal T(t,U)&=\mathcal O(t,U)/N+(N\widehat c/e)^2+eK(t)w^2/N,\qquad
 \Pi(t)=\widehat c(t)K(t). \label{eq:triality-Pi}
\end{align}
For the first equality, expand the quadratic $Q_0'$ at $t$,
using $N'=k^3N$, $Q_0'(t)=k(c')^2$ and characteristic two. This gives
\[
 \Omega'(U)=U^2 Q_0'(1/U)
  =k(c')^2U^2+N'c'U(1+tU)+N'd'(1+tU)^2 .
\]
Dividing by $k^5$ yields \eqref{eq:triality-O}. The common pole gives
$\Delta'=k^{24}\widehat c^8 e^2 w^2$. Using
$A_*'=k^{15}N\widehat c^6$ and $B_*'=k^{20}e\widehat c^8$ to solve
$\Delta'=A_*'\Gamma'+B_*'\Omega'$ yields
\[
 \Gamma'=k^{10}\widehat c^2e(\mathcal O+eK w^2)/N,\qquad
 (A_*')^2+B_*'\Gamma'=k^{30}\widehat c^{10}e^2\mathcal T.
\]
Substituting these identities into the expression with denominator
$(B_*')^2(\Delta')^2$ shows that at every regular evaluation under
consideration the moved order bit is $\tau(\mathcal R(t,U))$, where
\begin{equation}\label{eq:triality-row}
 \mathcal R(t,U)=1+\frac{\mathcal T(t,U)^3}{\Pi(t)^2 w^4}.
\end{equation}
Formula \eqref{eq:triality-row} separates the possible poles in the row
parameter $t$ from the common pole in the column parameter $U$.

\subsection{The sampled rows and their residues}\label{triality:rows}

The four column functions give an upper bound on the binary matrix
rank. We now derive a converse constraint on its null vectors.
For this purpose we examine the function of $z$ in
\eqref{eq:triality-row} at the three roots of $\Pi$ in the $t$-line.
The nonvanishing conditions used below are verified in
\cref{triality:split}.
In particular $\rho\ne0$, $K(0)\ne0$, $dK/dt=N/c\ne0$ and
\[
 K_0=K(1/\rho)=\Omega(\rho)/(c^2\rho^2)\ne0 .
\]
Since $[t^2]K=Nd/c^2\ne0$ and $\widehat c$ is linear, $\Pi$ has
three distinct nonzero roots. Above each of them we have $z\ne1$, so
$dt/dz=1+z^{-2}\ne0$. At either point over the root, $\Pi(t(z))$
therefore has a simple zero and can serve as a local parameter.

\paragraph{The coefficient that detects a simple pole.}
Using $1+\rho t=c\widehat c/e$ in \eqref{eq:triality-O} and
\eqref{eq:triality-Pi} gives
\begin{align*}
 \mathcal T&=\eta_0\widehat c^2+\widehat c w+\eta(t)w^2,\\
 \eta_0&=\rho^2/N+\rho c/e+(\widehat d c^2+N^2)/e^2,\\
 \eta(t)&=\widehat c^2/N+\widehat c t+\widehat d t^2+eK/N .
\end{align*}
Here $d\eta/dt=0$, since $\widehat c$ has constant term $e/c$ and
$e(dK/dt)/N=e/c$. It follows that
$d\mathcal T/dt=(e\rho/c)w$. For a root $r$ of $\Pi$, put
$h_r=\mathcal T(r,U)$ and $\ell_r=(e\rho/c)/(d\Pi/dt)(r)$. Then
$\mathcal T=h_r+\ell_r w\Pi+O(\Pi^2)$. Cubing this expansion in
characteristic two gives the principal part of \eqref{eq:triality-row},
\[
 \frac{\mathcal B_r}{\Pi^2}+\frac{\mathcal A_r}{\Pi},\qquad
 \mathcal B_r=h_r^3/w^4,\qquad \mathcal A_r=\ell_r h_r^2/w^3 .
\]
For fixed $w\ne0$, adding $v^2+v$ with $v=\sqrt{\mathcal B_r}/\Pi$
removes the double pole. The square of the remaining simple coefficient is
\begin{equation}\label{eq:triality-residue}
 f_r(w)=\mathcal A_r^2+\mathcal B_r
       =\frac{h_r^3(w^2+\ell_r^2h_r)}{w^6}.
\end{equation}
The square of the remaining coefficient is additive under binary
sums. Indeed, for columns with values $w_j$ and coefficients
$h_j\in\mathbb F_2$, the two original coefficients are the sums
of $\mathcal B_r(w_j)$ and $\mathcal A_r(w_j)$ weighted by $h_j$.
Thus the squared simple coefficient is $\sum_j h_j f_r(w_j)$.
If it is nonzero, the sum of functions of $z$ cannot be of the form
$v^2+v$ over $\kappa(z)$. Otherwise the same would hold after removing
the double pole, whereas a pole of $v^2+v$ has even order.

\paragraph{The two roots of $K$.}
Set $s_r=\widehat c(r)$, $\mu_r=1/s_r$ and suppose $\eta_0\ne0$. At either
root of $K$ we have $\ell_r s_r=e\rho/N$. Expanding
$h_r^3/w^4+\ell_r^2h_r^4/w^6$ with
$h_r=\eta_0 s_r^2+s_r w+\eta(r)w^2$ gives
\begin{equation}\label{eq:triality-negative}
 \frac{f_r(w)}{\eta_0^2s_r^6}
 =A w^{-6}+B w^{-4}+\mu_r w^{-3}+D_{\mu_r}w^{-2}
     +E_0 \mu_r^3w^{-1}+p_r(w),
\end{equation}
where $\deg p_r\le2$ and the local scalar coefficients are
\[
 A=(e\rho\eta_0/N)^2,\quad B=\eta_0,\quad E_0=\eta_0^{-2},
 \qquad D_{\mu_r}=\mu_r^2\big(\eta(r)+\eta_0^{-1}+\ell_r^2\eta_0^{-2}\big).
\]
For example, the term in $w^{-1}$ comes from $(s_r w)^3$ in $h_r^3$,
since the fourth power $h_r^4$ contains only multiples of four as
exponents. In particular $A,B,E_0$ agree at the two roots, while their
$\mu_r$ are distinct and nonzero because $\widehat c$ is linear and
does not vanish there.

\paragraph{The root of $\widehat c$.}
At $r=1/\rho$ we have $\ell_r=1/K_0$ and $h_r=\theta w^2$, where
$\theta=\widehat d/\rho^2+eK_0/N$. Thus
\begin{equation}\label{eq:triality-third}
 f_r(w)=\theta^3(1+\theta/K_0^2)w^2 .
\end{equation}
The coefficient of $w^2$ is generically nonzero. This third equation
will remove the polynomial terms $p_r$ in \eqref{eq:triality-negative}.

\subsection{The binary matrix}\label{triality:experiment}

Replace the generator $h_0=h(\lambda)$ selected in \cref{triality:bit}
by a uniformly random unit power modulo $q-1$. We continue to write
$h_0=h(\lambda)$ for the result. To sample this power, draw exponents
uniformly and retain the first one coprime to $q-1$. By the totient
bound of \cref{sec:fields}, a polynomial cap makes failure arbitrarily
unlikely. In the fixed torus coordinates $\lambda$ is now uniform among
primitive elements. Choose $g\in S$ independently and uniformly, and
start with $Y(x)=gh(x)g^{-1}$. Let $m_0=3a+1$ and choose $m=m_0+3$
columns indexed by $1\le j\le m$. Their parameters are
\[
 x_j=\lambda^j,\qquad u_j=x_j+x_j^{-1},\qquad
 U_j=1/u_j,\qquad w_j=U_j+\rho .
\]
For $q$ sufficiently large, $2m<q-1$, so $x_j\ne1$ and no two
$x_j$ are equal or inverse. Hence all $u_j$ are distinct and nonzero.
Sample $m+5$ independent rows as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Choose a uniform exponent $i$ modulo $q-1$. Use $h_0^i$ and its
 conjugate by $g$ to compute $M(z)$ at $z=\lambda^i$. Take the square
 root $J(z)$ and set $g'=J(z)g$.
 \item In column $j$ use $X(x_j)=h_0^j$ and
 $Y'(x_j)=g'h_0^{-j}(g')^{-1}$. Compute $M'_z(x_j)=X(x_j)Y'(x_j)$
 and $W'_z(x_j)=M'_z(x_j)^{-1/2}X(x_j)$. Enter the order bit
 $\epsilon(W'_z(x_j))$ of \cref{lem:triality-bit}.
\end{enumerate}
Each row starts with the original $g$. Any even order gives an
involution immediately. Otherwise append the all-ones row to form
a binary matrix with $m+6$ rows and $m$ columns. Its computation uses
only group words and order tests. The scalars $\lambda,U_j,w_j$ and
the changing conjugator's matrix entries are unknown.

\begin{lemma}\label{lem:triality-matrix}
Except with probability at most $1/32+o(1)$ as $q\to\infty$, either the
experiment finds an involution or the matrix has binary nullity at least
three and every binary null vector $h$ satisfies
\[
 \sum_j h_j=\sum_j h_j U_j=\sum_j h_j U_j^2=0,\qquad
 \sum_j h_j f_r(w_j)=0\quad\text{for each root $r$ of $\Pi$}.
\]
\end{lemma}

\begin{proof}
First fix a generic $g$ and a primitive $\lambda$ such that
$w_j\ne0$ for every $j$. Conditioned on these choices, the row
parameters $z$ remain independent and uniform on $\mathbb F_q^\times$.
For the analysis define an ideal row by evaluating
$\tau(\mathcal R(t,U_j))$ at all columns, even when the corresponding
order test might be singular. Use the zero row if $\Pi(t)=0$. By
\eqref{eq:triality-exponents}, each row lies in the span of the constant
row and the binary coordinate rows of the three vectors
$(w_j^{-3})_j,(w_j^{-1})_j,(w_j)_j$ in any fixed basis of
$\mathbb F_q$ over $\mathbb F_2$. Indeed each map
$v\mapsto\tau(\gamma v)$ is a binary linear functional. The same
degree bound and trace reduction apply directly to
\eqref{eq:triality-row}, including every nonsingular ideal entry.
The appended row is already in this span. The rank is thus at most
$1+3a=m_0$, leaving nullity at least $m-m_0=3$.

For a fixed binary vector $h$ with $\sum_j h_j f_r(w_j)\ne0$ for some
$r$, the rational function
\[
 z\longmapsto\sum_j h_j\mathcal R(z+z^{-1},U_j)
\]
has a surviving simple pole after the reduction in
\eqref{eq:triality-residue}. Its degree is bounded independently of $m$.
Indeed all summands have denominator $\Pi(t)^2$ up to scalar factors,
with numerator and denominator of degree at most six in $t$. Substitution
of $z+z^{-1}$ and multiplication by $z^6$ bound the degrees by twelve.
By \cref{lem:triality-balance} its trace vanishes with probability
at most $1/2+O(q^{-1/2})$, allowing also for the bounded number of
discarded parameters. This is an upper bound on the probability that
one ideal row is orthogonal to $h$, uniform over all such $h$.
Independence of the sampled rows and a union bound over the $2^m$
binary vectors give the following upper bound on the probability of
any offending vector in the nullspace.
\[
 2^m\big(1/2+O(q^{-1/2})\big)^{m+5}=1/32+o(1).
\]
Here $m=O(\log q)$, so $(1+O(q^{-1/2}))^{m+5}=1+o(1)$.
Outside this event, \eqref{eq:triality-third} gives
$\sum_j h_j w_j^2=0$ for every null vector. Taking square roots
gives $\sum_j h_j w_j=0$. Since $\sum_j h_j=0$ by the appended row,
substituting $w_j=U_j+\rho$ gives the claims for $U_j$ and $U_j^2$.

We next bound the probability that our hypotheses fail or that the
actual matrix differs from the ideal one without producing an
involution. For every primitive $\lambda$ the conditional law of the
$z$ is the same uniform product law. In particular these row parameters
are independent of both $\lambda$ and $g$. The generic conditions on $g$ fail
with probability $O(1/q)$ by \cref{triality:bit,triality:split}. The
events $z=1$ and $\Pi(t)=0$ cost $O(m/q)$ over all rows. For each
other $z$, $Q_0(t)\ne0$ and the only further exclusions needed are
$w\mathcal O(t,U)=0$. This is a polynomial condition in $U$ of bounded degree,
since $\mathcal O(t,0)=N\widehat d\ne0$. Indeed $Q(M(z))\ne0$ permits the move,
$\Omega'\ne0$ gives regularity of $M'_z(x_j)$ and $\Delta'\ne0$ gives
regularity of $W'_z(x_j)$. Also $D_0'=k^2D_0\ne0$ in every module.
All formulas for the row then apply.
For each prescribed nonzero $U$, the equation $U_j=U$ is equivalent
to $\lambda^{2j}+U^{-1}\lambda^j+1=0$ and has at most $2j$ solutions.
For fixed $g$ and fixed admissible row parameters, the excluded polynomial
conditions therefore cost $O(\sum_{j=1}^m j/\varphi(q-1))$ per row.
This bound includes the possibility that some $w_j=0$. Summing over
rows gives $O(m^3/\varphi(q-1))=o(1)$ by \cref{sec:fields}. We add these
unconditional error probabilities to the bound for the ideal matrix.
This avoids conditioning the independent row samples on simultaneous
regularity of their entries.
\end{proof}

\subsection{Recovering the two lists from one binary nullspace}\label{triality:decode}

Suppose the matrix satisfies \cref{lem:triality-matrix} and the
experiment has not yet produced an involution. We use the residual
constraints first to bound the rank of an auxiliary map and then to
obtain explicit polynomials for the candidates. For a null vector
$h$ write
\[
 X_h=\sum_j h_j/w_j^3,\qquad Y_h=\sum_j h_j/w_j .
\]
The degree bound on $p_r$ in \eqref{eq:triality-negative} and the
vanishing sums of $1,w_j,w_j^2$ against $h$ give
$\sum_j h_j p_r(w_j)=0$. Also
$\sum_j h_j w_j^{-6}=X_h^2$ and $\sum_j h_j w_j^{-4}=Y_h^4$ by
binary linearity of the Frobenius powers. Thus the two roots of $K$
yield
\begin{equation}\label{eq:triality-relations}
 A X_h^2+B Y_h^4+\mu X_h+D_\mu Y_h^2+E_0\mu^3Y_h=0
 \qquad(\mu=\mu_1,\mu_2),
\end{equation}
where $\mu_1,\mu_2$ denote the two values $\mu_r$ from
\eqref{eq:triality-negative}. Adding and dividing by $\mu_1+\mu_2$ gives
\[
 X_h=\frac{D_{\mu_1}+D_{\mu_2}}{\mu_1+\mu_2}Y_h^2+
 E_0(\mu_1^2+\mu_1\mu_2+\mu_2^2)Y_h .
\]
Write the last expression as $X_h=d_2Y_h^2+d_1Y_h$. Substitution into
the equation with $\mu=\mu_1$ gives a polynomial of degree at most four
in $Y_h$. Its linear coefficient is
\[
 \mu_1d_1+E_0\mu_1^3=E_0\mu_1\mu_2(\mu_1+\mu_2)\ne0 .
\]
This polynomial has at most four roots even over $\kappa$. Thus the
binary linear map $h\mapsto Y_h$ on the nullspace has rank at most two.

We can now recover the parameters without computing the coefficients of
\eqref{eq:triality-relations}. First choose any nonzero binary null
vector $h$. By $\sum_jh_j U_j=0$ the true $\lambda$ is a root of
\[
 F_h(Z)=\sum_{j=1}^m h_j\frac{Z^j}{1+Z^{2j}} .
\]
The term of least positive degree in its expansion at zero has coefficient
one and degree $\min\{j:h_j=1\}$. Clearing denominators therefore yields
a nonzero polynomial of degree $O(m^2)$. List its field roots, retaining
only primitive candidates with distinct valid nodes.

For each retained candidate compute $U_j$ in the explicit field.
Choose three independent binary null vectors by Gaussian elimination.
For each of their seven nonzero binary sums $h$, list the field zeros of
\[
 G_h(Z)=\sum_{j=1}^m\frac{h_j}{U_j+Z}.
\]
The poles of the nonzero summands are distinct and simple. Thus
no pole cancels, and the cleared numerator is a nonzero polynomial
of degree at most $m-1$. Discard poles. For the true $\lambda$ the
restriction of $h\mapsto Y_h$ to the chosen three-dimensional subspace
has a nonzero kernel by the rank bound. One of the seven vectors thus
satisfies $G_h(\rho)=Y_h=0$. The resulting list of pairs contains
$(\lambda,\rho)$, even though neither the coefficients in
\eqref{eq:triality-relations} nor the auxiliary map were computed.

\subsection{Evenness and the cubic identity}\label{triality:cubic}

The matrix experiment used regular evaluations of the moved words.
We now return to the original word and evaluate it at the pole itself.
The vanishing of $Q(W)$ alone would allow a semisimple element with
repeated eigenvalues. We exclude this possibility by comparing two
bounds on the order of vanishing of a determinant.

\begin{lemma}\label{lem:triality-even}
Let $\Omega_*=\Omega(\rho)$ and suppose that
$\rho\Omega_*(A_*^3+B_*^2\Omega_*)\ne0$, in addition to the generic
conditions on $M$. If $x\in\mathbb F_q^\times$ satisfies
$U=1/(x+x^{-1})=\rho$, then the original word $W(x)$ has even order.
\end{lemma}

\begin{proof}
At $U=\rho$, the element $M$ is regular semisimple since $\Omega_*\ne0$,
and it has no eigenvalue one since $D_0\ne0$. In particular $W$ is
defined there. Consider the matrix family
$Z=W^{[2]}+(W^{-1})^{[2]}$. Its entries are regular near this point by
\eqref{eq:triality-L} and inversion of $x$. The characteristic polynomial
of $Z$ is $p(V)^2/\Omega^4$. Indeed each $Y_i(W)^2$ occurs twice.
In the quartic for the four values $Y_i(W)^2$, the coefficients
are $A(W)^2,B(W)^2,C(W)^2,D(W)^2$. Multiplying by $\Omega^2$ and
using \eqref{eq:triality-traces} gives
\[
 p(V)=\Omega^2V^4+c^2a_1\Omega V^3+\Gamma V^2+c^4C_0V+c^4D_0 .
\]
Since $\Delta(\rho)=0$, we have $Q(W)=0$ and the quartic has a
repeated root $V_0$. Its derivative in $V$ is
$c^2a_1\Omega V^2+c^4C_0$, so $V_0^2=c^2C_0/(a_1\Omega_*)\ne0$.

Now hold $V_0$ fixed and differentiate in $\xi$. Since $\Delta$ is a
square and $d\Omega/dU=Nc$, differentiating
$\Delta=Nc^6\Gamma+ec^8\Omega$ gives $d\Gamma/dU=c^3e$. Using
$dU/d\xi=1$ we obtain, at the given point,
\[
 \frac{d}{d\xi}p(V_0)=c^3V_0^2(a_1NV_0+e),\qquad
 (a_1NV_0+e)^2=\frac{A_*^3+B_*^2\Omega_*}{c^{16}\Omega_*}\ne0 .
\]
Thus $p(V_0)$ has a simple zero and $\det(V_0I-Z)$ has a zero of
order exactly two in $\xi$. If $W$ had odd order, its minimal
polynomial would divide a separable polynomial $V^d-1$ with $d$ odd.
The matrix $W^{[2]}$ would then be diagonalizable and so would $Z$,
which is a sum of that matrix and its inverse. The multiplicity of
$V_0$ in the characteristic
polynomial would then give nullity at least four. A regular matrix
family of nullity at least four at a point has determinant vanishing
to order at least four there. Indeed, constant invertible row operations
make at least four rows vanish at the point, and the assertion follows
by multilinearity. This contradiction proves the claim.
\end{proof}

\paragraph{A one-parameter family of conjugators.}
It remains to show that the nonvanishing assumptions are compatible
and that a rational $x$ as in \cref{lem:triality-even} exists with
constant probability. For both purposes we specialize $\rho^2$ to a
curve of conjugators. This is a geometric calculation over
$\kappa=\overline{\mathbb F}_2$. We use
the block subgroup $g_4\oplus g_4^{-\top}$ of the split
connected orthogonal group, with the two blocks paired by the form.
On $\langle e_1,f_2,e_3,f_4\rangle$ the weights of $X$ are $1,-1,0,0$.
Choose $p\in\kappa\setminus\{0,1\}$, let $j$ be indeterminate and put
\[
 a_1=p+1,\qquad r=1+j/p,\qquad \delta=a_1+j,\qquad
 D_x=\operatorname{diag}(x+1,x^{-1}+1).
\]
In the first block define
\[
 B_{\rm sup}=
 \begin{pmatrix}
 1&0&1&1\\0&1&r&1\\p&0&1&0\\1&1&0&1
 \end{pmatrix},\qquad
 \begin{aligned}
 X_4&=I+\operatorname{diag}(D_x,0_2)B_{\rm sup},\\
 Y_4&=I+\operatorname{diag}(0_2,D_x)B_{\rm sup}.
 \end{aligned}
\]
The two active coordinate axes of $X_4$ are its first two axes, and
its fixed plane is cut out by the first two rows of $B_{\rm sup}$.
The last two axes and rows play the same roles for $Y_4$. Each pair of
active axes has zero intersection with the corresponding fixed plane,
since the two diagonal blocks of $B_{\rm sup}$ are identity matrices.
These decompositions are independent of $x$ and defined over
$\kappa(j)$. Choose the ordered weight basis for $X_4$ and then
express the ordered weight basis for $Y_4$ in it. The resulting change
of basis realizes $Y$ as a conjugate of the standard $X$ by a matrix
rational in $j$, using the dual change of basis on the second block.

For $M_4=X_4Y_4$, multiplication gives
\[
 u_4=\operatorname{tr}M_4=u(px+x^{-1}+1),\qquad
 \bar u_4=\operatorname{tr}M_4^{-1}=u_4(x^{-1}).
\]
The determinant is one and
$\det(I+M_4)=\det(X_4^{-1}+Y_4)=u^2\det B_{\rm sup}=u^2\delta$.
The coefficient of $V$ in the characteristic polynomial of $M_4$
is $\bar u_4$, since $\det M_4=1$. Evaluating at $V=1$ and using
$u_4+\bar u_4=a_1u^2$ gives $ju^2$ as the coefficient of $V^2$.
Thus the characteristic polynomial of $M$ is the product of
$V^4+u_4V^3+ju^2V^2+\bar u_4V+1$ and its reciprocal.
The coefficient of $V^6$ is $B(M)=u_4\bar u_4$.
Comparing the other coefficients with
$V^4\prod_i(V+V^{-1}+Y_i)$ gives
\begin{equation}\label{eq:triality-special}
 C_0=a_1j,\qquad D_0=\delta^2,\qquad
 (b,c,d)=(p^2,a_1,p),\qquad N=a_1^2j,\qquad e=a_1^4 .
\end{equation}
In particular $a_1 C_0 D_0bcdeN(e+Nb)\ne0$ as a rational function.
Applying triality gives a nonempty open set for each of the other
two modules as well. Irreducibility of the group gives a common dense
open set. Inverting $h$ by a fixed Weyl group representative gives
the same genericity for the opposite choice of $\varepsilon$.

One half-spin value of $D_0$ vanishes along this family. We therefore
use \eqref{eq:triality-L} only on the vector module. Here
$\det B_{\rm sup}=\delta\ne0$ and $Q_0(t)\ne0$ for generic $t$.
All the quantities needed for the specialization can be expressed
using this vector calculation. In particular $C_0,D_0$ are read from
the vector quartic, and $\rho^2=\Delta(0)/(c^8e^2)$ and
$\widehat d^2=\det(A(0)A_{\rm rev}(0))/c^8$ have no vanishing
denominator at the generic point of the family. For the moved pair,
$J=XW^{-1}$ determines the vector entries after entrywise squaring.
Thus the identities $a_1'=ka_1$, $Q_0'(t)=k(c')^2$ and
$\widehat c=(e/c)(1+\rho t)$ extend to this family. Indeed, after a
fixed number of squarings and clearing denominators they are polynomial
identities on a dense open set and hence hold identically. Squaring is
injective, so their unsquared versions hold wherever these vector
expressions are defined.

\begin{lemma}\label{lem:triality-cubic}
For the above family the vector calculation gives
\begin{equation}\label{eq:triality-special-cubic}
 \frac{\Delta(U)}{c^8e^2}
 =U^2+\frac{j(j^2+j+p^2)}{(p+1)^2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $m(\xi)=\operatorname{tr}_4 L(\xi)$ for the trace in the first
block. At $\xi=0$ the restrictions of $R,R^*,P,P^*$ in
\eqref{eq:triality-L} are the entrywise squares of
\[
 ZB_{\rm sup},\quad (I-Z)B_{\rm sup},\quad
 B_{\rm sup}^{-1}Z,\quad B_{\rm sup}^{-1}(I-Z),\qquad
 Z=\operatorname{diag}(1,0,0,1).
\]
The characteristic polynomial of $B_{\rm sup}$ is
$V^4+pV^2+\delta$, so Cayley--Hamilton gives
$\delta B_{\rm sup}^{-1}=B_{\rm sup}^3+pB_{\rm sup}$.
Using $R^\#=RR^*R$, $P^\#=PP^*P$ and multiplying the four displayed
matrices gives
\[
 (\operatorname{tr}_4R,\operatorname{tr}_4R^\#,
   \operatorname{tr}_4P,\operatorname{tr}_4P^\#)
 =
 \left(0,a_1^2,\frac{a_1^2}{\delta^2},
       \frac{a_1^2(pj+a_1)^2}{\delta^6}\right).
\]
Substitution into \eqref{eq:triality-L} at $U=0$ yields
\[
 \frac{m(0)}{a_1^3}
 =j+p+\frac{(pj+a_1)^2+a_1^2j^2}{\delta^2}
 =j+p+1=\delta .
\]

The square root $J$ preserves the blocks, as it acts by the unique
square roots on the eigenspaces of $M$. Since $\det W_4=1$, the second
exterior traces of the two dual blocks agree and cancel in characteristic
two. The total trace of $L$ is $a_1c^2=a_1^3$, whence
$\Gamma=m(\xi)(m(\xi)+a_1^3)$. As $\deg_U\Gamma\le2$, the degree of
this product in $\xi$ is at most four, so $\deg_\xi m\le2$.
Inversion exchanges the traces on the two blocks, giving
$m(\xi+1)=m(\xi)+a_1^3$. Expressing a quadratic in the basis
$1,\xi,U$ and using its value at zero shows that $m(\xi)/a_1^3$ has
the form $\delta+\xi+\gamma U$. Since $\xi^2+\xi=U$, the coefficient
of $U^2$ in $\Gamma$ is $a_1^6\gamma^2$. By
\eqref{eq:triality-gamma} and \eqref{eq:triality-special} this coefficient is
$a_1^6p^2$, hence $\gamma=p$. Therefore
\[
 m(\xi)=a_1^3(\delta+\xi+pU),\qquad
 \Gamma=a_1^6\big(\delta^2+\delta+(1+p)U+p^2U^2\big).
\]
Substitution in $\Delta=Nc^6\Gamma+ec^8\Omega$ using
\eqref{eq:triality-special} gives \eqref{eq:triality-special-cubic}.
In particular this calculation uses the vector midpoint formula and
the leading coefficient only. It is independent of the reverse move.
\end{proof}

\subsection{Splitting, genericity and the success probability}\label{triality:split}

\paragraph{An odd pole.}
Consider the rational function $Y_*=\Delta(0)/(c^8e^2)=\rho^2$.
On the family of \cref{lem:triality-cubic}, it has a pole of order three
at $j=\infty$. In $\kappa(j)$ a square has only poles of even order.
If $v$ has a pole of order $b>0$, then $v^2+v$ has a pole of order
$2b$ there. Thus on this family $\rho\notin\kappa(j)$, and
$Y_*\ne v^2+v$ for every $v\in\kappa(j)$.

This also excludes $Y_*=v^2+v$ in the geometric function field of
the split connected orthogonal group. Indeed $\Gamma=e_2(L)$ is
rational on this group by the vector formula, and $N,e$ are read from
$A,C,D$ of $M$. The indicated expression for $Y_*$ is regular at the
generic point of the family. Any putative $v$ satisfies a monic
equation over the local ring there. The connected orthogonal group
is smooth \cite[Theorem~C.2.11]{Conrad14}, so this local ring is
integrally closed and contains $v$. Restriction to our curve
would then give a solution in $\kappa(j)$, contradicting the odd pole.
The central isogeny from the spin group to the connected orthogonal
group has scheme-theoretic kernel $\boldsymbol{\mu}_2$
\cite[Lemma~C.4.1]{Conrad14}. In characteristic two this kernel has
only one geometric point, and the isogeny induces a purely inseparable
extension of function fields. Such an extension
cannot introduce a root of the separable polynomial $V^2+V+Y_*$.

The vector formulas define $Y_*$ over $\mathbb F_2$ in the split
model. The expression in $N,e,B,Q,c$ and the word $W$ proves its
triality invariance. To see the descent explicitly, let $\psi$ be the
parametrization of the open cell in \cref{triality:bit} using the
three basis coordinates on each orbit of length three. It satisfies
$\Phi(\psi(v))=\psi(v^{[q]})$, where $v^{[q]}$ denotes coordinatewise
$q$-th powering. Consequently
\[
  Y_*(\psi(v^{[q]}))=Y_*(\psi(v))^q .
\]
This says that the rational function $Y_*\circ\psi$ is defined over
$\mathbb F_q$. Over $\kappa$ the change of coordinates is birational,
so the obstruction to $Y_*=v^2+v$ survives. Its degree is bounded
independently of $q$ by the linear coordinate description of the root
orbits. Since $\tau(\rho)=\tau(Y_*)$, \cref{lem:triality-balance} and
the $O(1/q)$ contribution of the complement of the cell give
\begin{equation}\label{eq:triality-split-prob}
 \Pr_g[\tau(\rho)=0]=1/2+O(q^{-1/2}).
\end{equation}

\paragraph{The exceptional conditions.}
We verify the other nonvanishing assumptions on the same family. The
term $Nc\rho$ shows that $\Omega(\rho)$ and $N^3c^2+e^2\Omega(\rho)$
lie outside $\kappa(j)$, since $\rho^2\in\kappa(j)$ but
$\rho\notin\kappa(j)$. The same is true of
$K_0=\Omega(\rho)/(c^2\rho^2)$. In particular
$A_*^3+B_*^2\Omega(\rho)\ne0$. The polynomial
$H=\Gamma^2+Nc^6\Omega$ satisfies
\[
 H(\rho)=\frac{c^4\Omega(\rho)}{N^2}
          \big(e^2\Omega(\rho)+N^3c^2\big)\ne0 .
\]
Hence the resultant of $\Delta$ and $\Omega H$ is generically nonzero.

To check the remaining coefficients in \cref{triality:rows}, observe
that the move preserves the block subgroup. Indeed the square root
in the torus centralizing a regular $M$ preserves the two blocks,
which are sums of its eigenspaces on this family. Its first block
has determinant one, since the square of this determinant is one.
For any pair in this
subgroup the first block trace has the form
\[
 u_4/u=P_1x+F_1x^{-1}+H_1 .
\]
Indeed $u_4$ has Laurent degree at most two and a double zero at one,
because $u_4(1)=4=0$ and both infinitesimal generators have trace
zero. Dividing by $u=(1+x)^2/x$ gives the asserted form.
Adding the expressions at $x$ and $x^{-1}$ and multiplying them give,
respectively, $a_1=P_1+F_1$ and
\[
 B(M)/u^2=(a_1+H_1)^2+a_1H_1 u+P_1F_1u^2 .
\]
Hence $c=a_1H_1$ and $b=(a_1+c/a_1)^2$. Apply this to the moved pair
and divide $Q'_0(t)=k(c')^2$ by $k^5$ to obtain
\[
 eK+N\big((a_1+\widehat c/a_1)^2+\widehat c t+\widehat d t^2\big)
 =\widehat c^2 .
\]
Comparison of the coefficients of $t^2$ gives the first identity below.
Substitution into the definitions of $\eta_0$ and $\theta$, using
\eqref{eq:triality-special-cubic}, gives the others.
\begin{align*}
 \widehat d&=\frac{ed}{c^2}+\frac{e\rho}{c}
 +\left(\frac1N+\frac1{a_1^2}\right)\frac{e^2\rho^2}{c^2},\\
 \eta_0&=\frac{\rho^2}{a_1^2}+\frac{d}{e}+\frac{N^2}{e^2}
         =\frac{j^3+p^2j+p}{a_1^4},\qquad
 \theta=a_1^2 .
\end{align*}
For the last equality, substitute
$K_0=(e+Nb+Nc/\rho+Nd/\rho^2)/c^2$ into
$\theta=\widehat d/\rho^2+eK_0/N$. The terms in $\rho^{-1}$
and $\rho^{-2}$ cancel, leaving
$e^2/(a_1^2 c^2)+eb/c^2=a_1^2$ on our family.
Thus $\widehat d\ne0$ by its linear term in $\rho$ and $\eta_0\ne0$
by its displayed numerator. Also $K_0^2\ne a_1^2$, since $K_0$ lies
outside $\kappa(j)$. This proves $\theta(1+\theta/K_0^2)\ne0$ and
completes the genericity checks. Clearing denominators and squaring
to remove any purely inseparable roots gives finitely many proper
algebraic exceptions of bounded degree, of total probability $O(1/q)$.

\begin{proof}[Proof of \cref{thm:triality}]
Sample $h_0$ as in \cref{triality:bit}, perform the experiment in
\cref{triality:experiment} and, unless it has already succeeded, compute
the nullspace. If its dimension is less than three, restart. Otherwise
form the candidate pairs as in \cref{triality:decode}. For each pair with $\rho\ne0$, put
$u=1/\rho$ and list the field roots of
\[
 x^2+ux+1=0 .
\]
After dividing by $u^2$ this is an equation of the form
$y^2+y=\rho^2$, with $y=x/u$. Thus for the true parameter there
are two roots whenever $\tau(\rho)=0$. Both are nonzero and satisfy
$x+x^{-1}=u$. For each root take $i=\log_\lambda x$ in the explicit
field. Since our candidate $\lambda$ is primitive, this logarithm
always exists. Use $h_0^i$ and its conjugate by the original $g$ to
form the corresponding group word. For the true parameter these
powers realize $X(x)$ and $Y(x)$ in the fixed torus coordinates.
Test the order of $M(x)$ and, if odd, compute $W(x)$ and test its
order. By \cref{lem:triality-even} the correct pair gives an even
order on the generic split event. The middle power yields the
required involution.

By \eqref{eq:triality-split-prob} and \cref{lem:triality-matrix}, a
trial after torus sampling succeeds with probability at least
$1/2-1/32-o(1)=15/32-o(1)$. This subtraction uses no independence
between splitting and the matrix event. The matrix has $O(a)$ rows
and columns. The first list has size $O(a^2)$ and for each candidate
the seven further polynomials give $O(a)$ possible poles.
Construction of the explicit field, linear algebra and root listing
take randomized polynomial time by \cref{sec:fields}. Testing
primitivity uses the factorization of $q-1$. Given element orders
and integer factorization, the only other oracle calls are the
discrete logarithms in the explicit field at the last step. All
powers of group elements use repeated squaring.

For a section, a uniform sample from the subgroup generated by the
given preimages projects to a uniform sample in $S$, because the
fibers of the projection have equal size. The torus sampling bound
in \cref{triality:bit} is inverse polynomial in $a$. We can therefore bound the number of trials by a polynomial
in the input length and $\log(1/\delta)$ so that, with ideal samples,
the probability of failure is at most $\delta$. For a cap of $D$
samples use the sampler of \cref{sec:model} with
$\eta=\delta/(2D)$. The coupling bound increases the failure
probability by at most $\delta$. This proves the randomized oracle assertion. Using the
quantum implementations of the arithmetic and order oracles and
amplifying each to inverse-polynomial error gives the bounded-error
quantum assertion as well. Every returned involution is checked in
$S$, and evaluating all words on the given preimages keeps their
images supported on the selected factor modulo $\Sol(G_i)$.
\end{proof}

\appendix
\section{Group-homomorphic encryption with negligible error}
\label{sec:ghe-correctness}

Armknecht et al.~\cite[Theorem~9]{armknecht2014general} ruled out IND-CPA security
against quantum adversaries for group-homomorphic encryption over
abelian groups. Our group membership result extends their argument to
arbitrary finite groups in the unique encoding model. We can also
relax perfect correctness while keeping decryption an exact homomorphism.

\begin{corollary}\label{cor:ghe-correctness}
Let $(\mathrm{KeyGen},\mathrm{Enc},\mathrm{Dec})$ be a public-key
encryption scheme. For each key pair $(pk,sk)$, suppose that the
ciphertexts form a finite group $C$ with unique $n$-bit encodings,
where $n$ is polynomial in the security parameter $\lambda$, and that
multiplication and inversion are publicly computable in polynomial time.
Suppose further that $\mathrm{Dec}_{sk}\colon C\to P$ is a group
homomorphism to the plaintext group $P$.

Suppose that, given $pk$, one can efficiently choose admissible
challenge messages $m_0=1$ and $m_1\ne 1$ of equal length such that
for each $b\in\{0,1\}$,
\[
  \Pr\bigl[\mathrm{Dec}_{sk}(\mathrm{Enc}_{pk}(m_b;r))\ne m_b\bigr]
  \le \varepsilon(\lambda)
\]
for negligible $\varepsilon$, where the probability is over key
generation, message selection and the encryption randomness $r$.
Then the scheme cannot be IND-CPA secure against quantum polynomial-time
adversaries.
\end{corollary}

\begin{proof}
Let $K=\ker(\mathrm{Dec}_{sk})$. Given $pk$, sample $t$ independent
encryptions $c_1,\ldots,c_t$ of $1$ and put $H=\gen{c_1,\ldots,c_t}$.
Write $c_b^\star$ for a fresh encryption of $m_b$ under the same key.

Fix the keys and messages. The distribution $D$ of encryptions of $1$
may assign positive mass outside $K$. We therefore apply the sampling
lemma of Armknecht et al.~\cite[Theorem~6]{armknecht2014general} to $D$ on the
\emph{whole ciphertext group} $C$. Taking $\delta=\sigma=\sqrt{3}/2$
in their notation, we have $\Pr[D(H)\ge\delta]\ge\sigma$ for a suitable
$t=O(n\log(n+1))$. Here we use $\log_2|C|\le n$ and the fact that
additional samples can only enlarge $H$. Averaging over the samples,
keys and messages gives
\[
  \Pr[c_0^\star\in H]\ge \sigma\delta=\frac34.
\]

If the $t$ samples all decrypt correctly, then $H\le K$ by
homomorphicity. If $c_1^\star$ also decrypts correctly, it lies outside
$K$. Hence, by a union bound over the joint experiment,
\[
  \Pr[c_1^\star\in H]
  \le \sum_{i=1}^t\Pr[c_i\notin K]
       +\Pr[\mathrm{Dec}_{sk}(c_1^\star)\ne m_1]
  \le (t+1)\varepsilon(\lambda).
\]
This bound uses only the marginal error probabilities, even though all
ciphertexts share the same key.

By our group membership result, we can test membership in $H$ in
quantum polynomial time with negligible error $\eta(\lambda)$ by
amplification. Guessing $\hat b=0$ precisely when the challenge
ciphertext passes this test gives, for a uniform challenge bit $b$,
\[
  \Pr[\hat b=b]-\frac12
  \ge \frac12\left(\frac34-(t+1)\varepsilon(\lambda)\right)-\eta(\lambda)
  =\frac38-\mathrm{negl}(\lambda).
  \qedhere
\]
\end{proof}
\bibliographystyle{plain}
\bibliography{group_order}

\end{document}